\documentclass[a4paper,11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinclusioncopyfonts\pdfinclusioncopyfonts=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,graphicx}
\usepackage[protrusion=false]{microtype}
\ifdefined\pdfglyphtounicode
\begingroup
\def\MapDelimiter#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\MapDelimiter{parenleft}{0028}\MapDelimiter{parenright}{0029}
\MapDelimiter{bracketleft}{005B}\MapDelimiter{bracketright}{005D}
\MapDelimiter{braceleft}{007B}\MapDelimiter{braceright}{007D}
\MapDelimiter{floorleft}{230A}\MapDelimiter{floorright}{230B}
\MapDelimiter{ceilingleft}{2308}\MapDelimiter{ceilingright}{2309}
\MapDelimiter{radical}{221A}
\def\MapOperator#1#2{%
  \pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
\MapOperator{summation}{2211}\MapOperator{product}{220F}
\MapOperator{integral}{222B}\MapOperator{union}{22C3}
\def\MapPieces#1#2#3#4{%
  \pdfglyphtounicode{#1tp}{#2}\pdfglyphtounicode{#1ex}{#3}%
  \pdfglyphtounicode{#1bt}{#4}}
\MapPieces{parenleft}{239B}{239C}{239D}
\MapPieces{parenright}{239E}{239F}{23A0}
\MapPieces{bracketleft}{23A1}{23A2}{23A3}
\MapPieces{bracketright}{23A4}{23A5}{23A6}
\pdfglyphtounicode{vextendsingle}{23D0}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{tfm:msbm10/R}{211D}
\pdfglyphtounicode{tfm:msbm10/C}{2102}
\endgroup
\fi
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Mode transfer and entry-exit laws for coupled slow-fast systems with spectral crossings},
  pdfauthor={Haibo Lu},pdfsubject={Slow-fast differential equations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}
\newcommand{\e}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\Id}{I}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\spec}{\operatorname{spec}}
\newcommand{\cT}{\mathcal T}
\newcommand{\ce}{\mathrm e}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ext}{\mathrm{ex}}
\newcommand{\step}[1]{\par\noindent\textbf{#1.}\enspace}
\title[Mode transfer and entry--exit laws]{Mode transfer and entry--exit laws for coupled slow--fast systems with spectral crossings}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{27 December 2026}
\begin{document}
\begin{abstract}
When the fastest growing mode changes, integrated growth alone
can predict a return that never occurs. We prove a first-return
law for prescribed initial data in coupled slow--fast systems
of any fixed finite dimension.
We assume a simple real leading eigenvalue near each end and
bound growth in the remaining directions near exit. If the leading
coefficient of the frozen entrance orbit is nonzero, a signed
product gives the transmitted amplitude with relative error of
order $\varepsilon$, the time-scale ratio, plus an exponentially
small absolute remainder. When the absolute remainder can mask
the product, a mixed boundary problem still determines the
amplitude. We give sharp
bounds for coalescing crossings and exhibit a Jordan chain in
which varying $\varepsilon$ alone yields a continuum of limiting
exits. At a multiple zero of accumulated growth we determine
how nonlinear terms change the return threshold.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

A trajectory that enters a tube around an invariant slow manifold
can remain close to it long after stability is lost. With one
fast variable the limiting exit often balances contraction
against expansion along the slow orbit \cite[(1.4)]{DMS}.
With several fast variables, how much of the contracting solution
reaches the line that later expands?

Consider $\e y'=A(x,\e)y$ in $\R^n$ with $0<\e\ll1$ and
increasing slow coordinate $x$. From $y(a)=\delta\theta$,
$\norm\theta=1$, $\delta>0$ fixed, we seek the first return
to $\norm y=\delta$ after strict initial decrease. Write
\[
 \lambda(x)=\max_{\mu\in\spec A(x,0)}\Re\mu,\qquad
 S(x)=\int_a^x\lambda(t)\dd t .
\]
Suppose $S<0$ on $(a,b)$, $S(b)=0$ and $\lambda(b)>0$.
Two symmetric systems with identical spectra illustrate the
problem. Take $n\ge3$, $a=-2$, $\theta=e_1$ and
$A=R\Lambda R\T$, with $\Lambda$ diagonal and
$\Lambda_{jj}=-1+(j-1)(x+1)$. For $R\equiv\Id$ the solution
stays on the first line and never returns. Now let $R'=-RB$,
$R(a)=\Id$, where $B$ is skew-symmetric with ones on the first
subdiagonal and zeros below it. The first return is at
\[
 x_\ext=b+\frac{n-1}{2\lambda(b)}\e\log(1/\e)+O(\e).
\]
Only adjacent modes communicate in the rotating frame. Each
of the $n-1$ necessary changes costs a factor of order $\sqrt\e$
in amplitude (Section~\ref{sec:clockexample}).

\subsection{A signed product and a test for cancellation}
We prove a first-return law for smooth systems with positive slow
speed and an invariant zero section (Theorem~\ref{thm:return}).
The numbers of fast and slow variables are arbitrary and fixed.
We require a simple real leading eigenvalue with a gap near
entry and on a terminal interval $[u,v]$ through $b$ with
$\lambda>0$. An initial contraction test excludes transient
returns. A strict integral bound on the other rates prevents
the remaining modes from returning on their own. Between the
two end regions the spectrum may have arbitrary multiplicities.

In the linear case, let $U_\e$ be the propagator. Enclose
the crossings in disjoint fixed intervals inside $(a,u)$.
On the complement, where the gap holds, take a smooth unit
leading eigenvector $r$ of $A(x,0)$ and a left eigenvector $\ell$
with $\ell r=1$. For $u\le x\le v$ form $K_\e(x)$ as the product
of $\delta\ell(a)\theta$, the factors
\[
 \ce^{-(S(t)-S(s))/\e}\ell(t)U_\e(t,s)r(s)
\]
for the crossing intervals $[s,t]$, and the transports
$\exp\int(\ell\partial_\e A(x,0)r-\ell r')\dd x$
on the remaining pieces up to $x$. In the opening example
the coupling comes entirely from the motion of the eigenvectors.

If $\ell(a)\theta\ne0$, then for some $\xi>0$,
\[
 \ce^{-S(u)/\e}y(u)=K_\e(u)(r(u)+O(\e))+O(\ce^{-\xi/\e}).
\]
If also $\e\log|K_\e(b)|\to0$, the first hit is within $O(\e^2)$
of the root near $b$ of $S(x)+\e\log(|K_\e(x)|/\delta)=0$.
For nonlinear systems we use the leading coefficient of the
frozen entrance orbit and a correction from the outgoing orbit.
An $O(\e)$ shift of another slow coordinate during entry can
change the first coupling term throughout the passage. We obtain
errors $O(\e^2)$ in position and $O(\e)$ in physical time
(Theorem~\ref{thm:return}\textup{(2), (3)}).
Corollary~\ref{cor:weak} also treats a first nonzero entrance
coefficient of positive integer order in $\e$.

The second singular value after normalization decays exponentially
on each fixed interval of positive length with a simple real
leader and a uniform gap. In the interior we need only a
subexponential upper bound. If the absolute remainder can mask
the product, we subtract a small solution with zero leading
component at $v$ and the actual slow and complementary fast data
at $u$. The signed difference along the leading line at $u$
then determines even order-one delays inside $[u,v]$.
A zero difference excludes return through $v$.

\subsection{How the modes exchange amplitude}
Kaklamanos, Kuehn, Popovi\'c and Sensi \cite[Theorem~1 and \S4]{KKPS}
study a single eigenline at a meeting of two rates and pose the
higher-dimensional problem. They use an angular equation to
choose between an immediate and a delayed switch of rates.
At a common zero allowed by their six conditions as read in
Section~\ref{sec:axis}, we test each balance with the switch
no later than the predicted first hit (Proposition~\ref{prop:axis}).
Both first returns tend to $1$, beyond the range of our bound
on secondary growth.
The immediate switch predicts $1/\sqrt2$. In the delayed case
the positive algebraic root precedes the required switch.

Hsu and Ruan \cite[preprint, Assumption~1]{HR} use invariant faces
to construct relaxation oscillations. Borsotti \cite[(3)--(18)]{Borsotti}
treats persistent nilpotent corrections and independent competing
blocks. Beldiman and Halanay \cite[Theorems~3.1 and 3.5]{BH} use
the Perron root for an irreducible transverse system and maximize
over feeding histories for acyclic nonnegative production.
With signed coupling a maximizing path can miss cancellation
between contributions of equal exponential order.

We compute the transfer in bounded frames and in frames
rescaled near a defective eigenvalue. In a bounded frame with
scalar growth and rotation in each block we integrate over the
ordered times of block changes. Suppose the rates $\mu_i$ are
uniformly bounded in $C^{r+1}$, $r\ge1$, with
$\max_{0\le m\le r}|(\mu_i-\mu_j)^{(m)}(x)|\ge c>0$ for all
$i\ne j$ and all $x$. For bounded coupling, after removing
growth at the pointwise maximum, the total absolute contribution
of $j$ changes is at most
\[
 C^{j+1}\e^{j/(r+1)}
 \big(\log(1/\e)\big)^{\mathbf1_{\{r=1\}}\lfloor j/2\rfloor}.
\]
This is sharp for each fixed $j$ without a minimum separation
(Theorem~\ref{thm:ordered}). In the three-mode system
\eqref{eq:triple} the leader changes at $-1\pm d$ for $d>0$.
In this case, with fixed nonzero couplings, the direct and
two-step terms have comparable moduli precisely when
$d^2/\e-\tfrac12\log(1/\e)=O(1)$.
For opposite signs we locate the zero of the full projection
in this range, including a correction from three-step paths
(Proposition~\ref{prop:triple}).

In Figure~\ref{fig:passage}(a) the leader changes twice while
$S$ decreases. For the example following Proposition~\ref{prop:triple}
take $a=-2$, $y(a)=\delta e_1$, $u=0.55$ and $v=0.64$. In panel (b) the
label on $i\to j$ is the coefficient of $\e$ in $A_{ji}$.
Both paths contribute to $\ce^{-S(v)/\e}e_3\T U_\e(v,a)e_1$.
We integrate over all ordered locations of the mode changes
in \eqref{eq:ordered}. Since the scalar growth factors are
positive, the contributions have opposite signs. At a zero of
the full projection the balance $S(b)=0$ still holds, yet there
is no return through $v$ (proof of Corollary~\ref{cor:mergehit}).
If we know only that one interval factor in $K_\e$ vanishes,
\eqref{eq:matchflat} gives an exponentially small upper bound
on the magnitude of the signed difference at $u$.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/passage.pdf}
\caption{Leading mode (strip) and two signed paths in \eqref{eq:triple}
for $0<d\le1/4$ (schematic, not to scale). A dashed arrow
denotes a negative coupling.}
\label{fig:passage}
\end{figure}

Oscillations within bounded blocks can also give exponential
loss. For the analytic linear pair \eqref{eq:complexpair} we
calculate two competing terms by contour integration. With fixed
frequency difference $0\le\nu\le5/2$ the limiting hit is
$\min(\sqrt{5+\nu^2},3)$. Varying $\nu$ with $\e$ near cancellation
gives every limit in $[3,4]$ and regions of no return through $4$
(Theorem~\ref{thm:frequency} and Corollary~\ref{cor:complexzeros}).

For Jordan blocks of maximal length $k\ge3$ satisfying
Definition~\ref{def:levels}
we rescale near the crossing to separate the change in integrated
growth from the loss in projection. Suppose the scale $\alpha$
of \eqref{eq:unfoldscale} gives $\eta=\e/\alpha^2\to0$ at
least as fast as a power of $\e$. For each fixed $K>0$,
Theorem~\ref{thm:weights} uses $O_K(1/\eta)$ iterated integrations
to compute the scaled transfer with relative error $O(\eta)$
plus absolute error $O(\exp(-K/\eta))$.

Consider a single reduced Jordan chain \eqref{eq:chainweight}
of length $k$ with distinct increasing real slopes. Suppose the
$(k,1)$ entry has order $\e^m$ with negative leading coefficient
at the crossing, $2m<k$. The other entries below the diagonal
are $O(\e^{p_{ij}})$ with $p_{ij}>m(i-j+1)/k$ throughout the
crossing interval. A conjugate pair leads between two turns.
Assume this is the sole leading crossing in
Theorem~\ref{thm:return}, with finite entrance order and terminal
interval $[u_T,v_T]$. For $k\ne4$, when the oscillatory factor
stays bounded away from zero, $x_\ext-b$ has order $\e^{2m/k}$
and sign opposite to $\cos(2\pi/k)$ (Theorem~\ref{thm:negative}
and \eqref{eq:negmove}). For all $k>2m$, including $k=4$,
we can approach cancellation by varying only $\e$. Some sequences
give no hit through $v_T$, and others realize each limit $b'\in[b,v_T)$
(Corollary~\ref{cor:reszeros}).

Related transition problems include nearby turning points
\cite[\S1]{FP}, stability-loss delay near exceptional points
\cite[\S I]{Milburn} and passage through two such points
\cite[\S I]{MMG}. H\"oller, Read and Harris
\cite[preprint, pp.~1--3]{Holler} consider loops in a fixed
Jordan stratum with the bottom left connection entry off the
nonpositive real axis. Christensen and Kristiansen
\cite[Theorem~1.2]{CK} compute exponentially small splitting at
analytic slow passage through a Hopf bifurcation. Here the
observable is the first hit of a fixed sphere from a prescribed
vector, which requires control of small projections down to
their zeros.

\subsection{When the integrated rate has a multiple zero}
Now let $\lambda(b)=0$, keeping a simple real leading line and
positive slow speed. In \cite[preprint, \S1]{HK} the slow motion
itself degenerates. Here there is no other evolving slow coordinate
near exit. Write $n\ge2$ for the order of the zero of $S$ and
choose $x=X(t)$ with $X(0)=b$, $S(X(t))=\alpha t^n$. Under
\eqref{eq:contactin} let $Y$ be the linear continuation and
$d_\e=\norm{Y(b)}/\delta$. For linear exit an odd $n$ always gives
contact. For even $n$ contact occurs exactly when $\log d_\e\ge H_*$
with $H_*$ as in \eqref{eq:heightthreshold}.

For the error bound \eqref{eq:logit} we need exact data.
Partition a short interval about zero at all zeros of $f^{(j)}$,
$1\le j<n$, where $f(t)=\e\log(\norm{Y(X(t))}/\delta)$.
The first cell $[l,r]$ with $f(l)f(r)\le0$ contains the first hit,
if one occurs. An endpoint zero gives the exact hit.
For an interior hit, the exact cell and the values of $f^{(j)}$
at both ends, $0\le j<n$, give a polynomial estimate with error
at most $C\e$ times the distance to the nearer endpoint
(Theorem~\ref{thm:contact}).

Suppose the first nonlinear term has degree $p+1$ throughout
the terminal neighborhood and nonzero projection $c$ on the
oriented leading line at $b$. On the incoming ray
\eqref{eq:ray} we scale the linear data by $d/d_\e>0$,
with $\e\log d\to0$ and no earlier hit. For small fixed
$\delta$ and then small fixed $T_0>0$, $c<0$ excludes return
through $X(T_0)$
(Lemma~\ref{lem:ncone}, \eqref{eq:nradial} and
Corollary~\ref{cor:actualinput}).

Now take $c>0$. The critical scale is $d\asymp\e^{(n-1)/(np)}$.
Odd $n$ always gives a return. For even $n$ there is a return
through $X(T_0)$ exactly for $d\ge d_{T_0}$. Here $d_{T_0}$ is
the unique height on this ray giving first hit at $X(T_0)$
(Theorem~\ref{thm:nmass}).

In this even case write $x_\ext=X(t_\ext)$. Let $I(t)$ be the
integral from $b$ to $X(t)$ of the unstable eigenvalue on the
positive frozen equilibrium branch.
If $\Delta=d/d_{T_0}-1\to0$ from above and
$-\e\log\Delta\to h_*\in[0,\infty]$, distinct rates
$0<h_*<I(T_0)$ give distinct interior limits $I^{-1}(h_*)$
of $t_\ext$. The limit is zero for $h_*=0$ and $T_0$ for
every $h_*\ge I(T_0)$ by \eqref{eq:lateexit}. We compute the
prefactor and clock (Theorem~\ref{thm:late} and
Corollary~\ref{cor:nclock}). Relative accuracy $O(\e)$ in $d$
alone cannot resolve exponentially small excesses.

\step{Organization}
Sections~\ref{sec:law}--\ref{sec:proof} prove the first-return law
and test its limits for two modes. Sections~\ref{sec:merging}--\ref{sec:frequency}
compute the transfer in bounded frames and
Sections~\ref{sec:groups}--\ref{sec:signed} treat Jordan groups.
For transverse exit, \eqref{eq:combined} combines powers and
\eqref{eq:wexit} compares growth with projection loss.
Section~\ref{sec:clockexample} gives the clock for the opening
example with another slow coordinate. The rotating planes in
Section~\ref{sec:frequency} require a separate norm test.
Sections~\ref{sec:contact}--\ref{sec:feedback} pass from
\eqref{eq:contactin} to nonlinear contact on the incoming ray.
Appendices~\ref{app:pair}--\ref{sec:criticalchain} prove the transfer
estimates, \ref{app:contact}--\ref{app:late} the nonlinear estimates
and \ref{app:checks} finite enclosures.

\step{Conventions and notation}
We use Euclidean norms and their operator norms, including on
complex spaces, unless otherwise specified. A left eigenvector is
a row acting linearly on columns. Orthogonal projections and
Hermitian parts use the usual conjugate transpose. All smooth
data are $C^\infty$ unless a finite regularity is specified.
We take $\e\downarrow0$, $h=\sqrt\e$, $\mathcal L=\log(1/\e)$,
$x_\pm=\max(\pm x,0)$ and $\log^+x=\max(\log x,0)$ for $x>0$,
with $\log^+0=0$. We write $A\asymp B$ for positive quantities
whose ratio is bounded above and away from zero, and $A\gg B$
when $B/A\to0$. A quantity flat in $\e$ is $O(\e^N)$ for every
fixed positive integer $N$. A leading eigenvalue has maximal
real part. A prime is a derivative in the current independent
variable.
\section{A first-return law in finite dimension}\label{sec:law}

Two short nonlinear passages determine the incident vector and
the final hit. Between them we measure linear growth per unit
displacement of the slow coordinate.

\subsection{Entry, exit and the rate per unit slow displacement}
In physical time consider the smooth real system
\begin{equation}\label{eq:physical}
 \dot x=\e g(x,z,y,\e),\qquad \dot z=\e H(x,z,y,\e),\qquad
 \dot y=Q(x,z,y,\e).
\end{equation}
Here $(x,z,y)\in\R\times\R^d\times\R^n$, $d\ge0$, $n\ge1$,
$g>0$ and $Q(x,z,0,\e)=0$. From $(a,w_0,\delta\theta)$,
$\norm\theta=1$, we seek the first hit of $\norm y=\delta$ for
$x>a$ after strict initial decrease. Fix $\delta>0$ small,
independently of $\e$. The data are defined near the compact
reduced orbit below for $0\le\e\le\e_0$.

On $y=0$ let $Z_x=(H/g)(x,Z,0,\e)$, $Z(a,w,\e)=w$.
Suppose $Z(x,w_0,0)$ exists on $[a,v]$. By smooth dependence
and backward integration, $z=Z(x,w,\e)$ defines local coordinates
along this orbit. For elapsed physical time $T$ with $T(a)=0$,
using primes for $x$ derivatives, we have
\begin{equation}\label{eq:straight}
 w'=G(x,w,y,\e),\qquad \e y'=F(x,w,y,\e),\qquad
 \e T'=k(x,w,y,\e),
\end{equation}
where $F=Q/g$, $k=1/g$ and $G=(D_w Z)^{-1}(H/g-Z_x)$, evaluated
at $z=Z(x,w,\e)$. Thus $F=G=0$ on $y=0$. The equations for $z,w$
are absent when $d=0$.

\begin{definition}\label{def:regular}
Write
\[
 A_0(x)=D_yF(x,w_0,0,0),\quad
 \lambda(x)=\max_{\mu\in\spec A_0(x)}\Re\mu,\qquad
 S(x)=\int_a^x\lambda(t)\dd t .
\]
A section $x$ is \emph{regular} if $\lambda(x)$ is a simple real
eigenvalue and all other eigenvalues have strictly smaller real part.
On each regular interval we use a smooth unit eigenvector $r$
and the left eigenvector $\ell$ with $\ell r=1$.
\end{definition}

We assume that $a$ is regular, and that there are $a<u<b<v$
with $[u,v]$ regular and
\begin{equation}\label{eq:delay}
 \lambda(a)<0,\quad S(x)<0\quad(a<x<b),\quad S(b)=0,\quad
 \lambda(x)>0\quad(u\le x\le v).
\end{equation}
To exclude a return due to an initial transient, require
\begin{equation}\label{eq:theta}
 \theta\T A_0(a)\theta<0,\qquad
 \norm{\ce^{s A_0(a)}\theta}<1\quad(s>0).
\end{equation}
To exclude hits by the remaining modes alone, assume some
smooth $\nu$ on $[u,v]$ satisfies
\begin{equation}\label{eq:budget}
 \begin{gathered}
 \max_{\mu\in\spec A_0(x),\ \mu\ne\lambda(x)}\Re\mu
       <\nu(x)<\lambda(x),\\
 \max_{u\le x\le v}\left(S(u)+\int_u^x\nu(t)\dd t\right)<0 .
 \end{gathered}
\end{equation}
Set $\max\varnothing=-\infty$. One can take $\nu=\lambda-\eta>0$
for small constant $\eta$ and $v$ sufficiently close to $b$, or
$\nu=0$ as long as all other rates are negative. We need no
gap between the regular end intervals.

\subsection{Data from the two ends}
During entry, a change of order $\e$ in $w$ can alter the leading
coupling. We specify the value of $w$ at which to linearize, including
higher orders that can matter at a cancellation.

\begin{construction}\label{con:entry}
Let $Y_a'=F(a,w_0,Y_a,0)$ in the variable $s$, with
$Y_a(0)=\delta\theta$. Put
\begin{align}
 E_a&=\lim_{s\to\infty}\ce^{-\lambda(a)s}\ell(a)Y_a(s),\qquad
 w_1=\int_0^\infty G(a,w_0,Y_a(s),0)\dd s,\notag\\
 J_a&=\int_0^\infty\big(k(a,w_0,Y_a(s),0)-k(a,w_0,0,0)\big)\dd s .
 \label{eq:in}
\end{align}
Choose a smooth $X$ on $[0,\infty)$ equal to $a+t$ for small
$t\ge0$, constant for large $t$, with range in a sufficiently small
attracting interval at $a$. From $(W,Y)(0)=(w_0,\delta\theta)$ solve
\[
 W_s=\e G(X(\e s),W,Y,\e),\qquad
 Y_s=F(X(\e s),W,Y,\e).
\]
Use $w_*(\e)=W(+\infty)$ to define
\begin{equation}\label{eq:effective}
 A(x,\e)=D_yF(x,w_*(\e),0,\e)
        = A_0(x)+\e A_1(x)+O(\e^2).
\end{equation}
\end{construction}

By Lemma~\ref{lem:entrance} these integrals converge,
$w_*$ is smooth with $w_*'(0)=w_1$ and its dependence on $X$
is exponentially small. Thus $A_1$ includes $D_wD_yF\,w_1$.
For $d=0$ we linearize on the invariant axis.

At the other end, for each $p\in[u,v]$ and sign $\sigma=\pm1$
we use the orbit
\begin{equation}\label{eq:end}
 Y_p'=F(p,w_0,Y_p,0),\qquad
 Y_p(s)=\sigma r(p)\ce^{\lambda(p)s}
       +O(\ce^{2\lambda(p)s})\quad (s\to-\infty).
\end{equation}
Write $\tau_p$ for its first hit of the radius $\delta$.
The dependence on $\sigma$ is understood in
\begin{align}
 w_p&=\int_{-\infty}^{\tau_p}G(p,w_0,Y_p(s),0)\dd s,\notag\\
 J_p&=\int_{-\infty}^{\tau_p}
        \big(k(p,w_0,Y_p(s),0)-k(p,w_0,0,0)\big)\dd s .
 \label{eq:out}
\end{align}
These data are smooth in $p$. Indeed, with
$N_p(Y)=F(p,w_0,Y,0)-A_0(p)Y$, the required solution is the
fixed point of
\begin{equation}\label{eq:frozenout}
 Y(s)=\sigma r(p)\ce^{\lambda(p)s}
       +\int_{-\infty}^s\ce^{(s-t)A_0(p)}N_p(Y(t))\dd t.
\end{equation}
The gap gives $\norm{\ce^{tA_0(p)}}\le C\ce^{\lambda(p)t}$
for $t\ge0$. Since $D N_p=O(\norm Y)$, \eqref{eq:frozenout}
contracts the ball of radius two for
$\sup_{s\le s_0}\ce^{-\lambda(p)s}\norm{Y(s)}$ if $s_0$
is sufficiently negative. Conversely, \eqref{eq:end} gives
\eqref{eq:frozenout} by integration from $-\infty$. In the
variable $\lambda(p)s$ the weight is fixed. Derivatives of
the semigroup cost polynomial factors in the time difference,
integrable against the extra exponential from $N_p$. Thus we
may differentiate the contraction in $p$. By \eqref{eq:end}
and the equation the norm increases strictly near $-\infty$,
so $\tau_p=(\log\delta)/\lambda(p)+O(\delta)$ uniformly. Use
\[
 k_0(x)=k(x,w_0,0,0),\qquad
 k_1(x)=\partial_\e k(x,w_0,0,0)+D_w k(x,w_0,0,0)w_1
\]
for the two terms of the clock on the displaced orbit.

\subsection{Two ways to measure the transmitted amplitude}
To transport the incident vector we use the fundamental matrix
$U_\e(x,t)$ of
\begin{equation}\label{eq:linear}
 \e y'=A(x,\e)y,\qquad U_\e(t,t)=\Id .
\end{equation}
Choose finitely many disjoint fixed intervals
$I_j=[s_j,t_j]\subset(a,u)$ of positive length with regular endpoints
and regular complement. One interval can contain all crossings.
To allow for changes in growth there, let $\lambda_\e^*$ be real,
integrable and equal to $\lambda$ off the $I_j$, with
$\int_a^v|\lambda_\e^*-\lambda|=o(1)$.
Write
\begin{equation}\label{eq:phase}
 \begin{aligned}
  S^*(x)&=\int_a^x\lambda_\e^*(z)\dd z,\qquad
  V^*(x,t)=\ce^{-(S^*(x)-S^*(t))/\e}U_\e(x,t),\\
  V_\e(x,t)&=\ce^{-(S(x)-S(t))/\e}U_\e(x,t).
 \end{aligned}
\end{equation}
Both normalized matrices compose as propagators.

\begin{construction}\label{con:product}
On a regular complementary interval from $t$ to $x$ use the map
\begin{equation}\label{eq:regular}
 \cT(x,t)=r(x)\exp\left(\int_t^x c(z)\dd z\right)\ell(t),
 \qquad c=\ell A_1r-\ell r'.
\end{equation}
Across $I_j$ use
\begin{equation}\label{eq:factor}
 D_j=\ell(t_j)V^*(t_j,s_j)r(s_j),\qquad
 D_j r(t_j)\ell(s_j).
\end{equation}
Let $P_\e(x,a)$ be the ordered product for $u\le x\le v$,
earliest factor on the right. Define
\begin{equation}\label{eq:K}
 K_\e(x)=E_a\ell(x)P_\e(x,a)r(a),\qquad
 \mathcal C(x)=\exp\left(\int_u^x c(t)\dd t\right).
\end{equation}
Equivalently,
\[
 K_\e(u)=E_a\exp\left(\int_{[a,u]\setminus\bigcup_j I_j}c\right)
             \prod_j D_j,\qquad
 K_\e(x)=\mathcal C(x)K_\e(u).
\]
\end{construction}

All eigenvector signs cancel in $K_\e$ except that on $[u,v]$.
The choice of $\lambda_\e^*$ cancels in $\ce^{S^*(x)/\e}K_\e(x)$.
For $E_a\ne0$, apply \eqref{eq:matchflat} to two subdivisions
with the same $S^*(u)$ and terminal orientation. Their products
at $u$ differ by $O(\e|K_\e(u)|)+O(\ce^{-\xi/\e})$ for some $\xi>0$.
Each $D_j$ includes all modes on $I_j$. In particular propagation
between two moving crossings need not be close to rank one.

The leading component can vanish at $u$ and be nonzero at $v$.
To test cancellations we subtract a small solution with zero
leading component at $v$.

\begin{construction}\label{con:mixed}
Use the actual data $(w(u),y(u))$ and put $\Pi=\Id-r\ell$ on $[u,v]$.
By \eqref{eq:budget}, for some fixed $\chi,c_0>0$ and small $\e$,
\begin{equation}\label{eq:weight}
 \Omega(x)=\exp\left(\frac{S^*(u)+\chi+\int_u^x\nu(t)\dd t}{\e}\right)
             \le\ce^{-c_0/\e}\quad(u\le x\le v).
\end{equation}
Use the solution $(w^\circ,y^\circ)$ of \eqref{eq:straight} with
$\norm{y^\circ}\le\Omega$ and
\begin{equation}\label{eq:mixed}
 w^\circ(u)=w(u),\qquad
 \Pi(u)y^\circ(u)=\Pi(u)y(u),\qquad \ell(v)y^\circ(v)=0 .
\end{equation}
The signed amplitude can depend on the observation endpoint $v$.
With $v$ fixed write $\mathcal A_\e=\mathcal A_{\e,v}$, where
\begin{equation}\label{eq:amplitude}
 \mathcal A_{\e,v}=\ce^{-S^*(u)/\e}\ell(u)(y(u)-y^\circ(u)),\qquad
 \mathcal D_\e=-\e\log|\mathcal A_\e|,
\end{equation}
with $\mathcal D_\e=+\infty$ at zero.
\end{construction}

Lemma~\ref{lem:reference} proves that the small solution exists and
is independent of the weight. Thus \eqref{eq:amplitude} uses no
knowledge of the return. For \eqref{eq:linear} it reduces to
\begin{equation}\label{eq:quotient}
 \mathcal A_\e=\ce^{-S^*(u)/\e}
    \frac{\ell(v)V_\e(v,u)y(u)}{\ell(v)V_\e(v,u)r(u)} .
\end{equation}
Indeed the difference at $u$ is parallel to $r(u)$ and the
denominator is $\mathcal C(v)+O(\e)$ by Lemma~\ref{lem:ends}.

\subsection{The first hit and its error}
We compare the two amplitudes and use each to locate the first
hit and compute its physical time.

\begin{theorem}\label{thm:return}
Consider \eqref{eq:physical}--\eqref{eq:straight} with $a$ and
$[u,v]$ regular, $a<u<b<v$, and assume
\eqref{eq:delay}--\eqref{eq:budget}. Use
Constructions~\ref{con:entry}--\ref{con:mixed} with \eqref{eq:phase}.
Fix $b<h_0<v$. For every sufficiently small fixed $\delta>0$
the following hold for all sufficiently small $\e>0$.

\textup{(1)} The solution stays inside the tube on $(a,u]$.
If $E_a\ne0$, then for some $\xi>0$
\begin{equation}\label{eq:matchflat}
 \begin{aligned}
 \ce^{-S^*(u)/\e}y(u)
    &= K_\e(u)\big(r(u)+O(\e)\big)+O(\ce^{-\xi/\e}),\\
 \mathcal A_\e&=K_\e(u)(1+O(\e))+O(\ce^{-\xi/\e}).
 \end{aligned}
\end{equation}
In particular, if $\ell(a)\theta\ne0$ then
$E_a=\delta\ell(a)\theta+O(\delta^2)\ne0$.

\textup{(2)} For any entrance satisfying \eqref{eq:theta}, if
$\mathcal D_\e\le S^*(h_0)$, set $L_\e(x)=\mathcal A_\e\mathcal C(x)$.
There is a unique $p\in[u,v]$ satisfying
\begin{equation}\label{eq:joinroot}
 S^*(p)=-\e\log|L_\e(p)|.
\end{equation}
With $\sigma=\sgn L_\e(p)$ in \eqref{eq:end} the first hit is
transverse and
\begin{align}
 x_\ext&=p+\e\tau_p+O(\e^2),&
 y_\ext&=Y_p(\tau_p)+O(\e),\label{eq:return}\\
 w_\ext&=w_0+\e(w_1+w_p)+O(\e^2),&
 z_\ext&=Z(x_\ext,w_\ext,\e).\label{eq:slowreturn}
\end{align}
The elapsed physical time is
\begin{equation}\label{eq:clock}
 T_\ext=\frac1\e\int_a^p k_0(x)\dd x+k_0(p)\tau_p
   +\int_a^p k_1(x)\dd x+J_a+J_p+O(\e).
\end{equation}
For each fixed $u\le h_1<h_0$ and all sufficiently small
$\e$, $\mathcal D_\e>S^*(h_0)$ excludes a return through $h_1$.
At $\mathcal A_\e=0$ there is no return through $v$.

\textup{(3)} If $E_a\ne0$ and $\e\log|K_\e(b)|=o(1)$, one may
use $L_\e=K_\e$ throughout \textup{(2)} for the root, sign and
hit estimates. Then $p\to b$. Relative errors $O(d_\e)$,
$d_\e=o(1)$, in the finitely many nonzero $D_j$ add
$O(\e d_\e)$ to the position error and $O(d_\e)$ to the physical
time error, with the errors in $y,w$ unchanged.
\end{theorem}

The estimates hold along any sequence satisfying the hypotheses.
Constants may depend on the fixed radius, entrance and sections.
For smooth families on compact parameter sets require the same
hypotheses with fixed cuts, uniform gaps on the regular pieces,
strict margins in
\eqref{eq:budget} and uniform $L^1$ convergence in \eqref{eq:phase}.
For the product estimates require $|E_a|\ge c_0>0$ uniformly and
in \textup{(3)} uniform logarithmic convergence. Then the constants
are uniform. The parameter may vary with $\e$, with all data,
including $b$ and the normalization, taken at its current value.

For instance, for a linear fast equation with $d=0$ and
$S^*=S$, if $K_\e(b)=\delta\e^\beta(C+o(1))$ with $C\ne0$, then
$\tau_p=\log\delta/\lambda(p)$ and
\begin{equation}\label{eq:shift}
 x_\ext=b+\frac{\e}{\lambda(b)}
            \big(\beta\log(1/\e)-\log|C|\big)+o(\e).
\end{equation}
The exponents in a product of powers add. For $E_a\ne0$,
\eqref{eq:matchflat} gives
\[
 |\mathcal A_{\e,v}|\ge(1-C\e)|K_\e(u)|-C\ce^{-\xi/\e}.
\]
This bound can be nonpositive. In particular, $D_j=0$ implies
only exponential smallness of $\mathcal A_{\e,v}$. For exact
vanishing use \eqref{eq:amplitude} at the chosen $v$.

To see why the test needs \eqref{eq:budget}, take in
\eqref{eq:linear} $A=\diag(x,2x)$,
$a=-1$, $\theta=e_1$. Then $b=1/\sqrt2$ and the exact return is
at $1$. On $0<u<b<v$ the given solution has zero leading
component at $v$. For $v\ge1$ the lower rate $x$ gives
$S(u)+\int_u^1 x\dd x=u^2/2>0$, violating \eqref{eq:budget}.
\section{Proof of the first-return law}\label{sec:proof}

Lemmas~\ref{lem:entrance} and~\ref{lem:entrycut} determine $w_*$
and exclude a hit during entry. On closed subintervals of $(a,u]$,
the strict negativity of $S$ offsets the possible subexponential
growth in \eqref{eq:subexpo}. This allows us to control the
nonlinear error after normalization (Lemma~\ref{lem:middle}).
For $E_a\ne0$ we obtain the signed product by retaining one
dominant singular direction on each fixed regular end piece
of $I_j$ and all modes in between (Lemma~\ref{lem:ends}).

When $\e\log|K_\e(b)|=o(1)$ we can absorb the absolute remainder
in \eqref{eq:matchflat} into the relative error. To test for
cancellation we solve for $y^\circ/\Omega$. By \eqref{eq:budget}
only $\lambda-\nu$ has positive real part among the fast rates
at order zero. We therefore integrate the leading equation back
from $v$ in Figure~\ref{fig:matching}(a).

Since $\Pi(u)y^\circ(u)=\Pi(u)y(u)$ in \eqref{eq:mixed},
$y(u)-y^\circ(u)$ is parallel to $r(u)$. If $\mathcal A_\e=0$,
uniqueness gives $y=y^\circ$ through $v$. Otherwise we divide
$y-y^\circ$ by $\ce^{S^*/\e}|\mathcal A_\e|\mathcal C$.
This factor increases since $\lambda+\e c>0$. For
$\mathcal D_\e>S^*(h_0)$ it stays exponentially small through
every fixed $h_1\in[u,h_0)$. For $\mathcal D_\e\le S^*(h_0)$ it
reaches one at the root $p$ of \eqref{eq:joinroot} in panel (b).
In panel (c) the frozen orbit with sign $\sgn\mathcal A_\e$
first reaches radius $\delta$ at $\tau_p<0$. Comparison with
this orbit gives $x_\ext-p=\e\tau_p+O(\e^2)$ in \eqref{eq:return}.
By $\e T'=k$ the position error contributes $O(\e)$ to the
clock \eqref{eq:clock}. The two end passages give $J_a+J_p$.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/matching.pdf}
\caption{Schematic for $0<\mathcal D_\e\le S^*(h_0)$ in
Theorem~\ref{thm:return}\textup{(2)}. Arrows give the integration
directions in Lemma~\ref{lem:reference}. Circles mark the matching
point $p$ and the frozen hit at $\tau_p$.}
\label{fig:matching}
\end{figure}

\subsection{Propagation between regular sections}\label{sec:elim}
To separate spectral groups, let $B$ be smooth on a compact
interval with $\max\Re\spec B\le-\eta<0$. For
$\e Y'=(B+O(\e))Y$ the propagator is bounded by
$C\ce^{-\eta_1(x-t)/\e}$ for some $\eta_1>0$. Indeed,
\begin{equation}\label{eq:metric}
 Q_B=\int_0^\infty \ce^{s B\T}\ce^{s B}\dd s,\qquad
 B\T Q_B+Q_B B=-\Id
\end{equation}
defines a positive definite matrix by Jordan form. The Lyapunov
operator is invertible by triangularization, so $Q_B,Q_B^{-1},Q_B'$
are bounded and $\e(Y\T Q_B Y)'=(-1+O(\e))\norm Y^2$.
Continuous, piecewise smooth $B$ with bounded one-sided derivatives
suffices. For complex matrices use adjoints.

Without spectral separation, \eqref{eq:effective} still gives
\begin{equation}\label{eq:subexpo}
 \sup_{a\le t\le x\le v}\norm{V^*(x,t)}
       \le \exp(o(1)/\e).
\end{equation}
For $\eta>0$ approximate $\lambda$ from above by a smooth
$\lambda_\eta$ with $\eta\le\lambda_\eta-\lambda\le3\eta$.
Applying \eqref{eq:metric} to $A_0-\lambda_\eta\Id$ gives
\[
 \e\log\norm{V^*(x,t)}
 \le\e\log C_\eta+3\eta(v-a)+\int_a^v|\lambda_\e^*-\lambda|.
\]
Take $\limsup_{\e\to0}$ and then let $\eta\downarrow0$.
For compact families a finite cover with a common majorant on
each set suffices, increasing $3$ if necessary.

For some calculations we have the stronger bound
\begin{equation}\label{eq:poly}
 \norm{V^*(x,t)}\le C\e^{-M}\quad(t\le x)
\end{equation}
on a given interval, for a fixed $M\ge0$. A perturbation
$O(\e^{N+1})$ of the coefficient in \eqref{eq:linear}, at
unchanged normalization, then changes the propagator by
\begin{equation}\label{eq:duhamel}
 O(\e^{N-2M})\qquad(N>M).
\end{equation}
In fact variation of constants and Gronwall's inequality first
bound the perturbed propagator by
$C\e^{-M}\exp(C(v-a)\e^{N-M})$. Substitution in the difference
integral proves \eqref{eq:duhamel}.

We apply this estimate to eliminate separated modes. Locally
a fixed contour encloses a separated group, giving a smooth
projection $P$ by integration of $(z\Id-A_0)^{-1}/(2\pi i)$
as seen in Jordan form. We project a basis at one point and
continue the resulting columns $R$ in the range of $P$ using
$PP'P=0$. We take real frames for conjugation-invariant groups.
The continuation equation and the transformed coefficient
in the combined frame $y=\mathcal R Y$ are
\begin{equation}\label{eq:frame}
 R'=[P',P]R,\qquad
 \mathcal R^{-1}A\mathcal R-\e\mathcal R^{-1}\mathcal R'.
\end{equation}
The latter has block diagonal leading term $H=\diag(H_1,H_2)$. If orders below
$j$ are block diagonal, the additional change $Y=(\Id+\e^j X)Z$
adds $[H,X]$ to the current coefficient $J_j$ of order $j$.
We take $X_{aa}=0$ and solve
\begin{equation}\label{eq:sylvester}
 H_a X_{ab}-X_{ab} H_b=-(J_j)_{ab},\qquad a\ne b .
\end{equation}
Triangularization over $\mathbb C$ gives nonzero diagonal
entries, the differences of eigenvalues of the two blocks.
Hence $X$ is uniquely determined, smooth and real in a real
frame. The first corrections are the diagonal blocks of
$\mathcal R^{-1}A_1\mathcal R-\mathcal R^{-1}\mathcal R'$.
Write $R,L$ for the leading columns of $\mathcal R$ and
corresponding rows of $\mathcal R^{-1}$. Subsequent changes
are $\Id+O(\e)$. If \eqref{eq:poly} holds for the block diagonal
equation with $M$ independent of reduction order, we can control
the residual to any algebraic order by \eqref{eq:duhamel}.
This need not suffice for an exponentially small matrix element.

We obtain a relative estimate with an exponentially small
remainder by using only regular intervals at the ends.
\begin{lemma}\label{lem:ends}
On a compact regular interval, uniformly for $t\le x$,
\begin{equation}\label{eq:gapped}
 \begin{aligned}
 V_\e(x,t)&=\cT(x,t)+O(\e+\ce^{-\eta_1(x-t)/\e}),\\
 V_\e(x,t)r(t)&=\cT(x,t)r(t)+O(\e)
 \end{aligned}
\end{equation}
for some $\eta_1>0$. If $s<t$ have disjoint fixed regular
neighborhoods inside $[s,t]$, set $D=\ell(t)V^*(t,s)r(s)$.
Then for some $\xi>0$,
\begin{equation}\label{eq:endfilter}
 V^*(t,s)=D\big(r(t)\ell(s)+O(\e)\big)+O(\ce^{-\xi/\e}).
\end{equation}
\end{lemma}
\begin{proof}
On a regular interval, separation through order one gives the
scalar $\lambda+\e c+O(\e^2)$ and, after subtracting $\lambda$,
a stable complement. Apply \eqref{eq:metric} to this complement
and \eqref{eq:duhamel} with $M=0,N=1$ to the residual. This gives
\eqref{eq:gapped} since $r(t)$ has complementary component $O(\e)$
in the reduced frame.

On a fixed regular piece of positive length the first singular
value of $V_\e$ is bounded above and below by positive constants.
For $n\ge2$ consider its exterior square. The generator at
order zero acts by
\[
 z\wedge w\longmapsto A_0z\wedge w+z\wedge A_0w-2\lambda z\wedge w .
\]
Its eigenvalues are sums of two differently indexed eigenvalues
of $A_0$ minus $2\lambda$, by triangularization. Hence the exterior
square has exponentially small norm by \eqref{eq:metric}. This
norm is the product of the first two singular values by singular
value decomposition, so the second one is exponentially small.
For $n=1$ the matrix already has rank one.

Apply this argument to fixed pieces at $s,t$. By
\eqref{eq:gapped} the right singular row at the input and the
left singular column at the output are parallel, to error $O(\e)$,
to $\ell(s)$ and $r(t)$ respectively. Normalize their pairings with
$r(s)$ and $\ell(t)$ to one. The product of the two rank-one
terms with the intervening matrix has these outer factors.
By \eqref{eq:subexpo}, all terms containing a discarded singular
value are still exponentially small. Changing to $V^*$ on the end
pieces costs at most $\exp(o(1)/\e)$. Pairing the product with
$\ell(t)$ and $r(s)$ identifies the multiplier up to an exponentially
small error and proves \eqref{eq:endfilter}.
\end{proof}

In particular the directional errors in \eqref{eq:endfilter} are
relative to $D$ even when two internal contributions nearly cancel.
The same proof works for a family of intervals if their end pieces
have lengths bounded below, uniform gaps and uniformly bounded
smooth data, and \eqref{eq:subexpo} is uniform.

\subsection{The incident solution at a fixed section}
At entry, exponential convergence in Construction~\ref{con:entry}
will allow projection at a fixed section without a logarithmic loss.

\begin{lemma}\label{lem:entrance}
For all sufficiently small fixed $\delta>0$, the solution $Y_a$
stays strictly inside the tube for $s>0$ and
\begin{equation}\label{eq:frozenin}
 Y_a(s)=\ce^{\lambda(a) s}
 \big(E_a r(a)+O(\ce^{-\omega_0 s})\big),\qquad
 E_a=\delta\ell(a)\theta+O(\delta^2)
\end{equation}
for some $\omega_0>0$. Construction~\ref{con:entry} defines a smooth vector $w_*(\e)$ with
$w_*(0)=w_0$ and $w_*'(0)=w_1$ such that on a fixed short attracting
interval
\begin{equation}\label{eq:tracking}
 \norm{w(a+\e s)-w_*(\e)}\le C\e\ce^{-\omega_0 s}.
\end{equation}
Its Taylor series is independent of how the equations are continued
past this interval.
\end{lemma}
\begin{proof}
We estimate the frozen orbit, construct the displaced slow coordinate,
and justify its expansion at $\e=0$.

\step{Step 1. The frozen orbit}
The simple leading eigenvalue gives
$\norm{\ce^{s A_0(a)}}\le C\ce^{\lambda(a) s}$ for $s\ge0$ and an extra
factor $\ce^{-2\omega_0 s}$ on the complementary subspace for small $\omega_0>0$.
The integral equation with quadratic remainder gives
$\norm{Y_a(s)}\le C\delta\ce^{\lambda(a) s}$ by a bootstrap, since
$\int_0^\infty\ce^{\lambda(a) s}\dd s<\infty$. With
$N_a(Y)=F(a,w_0,Y,0)-A_0(a)Y$, projection onto $\ell(a)$ gives
\[
 E_a=\delta\ell(a)\theta+
 \int_0^\infty\ce^{-\lambda(a) s}\ell(a) N_a(Y_a(s))\dd s .
\]
The integrand is $O(\delta^2\ce^{\lambda(a) s})$.
The complementary convolution gives
\eqref{eq:frozenin} upon decreasing $\omega_0$. The norm decreases initially by
\eqref{eq:theta}, uniformly for $Y_a/\delta$ at small $\delta$.
On a compact interval away from zero use
$Y_a(s)/\delta=\ce^{sA_0(a)}\theta+O(\delta)$ and \eqref{eq:theta}.
The exponential bound covers the tail.

\step{Step 2. The slow displacement}
Consider $W,Y$ from Construction~\ref{con:entry}.
In a fixed Lyapunov metric for $A_0(a)$, the matrix $D_yF$ is strictly
dissipative throughout a small neighborhood. Hence
$\norm{Y}\le C\delta\ce^{-2\omega_0 s}$ and
$\norm{W-w_0}\le C\e\delta$ by $G=O(\norm Y)$, with $\omega_0$ decreased
if necessary. These bounds ensure continuation. Set
\begin{equation}\label{eq:wstar}
 w_*(\e)=w_0+\e\int_0^\infty G(X(\e s),W(s),Y(s),\e)\dd s .
\end{equation}
If $X(u)=a+u$ on $[0,d_0]$, the tail bound proves
\eqref{eq:tracking} for $0\le s\le d_0/\e$.

\step{Step 3. Differentiation in the small parameter}
At each order $j\ge1$ the derivatives
$(U,V)=\partial_\e^j(W,Y)$ have zero initial data and satisfy
\[
 U_s=\e G_w U+\e G_y V+R_1,\qquad
 V_s=F_w U+F_y V+R_2 .
\]
Here $G_w,F_w=O(\delta\ce^{-2\omega_0 s})$. Inductively
$R_i=O(P_j(s)\ce^{-\omega_0 s})$ for a polynomial $P_j$, since
all derivatives without $y$ differentiation vanish at $y=0$
and differentiating $X(\e s)$ costs only powers of $s$.
With $U^*=\sup_{[0,s]}\norm U$, stability of $F_y$ gives
$\norm{V(s)}\le C(P_j(s)+\delta U^*)\ce^{-\omega_0 s}$
after increasing $P_j$. Thus $U^*\le C_j+C\e\delta U^*$ by
integration. This closes the induction and permits differentiation
of \eqref{eq:wstar}, giving $w_*'(0)=w_1$. Two continuations agree
up to some $d_0/\e$, so their limits differ exponentially little.
\end{proof}

If $E_a=0$, higher orders can still excite the leading line.
We determine them with a corrected left eigenvector.

\begin{construction}\label{con:weak}
In a small attracting interval at $a$ solve formally for the row
$\widehat\ell=\ell+\sum_{i\ge1}\e^i\ell_i$ and scalar
$\alpha=\lambda+\sum_{i\ge1}\e^i\alpha_i$ in
\begin{equation}\label{eq:dualrow}
 \e\widehat\ell'+\widehat\ell A=\alpha\widehat\ell,\qquad \widehat\ell r=1 .
\end{equation}
At order $i$ the new terms are $\ell_i(A_0-\lambda\Id)-\alpha_i\ell$.
Evaluation on $r$ determines $\alpha_i$, then $\ell_i r=0$ and
the spectral gap determine $\ell_i$. In particular $\alpha_1=c$.
With $x_s=X(\e s)$ and
$N(s)=F(x_s,W(s),Y(s),\e)-A(x_s,\e)Y(s)$, let $E_i$ be the
coefficient of $\e^i$ in the Taylor expansion of
\begin{equation}\label{eq:entercoeff}
 \widehat\ell(a,\e)\delta\theta+
 \int_0^\infty\exp\left(-\int_0^s\alpha(x_t,\e)\dd t\right)
                    \widehat\ell(x_s,\e)N(s)\dd s .
\end{equation}
Truncate $\widehat\ell,\alpha$ at any fixed order at least $i$. Thus
$E_0=E_a$ by projection of the frozen equation.
\end{construction}

Fix $a_0>a$ before all $I_j$, close enough that $[a,a_0]$ is
regular and attracting and $X(t)=a+t$ for $0\le t\le a_0-a$.

\begin{lemma}\label{lem:entrycut}
For sufficiently small fixed $\delta$ and then small $\e$ the
coefficients in Construction~\ref{con:weak} are well defined and
independent of $X$. There is no hit on $(a,a_0]$. If $E_m$ is
the first nonzero coefficient then
\begin{equation}\label{eq:entrycut}
 \ce^{-S(a_0)/\e}y(a_0)
     =\e^m\big(E_m\cT(a_0,a)r(a)+O(\e)\big).
\end{equation}
If all $E_i$ vanish, the left side is $O(\e^N)$ for every fixed $N$.
In either case
\begin{equation}\label{eq:entrytime}
 \frac1\e\int_a^{a_0}
  \big(k(x,w(x),y(x),\e)-k(x,w_*(\e),0,\e)\big)\dd x
     =J_a+O(\e).
\end{equation}
\end{lemma}
\begin{proof}
We bound the tails, integrate the row equation and estimate the
complement.

\step{Step 1. Decay of the integrands}
Let $d_a=-\lambda(a)$ and $0<\omega<d_a/4$. Near entry the
fixed metric \eqref{eq:metric} for $A_0(a)+(d_a-\omega/2)\Id$
gives decay at rate $d_a-3\omega/4$ for $F_y$ and for $Y$.
Using the tail of \eqref{eq:wstar} and the induction in
Lemma~\ref{lem:entrance}, for each fixed $j\ge0$ we get
\[
 \partial_\e^j(Y,W-w_*)=O_j(\ce^{-(d_a-\omega)s}),\qquad
 \partial_\e^j N=O_j(\ce^{-2(d_a-\omega)s}).
\]
The spare $\omega/4$ absorbs polynomial factors, and $N$
factors smoothly into terms $Y_iY_l$ and $(W-w_*)_iY_l$.
The exponential in \eqref{eq:entercoeff} and each fixed
derivative are $O_j(\ce^{(d_a+\omega)s})$ on shrinking the
neighborhood. Thus \eqref{eq:entercoeff} is differentiable to
all orders, with derivatives at zero independent of $X$ since
this holds for each fixed $s$. The clock integrand in $s$ and
its first derivative decay exponentially as well. Extension
to infinity and expansion at zero give \eqref{eq:entrytime}.
The tail bound and $C^1$ convergence on compact $s$ intervals to
$Y_a$ with its strict initial decrease exclude earlier hits.

\step{Step 2. The scalar projection}
Put $v_\e=\ce^{-S/\e}y$ on $[a,a_0]$. Its forcing in $s$ is
$\ce^{-S(x_s)/\e}N(s)=O(\ce^{-(d_a-3\omega)s})$, so $v_\e$
is bounded by \eqref{eq:gapped}. Denote the integrating factor
in \eqref{eq:entercoeff} by $B(s)$ and truncate \eqref{eq:dualrow}
at $j\ge1$. Since $\alpha-\lambda=O(\e)$,
$B(s)\norm{Y(s)}=O(1)$ up to $s=(a_0-a)/\e$. Thus
$(B\widehat\ell Y)_s=B\widehat\ell N+O(\e^{j+1})$ there.
Integration costs $O(\e^j)$ in the residual. On the last half
of $[a,a_0]$ the omitted tail in \eqref{eq:entercoeff} is
exponentially small, giving
\[
 \widehat\ell(x,\e)v_\e(x)=\exp\left(\int_a^x c(t)\dd t+O(\e)\right)
       \left(\sum_{i=0}^{j-1}E_i\e^i+O(\e^j)\right).
\]

\step{Step 3. The complementary modes}
On the range of $\Id-r\widehat\ell$, smooth coordinates give
$(A_0-\lambda\Id)|_{\ker\ell}$ at order zero, with frame and
coupling terms $O(\e)$ in $s$ time. On the last half of $[a,a_0]$
the nonlinear forcing is exponentially small. By \eqref{eq:metric}
the complementary part at $a_0$ is at most
$C\ce^{-\xi/\e}+C\e\sup|\widehat\ell v_\e|$ for some $\xi>0$,
taking the supremum over this half. Use $j=m+1$ for
\eqref{eq:entrycut}, or arbitrary $j$ if all coefficients vanish.
\end{proof}

\subsection{The small solution in the interior and at exit}
On $[a_0,u]$ the strict negativity of $S$ compensates for the
possible growth in \eqref{eq:subexpo}.

\begin{lemma}\label{lem:middle}
Put $v_\e^*(x)=\ce^{-S^*(x)/\e}y(x)$. For some $\xi>0$,
uniformly on $[a_0,u]$,
\begin{equation}\label{eq:mid}
 v_\e^*(x)=V^*(x,a_0)v_\e^*(a_0)+O(\ce^{-\xi/\e}),\qquad
 \norm{w(x)-w_*}+\norm{y(x)}=O(\ce^{-\xi/\e}).
\end{equation}
\end{lemma}
\begin{proof}
For some $d_0>0$, $S^*\le-4d_0$ there by \eqref{eq:delay} and
$\norm{S^*-S}_\infty=o(1)$. Decrease $d_0$ so that
$\norm{w(a_0)-w_*}\le\ce^{-4d_0/\e}$ by \eqref{eq:tracking}.
As long as $\norm{v_\e^*}\le\ce^{d_0/\e}$, integration of
$G=O(\norm y)$ gives $\norm{w-w_*}+\norm y=O(\ce^{-3d_0/\e})$.
The error in $\e(v_\e^*)'-(A-\lambda_\e^*\Id)v_\e^*$ is at most
$C(\norm{w-w_*}+\norm y)\norm{v_\e^*}$ almost everywhere.
By \eqref{eq:subexpo} its contribution to the solution is
$O(\ce^{-d_0/\e})$. Lemma~\ref{lem:entrycut} and \eqref{eq:subexpo}
bound the linear term by $\exp(o(1)/\e)$. Continuity closes the
estimate.
\end{proof}

By \eqref{eq:mid}, \eqref{eq:subexpo} and \eqref{eq:weight},
$\norm{y(u)}/\Omega(u)\le\ce^{-\chi/(2\e)}$. This is the
smallness needed for the boundary data in \eqref{eq:mixed}.

\begin{lemma}\label{lem:reference}
For small $\e$, system \eqref{eq:straight} in $(w,y)$ has a unique
solution $(w^\circ,y^\circ)$ on $[u,v]$ with $\norm{y^\circ}\le\Omega$
satisfying \eqref{eq:mixed}. Moreover,
$\norm{y^\circ(u)}\le C\norm{\Pi(u)y(u)}$
and $\sup_{[u,v]}\norm{w^\circ-w_*}=O(\e^N)$ for every $N$.
\end{lemma}
\begin{proof}
Set $y^\circ=\Omega Y$. For continuous $Y$ with
$\norm Y_\infty\le1$ solve for
$w^\circ$ forward. By Gronwall's inequality, $w^\circ-w(u)$
has norm and Lipschitz constant in $Y$ of order $O(\ce^{-c_0/\e})$.
In a smooth frame for $r$ and $\ker\ell$, the leading blocks for
$\e Y'$ are $\lambda-\nu$ and $(A_0-\nu\Id)|_{\ker\ell}$.
All remaining terms together vanish at $Y=0$ and have Lipschitz
constant $O(\e)$ on the ball by Lemma~\ref{lem:middle} and
smoothness, including the change of frame.

Integrate from $v$ in the first block and from $u$ in the second.
Both kernels are bounded by $C\ce^{-\eta_1|x-t|/\e}/\e$
for some $\eta_1>0$ by \eqref{eq:budget} and \eqref{eq:metric}.
The resulting map has Lipschitz constant $O(\e)$. Its value at
zero has norm at most $C\norm{\Pi(u)y(u)}/\Omega(u)$,
which is $O(\ce^{-\chi/(2\e)})$.
Hence it contracts the unit ball into itself, and the fixed point
has norm at most twice this bound. To change weight, factor
the fast equation along this exponentially small solution as
$\e (y^\circ)'=(A_0+O(\e))y^\circ$. With any other admissible
weight the same integral estimates apply with a linear remainder
of norm $O(\e)$. Absorbing it gives weighted norm less than one,
so uniqueness applies.
\end{proof}

\subsection{Comparison with the outgoing orbit}
For $\mathcal A_\e\ne0$ we divide $y-y^\circ$ by
$\ce^{S^*(x)/\e}|\mathcal A_\e|\mathcal C(x)=\ce^\zeta$.
This keeps the estimates uniform for order-one delays.

\begin{proof}[Proof of Theorem~\ref{thm:return}]
\textbf{(1)} Lemmas~\ref{lem:entrycut} and~\ref{lem:middle} exclude
return through $u$. For $E_a\ne0$, insert \eqref{eq:entrycut} with
$m=0$ into \eqref{eq:mid}. Use \eqref{eq:endfilter} on each $I_j$
and \eqref{eq:gapped} elsewhere. Exponential remainders stay
exponentially small by \eqref{eq:subexpo}. All other terms contain
$\prod_j D_j$. Adjacent leading rows and columns pair to one,
and the regular transports have norms bounded above and away
from zero. This gives the first line of \eqref{eq:matchflat}.
The second follows by $\Pi(u)r(u)=0$ and Lemma~\ref{lem:reference}.
The expansion of $E_a$ is \eqref{eq:frozenin}.

\textbf{(2)} When $\mathcal A_\e=0$ the solution agrees with the
small solution through $v$. Otherwise Lemmas~\ref{lem:middle}
and~\ref{lem:reference} give $|\mathcal A_\e|\le\exp(o(1)/\e)$.
We estimate the difference from the small solution, locate the
first hit, and recover the slow variables and the clock.

\step{Step 1. Relative error}
Set $\sigma=\sgn\mathcal A_\e$ and
\[
 \zeta=\frac{S^*(x)-\mathcal D_\e}{\e}+\log\mathcal C(x),\qquad
 y=y^\circ+\ce^\zeta Z_\e,\qquad Z_\e(u)=\sigma r(u).
\]
Then $\e\zeta'=\lambda+\e c$ is bounded below by a positive constant,
$\zeta_u=\zeta(u)\le-c_1/\e$ for some $c_1>0$, and
$\zeta(v)-\zeta_u=O(1/\e)$. When $\mathcal D_\e\le S^*(h_0)$,
$\zeta(v)>0$ and $p$ in \eqref{eq:joinroot} is the unique zero of
$\zeta$. It stays a fixed distance from the two endpoints.

As long as $\norm{Z_\e}\le K_0$ for a fixed large $K_0$ and
$\zeta$ is sufficiently negative, Gronwall's inequality gives
$\norm{w-w^\circ}\le C_{K_0}\e\ce^\zeta$. With
$N_x(Y)=F(x,w_0,Y,0)-A_0(x)Y$ we obtain
\begin{equation}\label{eq:outerw}
 \frac{\mathrm d Z_\e}{\mathrm d\zeta}
  =\left(\frac{A(x,\e)}{\lambda(x)+\e c(x)}-\Id\right)Z_\e
  +\frac{\ce^{-\zeta}N_x(\ce^\zeta Z_\e)}{\lambda(x)}
  +O_{K_0}(\e\ce^\zeta+\e^2).
\end{equation}
Indeed, at fixed $w^\circ$ the linearization at $y^\circ$ differs
from $A$ by $O(\e^2)$ by Lemma~\ref{lem:reference}. The quadratic
remainder changes by $O_{K_0}(\e\ce^{2\zeta})$ on freezing $w,\e$.
The additional change from $w^\circ$ to $w$ costs
$O_{K_0}(\e\ce^\zeta(\norm{y^\circ}+\ce^\zeta))$
before division by $\ce^\zeta$, since $D_w F=O(\norm y)$.

By \eqref{eq:gapped} the linear propagator
$W_\e(x,t)=V_\e(x,t)\mathcal C(t)/\mathcal C(x)$ is bounded.
The nonlinear term and error contribute $O_{K_0}(\ce^\zeta+\e)$
after integration. Taking $K_0$ larger than twice the bound on
the linear solution and then $\zeta_0<0$ sufficiently negative
closes the estimate up to $\zeta_0$ or $v$, whichever comes first.
If $\mathcal D_\e>S^*(h_0)$, $y$ stays exponentially small
through every fixed $h_1\in[u,h_0)$.

\step{Step 2. First hit}
Assume $\mathcal D_\e\le S^*(h_0)$. Compare $Z_\e$ with
$Z_p^0(\zeta)=\ce^{-\zeta}Y_p(\zeta/\lambda(p))$ for
$\zeta\le\zeta_0$. Its limit at $-\infty$ is $\sigma r(p)$.
Its linear propagator
$W_p^0(t)=\exp(t(A_0(p)/\lambda(p)-\Id))$ is uniformly bounded
for $t\ge0$. Writing $x(\zeta)$ for the inverse coordinate, we have
\begin{align}
 W_\e(x,u)r(u)&=r(x)+O(\e),\notag\\
 \norm{W_\e(x(\zeta),x(\xi))-W_p^0(\zeta-\xi)}
       &\le C\e(\zeta-\xi)(1+|\xi|)
          \quad(\zeta_u\le\xi\le\zeta\le\zeta_0).
 \label{eq:kernelcomp}
\end{align}
The first assertion follows from \eqref{eq:gapped}. For the second
apply Duhamel's formula using $|x(\xi)-p|\le C\e|\xi|$.

We integrate \eqref{eq:outerw} from $\zeta_u$ and subtract
\eqref{eq:frozenout} multiplied by $\ce^{-\zeta}$ at
$s=\zeta/\lambda(p)$. Then $d(\zeta)=\norm{Z_\e-Z_p^0}$ satisfies
\begin{equation}\label{eq:outdiff}
 d(\zeta)\le C\e(1+|\zeta|)
        +C\int_{\zeta_u}^\zeta\ce^\xi d(\xi)\dd\xi .
\end{equation}
Indeed the linear terms differ by $O(\e(1+|\zeta|))$.
The frozen integral below $\zeta_u$ costs $O(\ce^{\zeta_u})$.
The kernel error in \eqref{eq:kernelcomp} and the variation of
$N_x/\lambda(x)$ cost at most
$C\e\int_{-\infty}^0(1+|\xi|)^2\ce^\xi\dd\xi$. The remaining
Lipschitz constant is $O(\ce^\xi)$. Applying Gronwall's inequality
to the integral in \eqref{eq:outdiff} gives
$d(\zeta)\le C\e(1+|\zeta|)$. On compact $\zeta$ intervals
\eqref{eq:outerw} gives $C^1$ error $O(\e)$. Both $y^\circ$ and its
$\zeta$ derivative are exponentially small.

For sufficiently small fixed $\delta$ the frozen hit occurs at
$\zeta_*=\lambda(p)\tau_p<\zeta_0$ uniformly in $p$ and sign.
For very negative $\zeta$ the bound $\norm{y^\circ}+K_0\ce^\zeta$
is less than $\delta$. On the remaining compact interval the
frozen norm has strictly positive derivative by \eqref{eq:end},
decreasing $\zeta_0$ if needed. Hence the actual first hit
is transverse and occurs at $\zeta_*+O(\e)$. Expansion at $p$
proves \eqref{eq:return}.

\step{Step 3. Slow motion}
Use $\dd x=\e\dd\zeta/(\lambda+\e c)$ in the integral of $G$.
Replacing the integrand $G/(\lambda+\e c)$ by
$G(p,w_0,\ce^\zeta Z_p^0,0)/\lambda(p)$ costs $O(\e)$ after
integration in $\zeta$. Indeed $G(x,w,0,\e)=0$ and the pointwise
error is at most $C(\e(1+|\zeta|)\ce^\zeta+\ce^{-c_0/\e})$
by \eqref{eq:outdiff}. The endpoint error in $\zeta$ is $O(\e)$.
Integration gives $w_p+O(\e)$ after extending the lower limit
to $-\infty$. This proves \eqref{eq:slowreturn} by \eqref{eq:mid}.
The same calculation for $k(x,w,y,\e)-k(x,w_*,0,\e)$ gives
$J_p+O(\e)$ in physical time. The extra term at $y=0$ costs
$O(\e\ce^\zeta+\e^2)$ pointwise by the bound on $w-w^\circ$.
On $[a_0,u]$ the clock difference is exponentially small by
\eqref{eq:mid}. Using \eqref{eq:entrytime} and integrating
$k(x,w_*,0,\e)=k_0+\e k_1+O(\e^2)$ through the displaced endpoint
gives \eqref{eq:clock}.

\textbf{(3)} Since $K_\e(x)=\mathcal C(x)K_\e(u)$, the logarithmic
assumption allows the last error in \eqref{eq:matchflat} to be
absorbed in a relative $O(\e)$ error. Then $\mathcal D_\e=o(1)$,
$p\to b$, and the sign is unchanged. The derivative of
$S^*+\e\log|L_\e|$ on $[u,v]$ is $\lambda+\e c$, bounded away from
zero. Thus the root changes by $O(\e^2)$, or by
$O(\e^2+\e d_\e)$ with the indicated relative errors.
The layer data depend smoothly on $p$. Only the leading integral
of the clock loses one power of $\e$.
\end{proof}

When $E_a=0$, \eqref{eq:entrycut} still distinguishes weak
excitation of finite order from a flat coefficient.

\begin{corollary}\label{cor:weak}
For fixed data with first nonzero coefficient $E_m$ in
Construction~\ref{con:weak}, \eqref{eq:matchflat} and
Theorem~\ref{thm:return}\textup{(3)} hold using $\e^m E_m$
in \eqref{eq:K} in place of $E_a$, without requiring $E_a\ne0$.
If \eqref{eq:poly} holds for $a\le t\le x\le v$ and either
all $E_i$ vanish or some $D_j$ is $O(\e^N)$ for every $N$, then
$\mathcal A_\e=O(\e^N)$ for every $N$. In this case let $b_\e^*$
be the unique zero of $S^*$ near $b$. For each fixed $C>0$
there is no hit through $b_\e^*+C\e\mathcal L$ for small $\e$.
\end{corollary}
\begin{proof}
Insert \eqref{eq:entrycut} in the proof of
Theorem~\ref{thm:return}\textup{(1)}. For the second assertion use
\eqref{eq:mid}, \eqref{eq:endfilter} and Lemma~\ref{lem:reference}.
The polynomial bound is needed only up to $u$, since on $[u,v]$
it follows from \eqref{eq:gapped} and \eqref{eq:phase}.
Arbitrary powers absorb fixed polynomial losses. Finally
$b_\e^*\to b$ since $\sup|S^*-S|=o(1)$ and $(S^*)'=\lambda>0$
on $[u,v]$. By Theorem~\ref{thm:return}\textup{(2)} either return is
excluded through a fixed $h_1>b$, or the root satisfies
$\int_{b_\e^*}^p\lambda=\mathcal D_\e+O(\e)$.
In the latter case $\mathcal D_\e/(\e\mathcal L)\to+\infty$,
so $p-b_\e^*\gg\e\mathcal L$ and $x_\ext=p+O(\e)$.
\end{proof}

To combine local expansions in Theorem~\ref{thm:return}\textup{(3)},
take finite entrance order $m$ as in Corollary~\ref{cor:weak}
and suppose each scalar in \eqref{eq:factor} has the form
\[
 D_j=\e^{\beta_j}a_{j,\e}
      \big(1+h\kappa_j+\e\mathcal L\gamma_j+O(\e)\big),
 \qquad |a_{j,\e}|\asymp 1
\]
with fixed real exponents and bounded corrections.
Thus $\e\log|K_\e(b)|=o(1)$. Write $K^0_\e$ for \eqref{eq:K}
with $E_m$ and $a_{j,\e}$ in place of $E_a$ and $D_j$.
Products of two corrections are $O(\e)$, so $\beta=m+\sum_j\beta_j$ gives
\begin{equation}\label{eq:combined}
 S^*(p)=\e\left(\beta\mathcal L-\log|K^0_\e(p)|
                 -h\sum_j\kappa_j-\e\mathcal L\sum_j\gamma_j\right)
\end{equation}
as an alternative root equation, with unchanged errors in
\eqref{eq:return}--\eqref{eq:clock}. Indeed the change on the
right of \eqref{eq:joinroot} is $O(\e^2)$, and
$\partial_p\log|K^0_\e(p)|=c(p)$ is bounded. Omitting a nonzero
$h$ correction alone can cost order $\e^{3/2}$ in position.
\subsection{A defective pair and the order of first returns}\label{sec:axis}
At a common zero of two rates with a single eigenline, we test
two angular balances under the requirement that the switch occur
no later than the predicted first return. The actual first hits
lie beyond the range of \eqref{eq:budget}.

We specify the reading of \cite[pp.~562--568]{KKPS}.
For their smooth system (4), $\dot x=\e$, $\dot y=Z(x,y,\e)$,
the critical manifold is $y=0$. In (5b)--(6) we use the fast
Jacobian $A=D_y Z(x,0,\e)$, thus $A_{21}=\partial_{y_1} Z_2$
where the printed definition repeats $A_{12}$.
Write $\xi_+\ge\xi_-$ for its eigenvalues at $\e=0$.
Their $\mu_1$ follows $\xi_+$ to the meeting $x_*$, then
$\xi_-$, and $\mu_2$ follows the other rate.
With entry at $x_0<x_*$, Assumption~1 on an interval $I$ requires
\begin{enumerate}
\item invariance of $y=0$ for every $\e>0$,
\item real nondecreasing $\xi_\pm$ on $I$,
\item a zero in $I$ for at least one rate, unique for each rate
that vanishes,
\item exactly one meeting $x_*\in I$,
\item $x_*<\min(b_1,b_2)$, where $b_i$ is the nontrivial zero
of $\int_{x_0}^x\mu_i$ after entry, taken as $+\infty$ if absent,
\item geometric multiplicity one at $x_*$.
\end{enumerate}
We allow $x_*$ to be a common zero as in items 3--4.
The nonzero meeting values discussed on p.~564 are outside
the following examples.

For the angle $\vartheta$ modulo $\pi$ of the linearized solution,
direct differentiation gives
\begin{equation}\label{eq:angleKK}
 \dot\vartheta=\Phi=
 A_{21}\cos^2\vartheta-A_{12}\sin^2\vartheta
       +(A_{22}-A_{11})\cos\vartheta\sin\vartheta .
\end{equation}
Equation (9c) there prints a plus on the sine square.
At the meeting angle and $\e=0$, put
\[
 (\alpha,\beta,\gamma,\rho)=\tfrac12
 (\Phi_{\vartheta\vartheta},\Phi_{x\vartheta},\Phi_{xx},\Phi_\e),
 \qquad \lambda_{\rm ang}=(\rho\alpha+\beta)/\sqrt{\beta^2-\gamma\alpha}
\]
as in (18)--(19). Denote the angular graphs of $\mu_1,\mu_2$
by $S_0,Z_0$ and the first angle by $\vartheta_1(x)$.
For entry into a sufficiently small fixed cylinder $\norm y\le\delta$
at $x_0$, Theorem~1 there gives exit at $x_1+o(1)$, with no stated
restriction on the entry angle.
We write their balances (20)--(22) as
\begin{equation}\label{eq:angleswitch}
 \begin{gathered}
 \int_{x_0}^{s}\mu_1\dd x+\int_s^{x_1}\mu_2\dd x=0,\\
 s=\begin{cases}
 x_* & \lambda_{\rm ang}\ne1\ \text{or}\ (\lambda_{\rm ang}=1\ \text{and }Z_0\ \text{invariant}),\\
 \tilde x & \lambda_{\rm ang}=1\ \text{and }S_0\ \text{invariant}.
 \end{cases}
 \end{gathered}
\end{equation}
Here $\tilde x>x_*$ solves
$\int_{x_0}^{\tilde x}\Phi_\vartheta(x,\vartheta_1(x),0)\dd x=0$.
Invariance is for their angular system (11) at positive $\e$.
We require $x_1\ge s$ to respect the order of events described
in their proof.

Let $\chi$ be smooth and nonnegative, supported in $(-1/4,1/4)$,
with $\chi(0)>0$. On $-1\le x\le2$ consider
\begin{equation}\label{eq:axis}
 \dot x=\e,\qquad \dot y=A(x)y-\chi(x)y_1^3e_2,\qquad
 y(-1)=\delta e_2 ,
\end{equation}
where $y(-1)$ denotes the value on the initial $x$ section.
Take either of the matrices
\begin{equation}\label{eq:axisAB}
 A_R=\begin{pmatrix}0&1\\-2x^2&3x\end{pmatrix},\qquad
 A_I=\begin{pmatrix}x&1\\0&q(x)\end{pmatrix},\qquad
 q(x)=2x-x^2/4 .
\end{equation}
\begin{proposition}\label{prop:axis}
Both systems satisfy items 1--6 on $I=[-1,2]$ with $x_0=-1$,
and $y=0$ is the entire critical set there. For every sufficiently
small fixed $\delta>0$ the first returns are
\begin{align}
 A_R\colon\quad &x_\ext=1+\e\log t_*+O(\e^2),
   & (t_*+t_*^2)^2+(t_*+2t_*^2)^2&=1,\quad t_*>0,\notag\\
 A_I\colon\quad &x_\ext=1+\e\log(5/4)+O(\e^2).\label{eq:axisreturns}
\end{align}
For $A_R$, \eqref{eq:angleswitch} with $s=x_*$ gives
$x_1=1/\sqrt2$. For $A_I$, \eqref{eq:angleswitch} with $s=\tilde x$
has a positive algebraic root $1<x_1<\tilde x$ and no solution
with $x_1\ge\tilde x$.
\end{proposition}
Appendix~\ref{app:pair} proves the proposition by direct solution.
For $A_R$ both eigendirections contribute at the hit. For $A_I$
the component on the faster line is exponentially small when
the slower one returns. To check \eqref{eq:budget}, fix $0<u<b$. The slower rate
on the right is $x$ and
\[
 S(u)+\int_u^1 x\dd x=
 \begin{cases}
 u^2/2 & (A_R),\\
 u^2/2-u^3/12 & (A_I).
 \end{cases}
\]
Both stay positive under an $O(\e)$ change in the upper limit. Thus neither hit can be
deduced by extending Theorem~\ref{thm:return}(2) to that section.
\section{Ordered integrals for crossings that move together}\label{sec:merging}

To compute the factors $D_j$ in \eqref{eq:factor} we integrate
over the ordered times of block changes. This retains growth on
arbitrarily short intervals between meetings.

\subsection{The loss on a path}
Suppose a uniformly bounded frame with bounded inverse on
a fixed interval $I$ gives
\begin{equation}\label{eq:finiteframe}
 \e Y'=\big(\diag_i(\lambda_i\Id+J_i)+\e B\big)Y,
 \qquad J_i\T=-J_i,\qquad \lambda=\max_i\lambda_i .
\end{equation}
Fix the block sizes. The real coefficients are continuous,
uniformly bounded and may vary with $\e$. Include the frame
derivative in $B$. Write $V$ for the propagator after removing
growth at the current maximum $\lambda$. To apply
Theorem~\ref{thm:return}, use this rate for $\lambda_\e^*$
on $I$ and check the $L^1$ condition of \eqref{eq:phase}.

\begin{construction}\label{con:ordered}
Let $P_i(t,s)$ be the propagator of
$Z'=(J_i/\e+B_{ii})Z$. Define
\[
 U_i(t,s)=\exp\left(-\e^{-1}\int_s^t(\lambda-\lambda_i)\right)P_i(t,s).
\]
For $a_0\le a_1$ in $I$ and $n\ge1$, sum in the $(i_n,i_0)$ block
of $M_n(a_1,a_0)$ over the sequences $i_0,\dots,i_n$ with consecutive
indices distinct. Each contributes
\begin{equation}\label{eq:ordered}
 \int_{a_0<t_1<\cdots<t_n<a_1}
 U_{i_n}(a_1,t_n) B_{i_n i_{n-1}}(t_n)
 \cdots B_{i_1 i_0}(t_1)U_{i_0}(t_1,a_0)
 \dd t_1\cdots\dd t_n .
\end{equation}
Between successive factors $B$ we use $U_{i_j}(t_{j+1},t_j)$.
Set $M_0=\diag_i U_i(a_1,a_0)$ for no changes.
Let $R_N=V-\sum_{n=0}^N M_n$ for any integer $N\ge0$.
\end{construction}

Successive variation of constants gives $V=\sum_{n\ge0}M_n$
on all subintervals. Skew symmetry implies
$\norm{P_i(t,s)}\le\exp(C(t-s))$, so the simplex volumes give
absolute convergence. For a single change from $i$ to $j$ at $x$
on $[s,t]$, the loss in the exponent, before division by $\e$, is
\begin{equation}\label{eq:onejump}
 \int_s^x(\lambda-\lambda_i)+\int_x^t(\lambda-\lambda_j).
\end{equation}
The integral for an excursion from the leader and back can
exceed $w^2$, where $w$ in \eqref{eq:gapwidth} measures the
width available for a single change.

\subsection{Bounds in terms of the actual gaps}
With boundedly many changes of leader we can allow arbitrary
orders of vanishing, even for excursions through several lower
modes.
\begin{proposition}\label{prop:width}
Suppose \eqref{eq:finiteframe} has at least two blocks. Partition
$I$ into a uniformly bounded number of nondegenerate closed
intervals $J$ with disjoint interiors, each with a fixed leader
$j$. On $J$ let $\lambda_j=\lambda$, $g=\min_{i\ne j}(\lambda-\lambda_i)$,
$A(s,t)=\int_s^t g$, and set
\begin{equation}\label{eq:gapwidth}
 \begin{aligned}
 w_J&=\max\{t-s:s\le t,\ s,t\in J,\ A(s,t)\le\e\},\\
 b_J&=\int_{\substack{s,t\in J\\s<t}}\ce^{-A(s,t)/\e}\dd s\dd t,
 \qquad w=\max_J w_J,\quad B_*=\max_J b_J .
 \end{aligned}
\end{equation}
Write $a_{2p}=B_*^p$, $a_{2p+1}=wB_*^p$ for $p\ge0$.
Then $w^2/(2\ce)\le B_*\le C w$. On every subinterval,
\[
 \norm{M_n}\le C^{n+1}a_n,\qquad
 \norm{R_N}\le C^{N+2}a_{N+1}
\]
for all $n,N\ge0$, the second bound when $w$ is sufficiently
small. The first bound holds for the sum with norms inside the
integrals. For a single interval and any given nonnegative
continuous $g$, these orders are attained in the supremum over
subintervals, up to constants for each fixed $n,N$. In particular
$w\to0$ is necessary and sufficient for $\norm{M_1}=o(1)$
uniformly over subintervals and all such two-block examples
with that gap and uniformly bounded coupling.
\end{proposition}
The proof in Section~\ref{app:excursions} assigns $w$ to each
unpaired change and $B_*$ to a departure from the leader
followed by a return. For the lower bounds it counts disjoint
excursions with the same $g$.

If the number of changes of leader is unbounded, $w$ alone
need not control $M_1$. For rates $0,\ce^{-1/\e^2}\sin(x/\e)$
on $[0,1]$, with both couplings one and no diagonal corrections,
each interval with fixed leader has length at most $\pi\e$.
Yet both one-jump integrands tend uniformly to one since the
loss divided by $\e$ tends to zero on every path.

There is a criterion that does not count the meetings. For
\eqref{eq:finiteframe} with at least two blocks and continuous
bounded rates put
$g_i=\lambda-\lambda_i$ and
\[
 W=\max_{i\ne j}\max\left\{t-s:s\le t,\ s,t\in I,\
                   \int_s^t (g_i+g_j)\le\e\right\} .
\]
Then on all subintervals and for every $n\ge0$,
\begin{equation}\label{eq:unboundedcount}
 \norm{M_n}\le
 \frac{C^{n+1}W^{\lceil n/2\rceil}}{\lfloor n/2\rfloor!}.
\end{equation}
For prescribed rates, $W\to0$ is equivalent to $V-M_0=o(1)$
uniformly on subintervals and over all couplings and rotations
with a common positive bound. The powers in \eqref{eq:unboundedcount}
are optimal given only $W$.

Indeed, with one change from $i$ to $j$ at $x\in[s,t]$ put
$F(x)=\int_s^x g_i+\int_x^t g_j$. For $x<y$ with both
$F(x),F(y)\le z\e$, we have $\int_x^y(g_i+g_j)\le 2z\e$,
and hence $y-x\le(1+2z)W$ by subdivision.
Integration against $\ce^{-z}\dd z$ gives
$\int_s^t\ce^{-F(x)/\e}\dd x\le3W$. With even jump times fixed,
each odd jump has fixed neighbors, counting $s,t$. Hence the
odd integrals of the loss factors separate, and the remaining
simplex gives \eqref{eq:unboundedcount}. For necessity take zero
rotations and only one constant coupling between blocks realizing
$W$. With unit coupling the corresponding block of $M_1$ has
norm at least $W/\ce$ on the maximizing interval and all higher
terms vanish. Scaling the coupling gives any positive bound.
For sharpness take rates $0,-\e/W$ on $[0,1]$ with
$\e\le W\le1/2$ and both scalar couplings one. In
\eqref{eq:gapwidth} we have $w=W$, $B_*\asymp W$, so the
lower bounds of Proposition~\ref{prop:width} apply.

\subsection{A sharp expansion under a finite-order condition}
For explicit scales in Proposition~\ref{prop:width}, assume
a common $C^{r+1}$ bound on the $\lambda_i$ for some fixed
integer $r\ge1$, with $c>0$ such that
\begin{equation}\label{eq:type}
 \max_{0\le k\le r}|(\lambda_i-\lambda_j)^{(k)}(x)|\ge c
 \qquad (x\in I,\ i\ne j).
\end{equation}
This allows several zeros of a gap to coalesce. We set
$H=\e^{1/(r+1)}$ and
$L_r=\mathcal L$ for $r=1$, $L_r=1$ for $r>1$.

\begin{theorem}\label{thm:ordered}
For \eqref{eq:finiteframe} under \eqref{eq:type}, uniformly
on all subintervals for $n,N\ge0$ and sufficiently small $\e$,
\begin{align}
 V&=\sum_{n=0}^N M_n+R_N,\notag\\
 \norm{M_n}&\le C^{n+1}H^n L_r^{\lfloor n/2\rfloor},\qquad
 \norm{R_N}\le 2C^{N+2}H^{N+1}L_r^{\lfloor (N+1)/2\rfloor}.
 \label{eq:orderederror}
\end{align}
The bound for $M_n$ holds also for the sum of the integrals of
the norms. For every $r$ there is a two-dimensional example in
which, for each fixed $n$, the order for $M_n$ is attained up to a
positive constant. The remainder has the same sharpness for each
fixed $N$.
\end{theorem}
Section~\ref{app:finiteorder} proves $w=O(H)$ and $B_*=O(H^2 L_r)$.
For $r=1$ the logarithm comes from excursions of length up to
$\e/|x|$ starting at $h<|x|<1$ in a linear gap $|x|$.

For smooth compact families \eqref{eq:frame}--\eqref{eq:sylvester}
first allow separation of any lower group at uniformly positive
spectral distance in $\mathbb C$ with $\Re\mu\le\lambda-g$
for fixed $g>0$. Apply \eqref{eq:metric} there after subtracting
a smooth rate between $\lambda-g/2$ and $\lambda$, using a finite
cover as in \eqref{eq:subexpo}. Together with \eqref{eq:orderederror}
this gives \eqref{eq:poly} with $M=0$. Thus an $O(\e^{m+1})$
residual costs $O(\e^m)$ in $V$ by \eqref{eq:duhamel} for $m\ge1$.

To estimate \eqref{eq:factor}, transform both the input and the
test row at the endpoints. If the projected sum through order $N$
is $D^{[N]}$ with error at most $E$, then
\begin{equation}\label{eq:bracket}
 (|D^{[N]}|-E)_+\le |D_j|\le |D^{[N]}|+E .
\end{equation}
Under Theorem~\ref{thm:return}(3), if $\rho=E/|D^{[N]}|=o(1)$,
using $D^{[N]}$ costs $O(\e\rho)$ in position and $O(\rho)$ in time.
At a fixed semisimple meeting suppose the retained block is scalar
and separated in real part from the lower spectrum. Assume the
compressed derivative has simple real extreme slopes with all other
real parts strictly between them. Its middle block may be defective.
By Proposition~\ref{prop:S}, a first nonzero coefficient in
\eqref{eq:pair} gives \eqref{eq:product}. If all coefficients vanish,
the normalized transfer is $O(\e^N)$ for every $N$.
\subsection{Bypassing an intermediate branch}
The leading contributions of $M_1$ and $M_2$ can cancel even
for a family without a common proper nonzero invariant subspace.
We compute the correction from the Gaussian tail and the paths
with three changes of mode. Take $\dot x=\e$, $a=-2$,
$y(a)=\delta e_1$ and a constant real matrix $B$ with zero
diagonal in the linear equation \eqref{eq:linear} with
\begin{equation}\label{eq:triple}
 A=x\Id+\diag(-s,d,s)+\e B,\qquad s=x+1,\quad |d|\le1/4 .
\end{equation}
The middle branch leads for $-d<s<d$ if $d>0$. Write $S_d$
for the integrated maximum and $b_d$ for its zero after the initial
contraction. Near this zero $S_d(x)=x^2+x-1+d_+^2$, so
$b_d=(\sqrt{5-4d_+^2}-1)/2$. Fix $b_0<v\le0.64$ and set
$D=e_3\T V(v,a)e_1$, the projection over the entire passage.
Write $\mathcal N$ for the standard normal distribution function,
$P=B_{32}B_{21}$, $z=d/h$ and $q=z^2-\mathcal L/2$.

\begin{proposition}\label{prop:triple}
For \eqref{eq:triple}, uniformly for $|d|\le1/4$,
\begin{equation}\label{eq:twopaths}
 D=\sqrt\pi h B_{31}\ce^{-d_+^2/\e}
 +2\pi\e B_{32}B_{21}\ce^{d_-^2/\e}\mathcal N(\sqrt2\,d/h)
 +O(h^3\mathcal L),\qquad h=\sqrt\e .
\end{equation}
For $d>0$ and bounded $q$,
\begin{equation}\label{eq:triplefine}
 \begin{aligned}
 D/\e&=\sqrt\pi B_{31}\ce^{-q}+2\pi P+(h/z)G(q)+O(h/z^3),\\
 G(q)&=\pi B_{31}(B_{21}B_{12}+B_{32}B_{23})
                       -\sqrt\pi P\ce^{-q}.
 \end{aligned}
\end{equation}
For $d>0$ and $B_{31}P<0$, put $q_0=\log|B_{31}/(2\sqrt\pi P)|$.
Fix a compact $q$ interval with $q_0$ in its interior.

For all sufficiently small $\e$, $D$ has exactly one zero in
this interval. At that zero
\begin{equation}\label{eq:triplezero}
 q=q_0-\frac{h G(q_0)}{2\pi P z}+O(h/z^3).
\end{equation}
\end{proposition}
The calculation in Section~\ref{app:three} gives the
first term of $G$ from the paths $1,2,1,3$ and $1,3,2,3$,
and the second from the tail of the normal distribution.

The ordering probability in \eqref{eq:twopaths} is $1/2$ at
$d=0$, where independent whole-line integrals would give one.
For fixed $d>0$ it tends to one. For $d>0$ and fixed nonzero
$B_{31},P$, the modulus of the one-jump term in \eqref{eq:twopaths}
divided by that of the two-jump term is
\[
 \frac{|B_{31}|\,\ce^{-q}}{2\sqrt\pi\,|P|\,\mathcal N(\sqrt2 z)}.
\]
Since $1/2\le\mathcal N(\sqrt2 z)\le1$, comparability is
equivalent to bounded $q$.

For instance take
$B_{21}=B_{32}=B_{13}=1$, $B_{31}=B_{23}=-1$, $B_{12}=-2$.
Here $G(q_0)=\pi$, so the displacement from $q_0$ is asymptotic
to $-h/(2z)$. Any subspace invariant under all
the $A(x,\e)$ at a fixed $\e>0$ is invariant under their differences,
which have distinct diagonal entries for unequal $x$. The only
coordinate subspaces invariant under this $B$ are zero and the
whole space.

Figure~\ref{fig:paths}(a) shows why a jump directly from the
first to the third branch loses the factor $\exp(-d^2/\e)$.
After subtracting $x$ and dividing the rates by $d>0$, the
shaded area is one in the variable $s/d$. For panel (b) we used
Radau in $s/h$ to integrate the normalized equation and its $q$
derivative to $v=0.64$, with input $e_1/\e$ and the specified $B$.
Relative and absolute tolerances were $(3\cdot10^{-11},2\cdot10^{-12})$.
Newton iteration on $D/\e$ stopped at residual below $2\cdot10^{-11}$
in modulus. At each numerical zero $q_{\rm num}$, set
$z=\sqrt{\mathcal L/2+q_{\rm num}}$. The BDF residual at this
point, with tolerances $(2\cdot10^{-11},10^{-13})$, divided by
the Radau slope had modulus below $0.01h/(2z)$.
The plotted ratio $(q_{\rm num}-q_0)/(-h/(2z))$ is $1.715$ at
$\e=10^{-4}$ and $1.210$ at $10^{-12}$. Proposition~\ref{prop:signcert}
encloses a separate zero at $\e=1/128$ by integer arithmetic.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/interference.pdf}
\caption{Loss at a direct jump in \eqref{eq:triple} and computed
displacements of the transfer zero (circles).}
\label{fig:paths}
\end{figure}

Even when \eqref{eq:bracket} gives no positive lower bound, the
projection through the whole passage at the chosen $v$ tests
for an exact zero.

\begin{corollary}\label{cor:mergehit}
In \eqref{eq:triple}, for each fixed $M>0$ and $|D|\ge\e^M$, the
first return satisfies
\begin{equation}\label{eq:mergehit}
 S_d(x_\ext)=-\e\log|D|+O(\e^2),\qquad T_\ext=(x_\ext+2)/\e .
\end{equation}
The unit exit vector is $(\sgn D)e_3+O(\e)$. If $B_{31}P<0$,
there are $d(\e)\to0$ giving no return through $v$, and for every
$b'\in[b_0,v)$ there are $d(\e)\to0$ giving $x_\ext\to b'$.
\end{corollary}
\begin{proof}
The rate $-1$ leads at entry, and the maximum stays negative
through the last meeting. Its only zero thereafter is simple.
For all $|d|\le1/4$ take $u=0.55$, $\nu=0.9$.
Then $\lambda=2x+1$ on $[u,v]$ and
\[
 \max(-1,x+d)\le0.89,\qquad S_d(u)+\nu(v-u)\le-0.085+0.081<0 .
\]
Thus \eqref{eq:budget} holds uniformly. With $\mathcal C=1$
by the constant frame and zero diagonal, \eqref{eq:quotient} gives $\mathcal A_\e=\delta D/(1+O(\e))$.
Using $\tau_p=\log(\delta)/\lambda(p)$ in
Theorem~\ref{thm:return}(2) proves \eqref{eq:mergehit}.

Shortening the interval to $b_d<v'<v$ gives a projection $D'$
with $D=D'(1+O(\e))+O(\ce^{-\xi/\e})$ by \eqref{eq:endfilter}
on $[a,v']$ and \eqref{eq:gapped} on $[v',v]$. Hence
$D'=D(1+O(\e))$ for $|D|\ge\e^M$. At the zero in
\eqref{eq:triplezero} we use $v$ itself. Then $d\to0$ and
$\mathcal A_{\e,v}=0$, excluding return
through $v$. Fixed nearby $q\ne q_0$ gives a power lower bound
and hence the limit $b_0$. For $b'>b_0$ the continuous
function $|\mathcal A_\e|\exp(S_d(b')/\e)$ varies from zero
to a value larger than one between these choices. At an
intermediate value of one, \eqref{eq:joinroot} gives $p=b'$.
Take $b'<h_0<v$ in Theorem~\ref{thm:return}\textup{(2)}.
\end{proof}
\subsection{A rotating eigenspace and a variable clock}\label{sec:clockexample}
In the opening example all couplings come from rotation of
the eigenvectors of a symmetric fast matrix independent of $\e$.
We compute the delay, then add a slow variable and evaluate
the physical clock.

Put $a=-2$, $s=x+1$ and $\Lambda_{jj}=-1+(j-1)s$ for $1\le j\le n$,
$n\ge3$, with $\Lambda$ diagonal. Let $B$ be skew-symmetric with
$B_{j+1,j}=1$ and other strictly lower entries zero. Define
\begin{equation}\label{eq:rot}
 \begin{gathered}
 R'=-RB,\quad R(a)=\Id,\quad A_0=R\Lambda R\T,\\
 \dot x=\e,\quad\dot y=A_0(x)y,\quad y(a)=\delta e_1 .
 \end{gathered}
\end{equation}
Any common invariant subspace of the $A_0(x)$ is a coordinate
subspace by simplicity at $a$. Since
$A_0'(a)=\Lambda'(a)+[\Lambda(a),B]$ joins adjacent coordinates
in both directions, only zero and the full space qualify.

The orthogonal frame $Y=R\T y$ gives exactly
$\e Y'=(\Lambda+\e B)Y$. At $s=0$ all rates meet. For $s\ge0$,
\[
 S(x)=-1-s+(n-1)s^2/2,\qquad
 \lambda_b=\lambda(b)=\sqrt{2n-1},\qquad
 b=\frac{1+\lambda_b}{n-1}-1 .
\]
For any fixed cut $u>-1$ let $D=e_n\T V(u,a)e_1$ in the rotating
frame. The shortest path visits the indices in increasing order.
For jumps at $s_1<\cdots<s_{n-1}$ in the $s$ coordinate, integrating
the gaps gives loss $\sum_j s_j^2/2$. By symmetry the path contributes
$1/(n-1)!$ times the full Gaussian integral up to an exponentially
small error. There is no path of length $n$ by parity. Hence
Theorem~\ref{thm:ordered} gives
\begin{equation}\label{eq:rotationloss}
 D=\frac{(\sqrt{2\pi}h)^{n-1}}{(n-1)!}
       \left(1+O\big(\e\mathcal L^{\lfloor(n+1)/2\rfloor}\big)\right).
\end{equation}
Since $A_0(a)$ is negative definite, \eqref{eq:theta} holds.
A short regular interval $[u,v]$ about $b$ satisfies \eqref{eq:budget}.
On both regular pieces $c=0$ in \eqref{eq:regular} by orthogonality
and $A_1=0$. Hence \eqref{eq:endfilter}, \eqref{eq:gapped} and
the power lower bound in \eqref{eq:rotationloss} give
$K_\e(b)=\delta D(1+O(\e))$.
Thus \eqref{eq:shift} holds with $\beta=(n-1)/2$ and
$C=(2\pi)^{(n-1)/2}/(n-1)!$.
Replacing $R$ in $A_0$ by the identity preserves the eigenvalues.
The resulting solution
$\delta\exp(-(x+2)/\e)e_1$ never returns.

Now take $n=3$, so that the system in the rotating frame has
the rates in \eqref{eq:triple} at $d=0$ and no direct jump.
We add a slow coordinate $z$ with $z(a)=0$ and take
\begin{equation}\label{eq:nonex}
 \begin{aligned}
 \dot x&=\e g,\qquad \dot z=\e g\norm y^2,\qquad
 g^{-1}=1+z+\norm y^2+\e,\\
 \dot y&=g\big(A_0(x)y+(z-\norm y^2)y\big),\qquad y(a)=\delta e_1 .
 \end{aligned}
\end{equation}
Here $w=z$ in \eqref{eq:straight}. For entry and exit at $a,b$,
respectively, the frozen solutions are multiples of $e_1$ and
$R(b)e_3$ with amplitudes
\[
 \frac{\delta\ce^{-s}}{\sqrt{1+\delta^2(1-\ce^{-2s})}},
 \qquad
 \frac{\ce^{\lambda_b s}}{\sqrt{1+\ce^{2\lambda_b s}/\lambda_b}},
\]
where $s$ now denotes the rescaled variable of \eqref{eq:in} and
\eqref{eq:end}. Each amplitude satisfies $u'=(\lambda-u^2)u$
at its frozen rate. Integrating $u^2$ in \eqref{eq:in} and
\eqref{eq:out} gives
\begin{align*}
 E_a&=\delta/\sqrt{1+\delta^2},&
 w_1=J_a&=\tfrac12\log(1+\delta^2),\\
 \tau_b&=(\log\delta+w_b)/\lambda_b,&
 w_b=J_b&=-\tfrac12\log(1-\delta^2/\lambda_b).
\end{align*}
The correction $w_*(\e)\Id$ in \eqref{eq:effective} multiplies
the entire propagator by $\exp((x-a)(w_1+O(\e)))$.
Hence by \eqref{eq:rotationloss},
\[
 K_\e(b)=\pi\e E_a\exp((b-a)w_1)(1+O(\e\mathcal L^2)).
\]
With $\Xi_\e=(\mathcal L-\log\pi+w_1+w_b-(b-a)w_1)/\lambda_b$,
Taylor expansion in \eqref{eq:joinroot}--\eqref{eq:clock} yields
\begin{equation}\label{eq:timeex}
 \begin{aligned}
 x_\ext&=b+\e \Xi_\e+O(\e^2\mathcal L^2),\\
 z_\ext&=\e(w_1+w_b)+O(\e^2\mathcal L),\\
 T_\ext&=\frac{b-a}{\e}+\Xi_\e+(b-a)(1+w_1)+w_1+w_b
                    +O(\e\mathcal L^2).
 \end{aligned}
\end{equation}
Growth along the displaced orbit contributes $-(b-a)w_1/\lambda_b$
to $\Xi_\e$. The clock adds $(b-a)(1+w_1)+w_1+w_b$.

These estimates hold also for $\delta=1/4$. Indeed near entry
the derivative in $y$ of the right side for $\e y'$ at every state in this ball is strictly
dissipative for small $z$, since the derivative of
$-\norm y^2 y$ is negative semidefinite. One can start the
small-state estimates after a bounded initial time, by uniform
decay, using smooth dependence before that time. At exit the
frozen amplitude increases up to $\delta$ since $\delta^2<\lambda_b$.
One can continue \eqref{eq:outdiff} from a small fixed amplitude
up to this transverse hit by smooth dependence on a bounded
time interval. Proposition~\ref{prop:clockcert} encloses all three
observables at one fixed $\e$.
\section{Complex modes and the cost of a frequency mismatch}\label{sec:frequency}

Oscillators with the same loss \eqref{eq:onejump} can transmit
very different amplitudes. We compute the one-jump integral
for nearly equal frequencies. At fixed separation we compare
the contributions from a complex saddle and the initial section.
Here a plane leads at each end, so we prove a separate norm test.

\subsection{Frequency differences on the scale of the crossing}
Near a simple crossing of real parts, a frequency difference
of order $h$ affects the leading term of $M_1$. On $[-u,v]$,
$u,v>0$, identify two real planes with $\mathbb C$ each.
Suppose the diagonal blocks of order zero in \eqref{eq:finiteframe}
act by $\mu_j=\lambda_j+i\omega_j$ with $\omega_j\ge c>0$,
and $B_{jk}z=b_{jk}z+c_{jk}\bar z$. Set $g=\mu_2-\mu_1$.
Assume uniform $C^4$ bounds and
\[
 g(0)=-i\nu,\qquad x\Re g(x)\ge c x^2 .
\]
Put $H(x)=b_{21}(x)\exp\int_0^x(b_{11}-b_{22})$.
To remove the phase and diagonal corrections on the leading
path put
\[
 Z=\exp\left(\int_{-u}^0(i\omega_1/\e+b_{11})
                 +\int_0^v(i\omega_2/\e+b_{22})\right).
\]
The conjugate couplings involve sums of frequencies, so their
phases are nonstationary even at $\nu=0$.

\begin{proposition}\label{prop:nearfrequency}
Let $h=\sqrt\e$, $\xi=\nu/h$ and
\[
 I_j=\int_\R z^j\ce^{i\xi z-g'(0)z^2/2}\dd z,\qquad
 I_0=\sqrt{2\pi/g'(0)}\exp(-\xi^2/(2g'(0)))
\]
using the square root with positive real part. For the normalized
propagator from $-u$ to $v$, uniformly on unit complex inputs $y$,
\begin{equation}\label{eq:nearfrequency}
 Z^{-1}V_{21} y =
 h\left[H(0) I_0+h\left(H'(0) I_1-
                    \frac{H(0)g''(0)}6 I_3\right)\right]y
 +O(h^3\mathcal L).
\end{equation}
For $|\xi|\le C$ and $|b_{21}(0)|\ge c_0>0$ the modulus is
uniformly comparable to $h$.
\end{proposition}
\begin{proof}
Since $(\Re g)'(0)\ge c$ and $|\Re g|\ge c|x|$, \eqref{eq:type}
holds for $r=1$. Only odd numbers of jumps occur in $V_{21}$,
so \eqref{eq:orderederror} leaves $O(h^3\mathcal L)$ after $M_1$.
On any subinterval $P_j$ differs from multiplication by
$\exp\int(i\omega_j/\e+b_{jj})$ by $O(\e)$. Indeed after division
by this factor the unknown and its derivative are bounded
by Gronwall's inequality and the equation. Integrate the
conjugate term by parts using phase derivative $-2\omega_j/\e$.
The resulting error in $M_1$ is $O(\e h)$ by the Gaussian bound
$\exp(-c x^2/(2\e))$.

Two integrations by parts with phase derivative
$-(\omega_1+\omega_2)/\e$ give $O(h^3)$ for the $c_{21}$ term.
Boundary terms are exponentially small and amplitude derivatives
of order $j\le2$ have $L^1$ norm $O(h^{1-j})$ by the Gaussian
bound and $\Re g=O(|x|)$. The $b_{21}$ term divided by $Zy$ is
\[
 \int_{-u}^v H(x)\exp\left(-\e^{-1}\int_0^x g\right)\dd x .
\]
Set $x=hz$. After separating $\exp(i\xi z)$, the exponent is
$-z^2\int_0^1(1-s)g'(shz)\dd s$. Taylor expand in the spatial
scale $h$ with the data held fixed. The second derivatives of
the resulting integrand are bounded by a polynomial in $|z|$
times $\exp(-c z^2/2)$, including all intermediate scales.
Extension of the Taylor terms to $\R$ gives \eqref{eq:nearfrequency}.
The Gaussian formula follows from the real Fourier integral by
continuation in $g'(0)$ through the right half-plane.
\end{proof}

\subsection{Separation in the complex plane}
For the smooth equation \eqref{eq:linear} on a fixed $[u,v]$,
suppose the eigenvalues $\mu_i(x)$ of $A_0$ are simple and
separated in $\mathbb C$. For $J\subset[u,v]$ put
$L(J)=\{i:\Re\mu_i(x)=\lambda(x)\text{ for some }x\in J\}$.
If $L([u,u+\rho])\cap L([v-\rho,v])=\varnothing$ for some
fixed $\rho>0$, then $V_\e(v,u)=O(\e^N)$ for every $N$. Indeed
\eqref{eq:frame}--\eqref{eq:sylvester} separate the complex
lines to arbitrary order. Real rates at most $\lambda+O(\e)$
give bounded normalized diagonal propagation on all subintervals.
Each branch loses a fixed positive integral at one end, so the
full diagonal propagation is exponentially small. Apply
\eqref{eq:duhamel} with $M=0$. This gives no positive exponential
lower bound.

\subsection{Two contributions to the outgoing amplitude}
We calculate the exponentially small quantities for two coupled
oscillators. In the rest of this section $u,v$ denote the two
complex components, with the Euclidean norm on $\mathbb C^2=\R^4$.
By linearity the radius can be taken to be one.
With $s=x+1$ and $\dot x=\e$ consider
\begin{equation}\label{eq:complexpair}
 \e\binom{u}{v}'=
 \begin{pmatrix}-1+i(1+\nu)&\e B(s)\\
                 \e C(s)&x+i\end{pmatrix}\binom{u}{v},
 \qquad (u,v)(-3)=(1,0).
\end{equation}
Take $0\le\nu\le5/2$ and entire $B,C$ with $C(-2)\ne0$ and
$C(i\nu)\ne0$ throughout this range. Holomorphy on a simply connected
neighborhood containing the original interval and all contours
in the proof suffices. For $B=C=1$ there is no
common proper nonzero real invariant subspace at fixed $\e>0$.
Differences of the matrices give the projection on the second
plane. Invariance under the two rotations and the two off-diagonal
maps then gives the assertion.

Let $z=s-i\nu$, $z_0=-2-i\nu$, and factor
$(u,v)=\exp((-1+i(1+\nu))(x+3)/\e)(U,V)$. The equation becomes
\begin{equation}\label{eq:shiftedpair}
 U_z=B(z+i\nu)V,\qquad V_z=zV/\e+C(z+i\nu)U .
\end{equation}
Define $f(z)=z^2/2$ and the two complex numbers
\begin{equation}\label{eq:twofreq}
 P_1=\sqrt{2\pi\e}\, C(i\nu),\qquad
 P_2=\frac{\e C(-2)}{z_0}\ce^{-f(z_0)/\e}.
\end{equation}
Write $P=P_1+P_2$, $N_0=|P_1|+|P_2|$ and
$(\widetilde U,\widetilde V)=\exp(-f/\e)(U,V)$.
The first term comes from a Gaussian integral after moving the
contour. The other records the initial condition at the finite
entrance section.

\begin{theorem}\label{thm:frequency}
For \eqref{eq:complexpair}, uniformly in the stated range of
$\nu$, including $\nu$ depending
on $\e$, and for $2\le x\le4$,
\begin{equation}\label{eq:complexamp}
 \ce^{-f(z)/\e}(U,V)
   =\big(O(\e N_0),\ P+O(\e\mathcal L N_0)\big).
\end{equation}
Put $d=|P|/N_0$. Whenever $\e\mathcal L/d\to0$ the first return
is transverse and
\begin{equation}\label{eq:complexroot}
 x_\ext=\sqrt{5+\nu^2-2\e\log|P|}
          +O(\e^2\mathcal L/d),\qquad T_\ext=(x_\ext+3)/\e .
\end{equation}
For fixed $\nu$ its limit in position is $\min(\sqrt{5+\nu^2},3)$.
\end{theorem}

Appendix~\ref{sec:contour} proves \eqref{eq:complexamp}. Near
$P=0$ the absolute error may hide $v(4)$ after normalization.
To decide return even there, we use the exact terminal norm
and a complex version of \eqref{eq:mixed}.

\begin{lemma}\label{lem:freqtest}
For all sufficiently small $\e$ in \eqref{eq:complexpair}, there is
a return through $4$ exactly when $\norm{(u,v)(4)}\ge1$.
At such a return the first hit is transverse and, uniformly,
\begin{equation}\label{eq:actualfreq}
 x_\ext^2=5+\nu^2-2\e\log|\widetilde V(5-i\nu)|+O(\e^2).
\end{equation}
For this test $B,C$ may be continuous functions of $s$ on the
real interval, uniformly bounded as $\e$ varies.
\end{lemma}
\begin{proof}
The Hermitian part bounds the norm by $C_0\exp(S(x)/\e)$, with
\begin{equation}\label{eq:pairphase}
 S(x)=
 \begin{cases}
 -(x+3),& -3\le x\le-1,\\
 (x^2-5)/2,&x\ge-1 .
 \end{cases}
\end{equation}
Together with strict dissipation near $-3$, this excludes a return
through $2$.
On $[2,4]$ solve the mixed problem with the actual $u(2)$
and second component zero at $4$. The diagonal propagators,
forward for $u$ and backward for $v$, have integral norm $O(\e)$.
The coupling after division by $\e$ is bounded, so the integral
equations give a contraction. Since $u(2)$ is exponentially small,
this solution is $O(\exp(-c/\e))$ throughout for some $c>0$.
Subtract it from the original solution. The difference starts
along $(0,1)$ times a scalar. Upon removing the complex exponential
of the second diagonal rate from $2$, its propagating column is
$(O(\e),1+O(\e))$ by the forward gap. In fact
the first diagonal real part after subtraction is $-1-x\le-3$,
so the first entry is at most $C\e$ times the supremum of
the second. Its integral effect on the second is then $O(\e)$. Hence
\[
 \norm{(u,v)(x)}
 = |v(4)|\ce^{(x^2-16)/(2\e)}(1+O(\e))+O(\ce^{-c/\e})
                              \qquad (2\le x\le4).
\]
Wherever the norm is at least one the first component is at most
$C\e$ times the second in modulus. The radial derivative is
therefore strictly positive. Together with the exclusion through
$2$ this proves the exact test. Taking logarithms at the hit
proves \eqref{eq:actualfreq}.
\end{proof}

\begin{proof}[Proof of the exit assertion in Theorem~\ref{thm:frequency}]
The original norm is the norm in \eqref{eq:complexamp} multiplied
by $\exp((x^2-5-\nu^2)/(2\e))$. For $\e\mathcal L/d\to0$ we can apply
Lemma~\ref{lem:freqtest}. The proposed root stays in a compact subset of
$(2,4)$ since
\[
 \e\log N_0=\max(0,(\nu^2-4)/2)+O(\e\mathcal L),
 \qquad \e\log d=O(\e\mathcal L).
\]
In particular the norm at $4$ grows exponentially by
\eqref{eq:complexamp}. Thus a hit exists, and taking logarithms
at the hit gives \eqref{eq:complexroot}.
For each fixed $\nu$, one term in \eqref{eq:twofreq} dominates,
including $\nu=2$ where $|P_2/P_1|=O(h)$.
\end{proof}

\subsection{The cancellation region}

Since $\big||P_1|-|P_2|\big|\le |P|$, cancellation in
\eqref{eq:twofreq} requires nearly equal moduli.
Derivative estimates in two parameters
locate the exact zeros of $v(4)$ and the surrounding regions
where $\norm{(u,v)(4)}<1$.

Put $p=1/\e$ and use two real coordinates $r,\phi$ and an integer
$j$ defined by
\begin{equation}\label{eq:complexscale}
 r=\tfrac12\big((\nu^2-4)p-\log p\big),\qquad
 2\nu p=2\pi j+\phi .
\end{equation}
Set
\[
 a_*=\sqrt{2\pi}\,C(2i),\qquad b_*=\frac{C(-2)}{-2-2i}.
\]
Choose a solution $\xi_*=(r_*,\phi_*)$ of
$a_*+b_*\exp(r_*-i\phi_*)=0$ and use
$\phi_*-\pi\le\phi<\phi_*+\pi$. Thus $\xi=(r,\phi)$ close to
$\xi_*$ parametrizes a neighborhood of cancellation for each
large positive $j$. For $p,\nu$ given by \eqref{eq:complexscale}
define
\begin{equation}\label{eq:freqrescale}
 (H_j,F_j)=\sqrt p\,(\widetilde U,\widetilde V)(5-i\nu).
\end{equation}

\begin{corollary}\label{cor:complexzeros}
For \eqref{eq:complexpair}, for each sufficiently large $j$ there is precisely one zero
$\xi_j=\xi_*+O(j^{-1}\log j)$ of $v(4)$ in the parameter range
\eqref{eq:complexscale} with $\e$ small. It is a simple zero
as a map of two real variables. There are no other zeros for
small $\e$. Write $p_j,r_j$ for the values at the zero and set
\begin{equation}\label{eq:disk}
 R_j=\frac{p_j}{|a_*|}\exp(r_j-7p_j/2).
\end{equation}
The set with no return through $4$ consists, locally for small
$\e$, of the interiors of smooth curves about those zeros.
In the $(r,\phi)$ plane each curve has exactly one point on
every ray from $\xi_j$, at distance
$R_j(1+O(j^{-1}\log j))$ uniformly in the angle.
On the boundary the first return is at $4$.
The possible limits of first returns through $4$ with
$\nu^2-4=\e\mathcal L+O(\e)$ form the full interval $[3,4]$.
\end{corollary}
The proof in Section~\ref{app:disks} uses a common set of
integration paths for complex perturbations of $r,\phi$.
Cauchy estimates then give
$F_j=a_*+b_*\ce^{r-i\phi}+O(j^{-1}\log j)$ in $C^1$.
At the simple zero $\xi_j$ of $F_j$ we have $v(4)=0$.
To find the much smaller scale $R_j$ for the level
$\norm{(u,v)(4)}=1$ in \eqref{eq:freqlevel}, we also bound
$H_j(\xi_j)$ using the mixed solution in the proof of
Lemma~\ref{lem:freqtest}.
For $B=C=1$ and one fixed $\e$, Proposition~\ref{prop:tinyinterval}
(Section~\ref{app:frequencyinterval}) encloses the endpoints of
an open interval of frequencies with no return through $4$.

\subsection{What smooth data can determine}
At fixed $\nu\ne0$ the error in \eqref{eq:nearfrequency} can
exceed the retained terms. Without analytic control on a common
domain even the full Taylor series in $\e$ can fail to determine
the exit.

\begin{proposition}\label{prop:flatfreq}
In \eqref{eq:complexpair} set $\nu=1$, $B=1$. Among smooth
$C(s,\e)$ with Taylor series identically one at $\e=0$, the
possible limits of first returns through $4$ fill
$[\sqrt5,4]$. There is also such a coefficient giving no return
through $4$ for all small $\e$. These examples have no common
nonzero proper real invariant subspace at any fixed small $\e$.
\end{proposition}
In Section~\ref{app:prescribe} we use a perturbation
$q(\e)\ce^{-is/\e}$ of $C=1$. The factor $\ce^{-is/\e}$
cancels the phase of the one-jump integral. We invert the
normalized map $q\mapsto F_\e(q)$ of \eqref{eq:freqinvert}
near zero to obtain a flat $q(\e)$.

\section{A transfer calculation for merging Jordan groups}\label{sec:groups}

Near a Jordan block \eqref{eq:finiteframe} can fail. Perturbations
can change the integrated growth by much more than $\e\mathcal L$.
To compare this change with the loss on projection we compute the
projection with a vanishing relative error plus an absolute error
of prescribed exponential order, allowing further degeneracies.

In this section and the next we write $[u,v]=I_j$ for a short
interior interval in Construction~\ref{con:product} and $[u_T,v_T]$
for the terminal interval in Theorem~\ref{thm:return}.
\begin{center}
\begin{tabular}{@{}lll@{}}
$D_j$ & Signed transfer across $[u,v]$ & \eqref{eq:factor}\\
$K_\e(u_T)$ & Product including the entrance factor & \eqref{eq:K}\\
$\mathcal A_{\e,v_T}$ & Exact signed amplitude at $u_T$ & \eqref{eq:mixed}--\eqref{eq:amplitude}
\end{tabular}
\end{center}
For $E_a\ne0$, a zero of $D_j$ gives only an exponentially small
upper bound on $|\mathcal A_{\e,v_T}|$ in \eqref{eq:matchflat}.

\subsection{The level structure at the limiting crossing}
Let $A$ in \eqref{eq:linear} depend smoothly on a parameter $\xi$
near zero. Suppose $A(c,0,0)$, $u<c<v$, has only one eigenvalue
$\lambda_c\in\R$ on its rightmost vertical line. Split off its
group of dimension $n_c$ by \eqref{eq:frame}--\eqref{eq:sylvester}
in a frame smooth in $x,\xi$. Write $A_*$ for the group polynomial
through order $J$ in $\e$. We retain the remainder in the transfer.

For example, take one Jordan block of length $k$ with smooth
real branches
$\mu_i(x)=\lambda_c+(x-c)d_i(x)$ at $\e=0,\xi=0$, with
$d_1(c)<\cdots<d_k(c)$. Extend a cyclic column $r_k$ in the
group, so $(A_0(c)-\lambda_c\Id)^{k-1}r_k(c)\ne0$.
Put $r_{i-1}=(A_0-\mu_i\Id)r_i$ in decreasing order
$i=k,\ldots,2$. These columns are independent near $c$, and
$(A_0-\mu_1\Id)r_1=0$ by the characteristic polynomial.
With $N$ the unit superdiagonal shift this gives
\begin{equation}\label{eq:Jgroup}
 A_*(x,\e,0)=\diag(\mu_i)+N+\sum_{m=1}^J\e^m \mathsf E_m(x),
 \qquad \mathsf E_1=LA_1R-LR'.
\end{equation}
Thus $(\mathsf E_1)_{k1}$ includes frame motion.
We allow several coupled chains as follows.

\begin{definition}\label{def:levels}
Assign integer levels $0\le a_i\le k-1$, with $k\ge2$,
$a_1=0$, $a_{n_c}=k-1$. We assume a frame in which
\begin{equation}\label{eq:graded}
 A_*(x,0,0)=\lambda_c\Id+(x-c)D_0(x)+U(x),\qquad
 D_0=\diag(d_1,D_{\rm mid},d_{n_c}),
\end{equation}
where $D_0$ preserves each level, $U_{ij}=0$ unless $a_i<a_j$,
and $U(c)^{k-1}\ne0$. We require $d_1(c)<d_{n_c}(c)$ and
$d_1(c)<\Re\mu<d_{n_c}(c)$ for every
$\mu\in\spec D_{\rm mid}(c)$.
\end{definition}

These conditions are imposed only at the limiting parameter.
The longest chain at $c$ has length $k$. The case
\eqref{eq:Jgroup} has $a_i=i-1$. Define
\begin{equation}\label{eq:grades}
 \begin{aligned}
 b_{ij}&=1+a_i-a_j,\qquad D_\alpha=\diag(\alpha^{a_i}),\\
 U(w,x)_{ij}&=
 \begin{cases}w^{a_j-a_i-1}U_{ij}(x),& a_j>a_i,\\
               0,& a_j\le a_i .
 \end{cases}
 \end{aligned}
\end{equation}
Conjugation by $D_\alpha$ followed by division by $\alpha$
multiplies entry $ij$ by $\alpha^{-b_{ij}}$.

\subsection{Spatial scale and change of growth}
For moving crossings with $k\ge3$ we differentiate the matrix
to avoid differentiating multiple eigenvalues. Set $J=6(k+2)$ and
$E(x,e,\xi)=A_*(x,e,\xi)-A_*(x,0,0)$ for $e=0,\e$.
For $0\le l<b_{ij}$ put $q=b_{ij}-l$ and
$c_{ijl}(e)=\partial_x^l E_{ij}(c,e,\xi)/l!$.
Here $l$ is integral. Fix $1/k\le\zeta<1/2$ and take
\begin{equation}\label{eq:unfoldscale}
 \begin{gathered}
 \alpha\asymp\max\left\{\e^\zeta,\norm\xi,
    \max_{i,j,l,\,e=0,\e}|c_{ijl}(e)|^{1/q}\right\},\\
 \eta=\e/\alpha^2,\qquad x=c+\alpha t,\qquad t_x=(x-c)/\alpha .
 \end{gathered}
\end{equation}
The comparison constants are fixed and may both be one.
Thus $\eta=O(\e^{1-2\zeta})$. Write
$\mathfrak a(M)=\max\Re\spec M$ and
$\lambda_\xi(x)=\mathfrak a(A(x,0,\xi))$.

\begin{construction}\label{con:action}
Form
\begin{align}
 F_e(t)&=\alpha^{-1}D_\alpha^{-1}
             (A_*(x,e,\xi)-\lambda_c\Id)D_\alpha,\qquad
 f_e(t)=\mathfrak a(F_e(t)),\label{eq:scaled}\\
 P_0(t)&=t D_0(c)+U(0,c)
          +\left[\sum_l\alpha^{-q}c_{ijl}(0)t^l\right]_{ij},\notag\\
 P_1(t)&=P_0(t)+
    \left[\sum_{l:\,q\ge3}\alpha^{-q}
           (c_{ijl}(\e)-c_{ijl}(0))t^l\right]_{ij},\notag\\
 \mathcal J_{\e,\xi}
   &=\int_\R\big(\mathfrak a(P_1(t))-\mathfrak a(P_0(t))\big)\dd t .
 \label{eq:unfoldpoly}
\end{align}
Here $0\le l<b_{ij}$, $q=b_{ij}-l$. In $F_0$ we fix $\alpha,\xi$
and set $e=0$.
For fixed large $R_0,C_0$ put
\begin{equation}\label{eq:wnorm}
 \begin{aligned}
 \chi_\eta(t)&=C_0(\eta\log(1/\eta))^{1/(n_c+1)}
                          \mathbf1_{\{|t|\le R_0\}},\\
 \lambda_\e^*(x)&=\lambda_c+\alpha(f_\e(t)+\chi_\eta(t))
                  \qquad (u\le x\le v).
 \end{aligned}
\end{equation}
\end{construction}

The changes with $q=1,2$ need not give convergent integrals
over $\R$. We omit them only in $P_1-P_0$ and keep them in
$F_\e$. The extra subtraction of $\alpha\chi_\eta$ will bound
propagation polynomially without an internal gap.

On the tails $r=|t|\ge R_0$ put $\varsigma=\sgn t$, $a=\alpha r$.
Use $j_*=1$ on the left and $j_*=n_c$ on the right. With
$D_r^{\rm out}=\diag(r^{a_i-a_{j_*}})$ the change from tail
to group coordinates is
\begin{equation}\label{eq:tailframe}
 D(x)=D_\alpha D_r^{\rm out},\qquad
 D_{ii}(x)=\begin{cases}a^{a_i}&(t<0),\\
                 \alpha^{k-1}a^{a_i-k+1}&(t>0).\end{cases}
\end{equation}
For the polynomial $A_*$ after removing $\lambda_c$, the equation with
$\dd\tau=r\dd t$ is $\eta\partial_\tau Y=(H_\e+\eta G)Y$, where
\begin{equation}\label{eq:wtail}
 H_e=r^{-1}(D_r^{\rm out})^{-1} F_e D_r^{\rm out},\qquad
 G=-\varsigma r^{-2}\diag(a_i-a_{j_*}).
\end{equation}

\begin{lemma}\label{lem:tailaction}
For sufficiently large fixed $R_0$ each $H_e$ has a simple real
leading eigenvalue $f_e/r$ with a uniform gap. The integral in
\eqref{eq:unfoldpoly} is absolutely convergent with uniformly bounded
absolute integral. For any fixed $C_0$ in \eqref{eq:wnorm},
uniformly as $(\e,\xi)\to(0,0)$, $\e>0$,
\begin{equation}\label{eq:wgrowth}
 \begin{aligned}
 \int_u^v(\lambda_\e^*-\lambda_\xi)\dd x
     &=\alpha^2(\mathcal J_{\e,\xi}+o(1)),\\
 \int_u^v|\lambda_\e^*-\lambda_\xi|\dd x&=O(\alpha^2).
 \end{aligned}
\end{equation}
\end{lemma}
The proof in Section~\ref{app:tailaction} uses the gap in
\eqref{eq:wtail} to control the unbounded part of the integral.

\subsection{A finite integral for the signed transfer}
To test an exponentially small projection on a bounded $t$
interval we include enough of both regular tails to control
the relative errors in their transports.

In group coordinates at $(e,\xi)=(0,\xi)$ use a leading column
$r_-$ at $u$ and row $\ell_+$ at $v$, normalized by
$(r_-)_1=(\ell_+)_{n_c}=1$. Let $\ell_-,r_+$ be their duals,
so $\ell_-r_-=\ell_+r_+=1$. Define the map and its tested entry
\begin{equation}\label{eq:Jmap}
 T_*=R(v)r_+\ell_-L(u),\qquad
 D_\e^*=\ell_+L(v)V^*(v,u)R(u)r_- .
\end{equation}
In the current order-zero frames at $\xi$, this test gives one
on $T_*$. It differs from \eqref{eq:factor} only by eigenvector
normalizations.

\begin{construction}\label{con:exporder}
On each tail in \eqref{eq:wtail} let $p,l$ be a unit leading
column of $H_\e$ and its dual, oriented with $p_1>0$ on the
left and $l_{n_c}>0$ on the right. For $R_*>R_0$ denote by
$\mathcal O$ the two intervals $[t_u,-R_*]$ and $[R_*,t_v]$ in
increasing order. With $D(x)$ from \eqref{eq:tailframe} set
\begin{equation}\label{eq:wB}
 \begin{aligned}
 B_\e={}&\big(l(t_u)D(u)^{-1}r_-\big)
      \big(\alpha^{1-k}\ell_+ D(v)p(t_v)\big)\\
 &{}\cdot\exp\left(\int_{\mathcal O}l(Gp-\partial_\tau p)\dd\tau\right).
 \end{aligned}
\end{equation}

On $[-R_*,R_*]$ use the full matrix in the frame reduced
through order $J$, retaining the actual remainder. Subtract
$\lambda_\e^*\Id$, conjugate by $\diag(D_\alpha,\Id)$ and
divide by $\alpha$ to obtain the generator for $\eta\partial_t$.
Write it as $H_s+B(t)$, where $H_s=\diag(0,L_s/\alpha)$
and $L_s$ is the order-zero lower block at $(c,0,0)$ minus
$\lambda_c\Id$. Omit the lower block when absent.
With $P(t,s)=\exp((t-s)H_s/\eta)$ form
\begin{align}
 U_0(t)&=P(t,-R_*),\qquad
 U_{j+1}(t)=\frac1\eta\int_{-R_*}^t P(t,s)B(s)U_j(s)\dd s ,
 \label{eq:wseries}\\
 C_{\e,R_*,N}&=(l(R_*)D_+^{-1},0)
   \left(\sum_{j=0}^N U_j(R_*)\right)
             \binom{D_-p(-R_*)}{0},
 \label{eq:wtest}
\end{align}
where $D_\pm=D_r^{\rm out}(\pm R_*)$.
\end{construction}

We estimate the error for exact integrals. Their number grows
and terms can be large, so fixed floating-point precision can fail.

\begin{theorem}\label{thm:weights}
Assume Definition~\ref{def:levels} with $k\ge3$ and
\eqref{eq:unfoldscale}. For sufficiently large $R_0$ and then
$C_0$, $V^*$ normalized by \eqref{eq:wnorm} satisfies
\eqref{eq:poly} on all subintervals. For each fixed $K>0$
there are $R_*>R_0$ and $C_K>0$ such that, with
$N=\lceil C_K/\eta\rceil$ and $C_\e=C_{\e,R_*,N}$, we have
\begin{equation}\label{eq:warbitrary}
 V^*(v,u)=\alpha^{k-1}
  \big\{B_\e C_\e\big(T_*+O(\eta)\big)+O(\ce^{-K/\eta})\big\}.
\end{equation}
Here $|B_\e|$ is bounded above and away from zero, and $C_\e$ is
polynomially bounded in $1/\e$. All estimates are uniform as
$(\e,\xi)\to(0,0)$ with $\e>0$, for sections in compact regular
subintervals on opposite sides of $c$.
\end{theorem}
In Section~\ref{app:weights} we use $\chi_\eta$ to absorb
triangularization costs on short intervals. On the tails the
second singular value decays exponentially in $\tau/\eta$.
Thus extending \eqref{eq:wseries} far enough into both tails
gives the absolute error in \eqref{eq:warbitrary}. To compare
with a transfer computed without $\chi_\eta$, convert both the
action and the projection by \eqref{eq:renorm}.

\subsection{Competition between the two effects on exit}
Since $\e/\eta=\alpha^2$, a projection of size $\exp(-D/\eta)$
for fixed $D>0$ can offset the growth correction \eqref{eq:wgrowth}
while exceeding every $\exp(-c/\e)$, $c>0$. Define
\begin{equation}\label{eq:loss}
 \mathfrak d_\e=-\eta\log|\alpha^{1-k}D_\e^*|,
 \qquad -\log 0=+\infty .
\end{equation}

\begin{corollary}\label{cor:weightloss}
Under Theorem~\ref{thm:weights}, $\liminf\mathfrak d_\e\ge0$ and
for each fixed $K>0$ with the corresponding choice of $C_\e$,
\begin{equation}\label{eq:wcap}
 \min(\mathfrak d_\e,K)=\min(-\eta\log|C_\e|,K)+O(\eta).
\end{equation}
Assume the uniform hypotheses of Theorem~\ref{thm:return}
with terminal interval $[u_T,v_T]$ and a single crossing
interval $I_1=[u,v]\subset(a,u_T)$. Allow finite entrance
order $m$ as in Corollary~\ref{cor:weak}, with $E_i=0$ for $i<m$
and $|E_m|\ge c_0>0$ at each current parameter, $m$ fixed.
Let $b_\xi\in(u_T,v_T)$ be the transverse zero after entry,
$\int_a^{b_\xi}\lambda_\xi(x)\dd x=0$.
For bounded $\mathfrak d_\e$ the first hit satisfies
\begin{equation}\label{eq:wexit}
 x_\ext=b_\xi+
 \frac{\alpha^2}{\lambda_\xi(b_\xi)}
      \big(\mathfrak d_\e-\mathcal J_{\e,\xi}\big)+o(\alpha^2).
\end{equation}
If $\limsup\mathfrak d_\e<K$, use $\alpha^{k-1}B_\e C_\e T_*$
in Construction~\ref{con:product} and the full integral of
$\lambda_\e^*$ from \eqref{eq:wnorm} on $[u,v]$ in
\eqref{eq:joinroot}. Then \eqref{eq:return}--\eqref{eq:clock}
hold with errors $O(\e\eta)$ in position and $O(\eta)$ in
physical time.
If $\mathfrak d_\e\to\infty$, there is no return through
$b_\xi+C\alpha^2$ for any fixed $C$ and all sufficiently small $\e$.
\end{corollary}
\begin{proof}
The bound \eqref{eq:poly} gives the lower limit since $\eta\mathcal L=o(1)$.
Testing \eqref{eq:warbitrary} and using $|B_\e|\asymp1$ gives
$\max\{|\alpha^{1-k}D_\e^*|,\ce^{-K/\eta}\}
\asymp\max\{|C_\e|,\ce^{-K/\eta}\}$ by absorption of $O(\eta)|C_\e|$.
Taking logarithms proves \eqref{eq:wcap}.
The proof of Corollary~\ref{cor:weak} is uniform at fixed order
$m$ by the bound on $|E_m|$ and the uniform estimates in
Lemma~\ref{lem:entrycut}. For bounded loss,
\[
 -\e\log |K_\e(b_\xi)|=\alpha^2\mathfrak d_\e+O(\e\mathcal L),
\]
since the other factors are bounded above and below apart
from fixed powers. Now $\e\mathcal L=o(\alpha^2)$. Use
\eqref{eq:wgrowth} in \eqref{eq:joinroot} with $L_\e=K_\e$ and
expand at $b_\xi$ to obtain \eqref{eq:wexit}.
If $\limsup\mathfrak d_\e<K$, then $K-\mathfrak d_\e\ge\kappa>0$
eventually. In \eqref{eq:warbitrary} the absolute residual
relative to the tested entry is $O(\ce^{-\kappa/\eta})$.
Thus the relative error is $O(\eta)$, and
Theorem~\ref{thm:return}\textup{(3)} gives the finer errors.
The $o(\alpha^2)$ estimate in \eqref{eq:wgrowth} alone does
not imply an $O(\e\eta)$ error.
If $\mathfrak d_\e\to\infty$, \eqref{eq:matchflat} gives
$\mathcal D_\e/\alpha^2\to\infty$. By Theorem~\ref{thm:return}(2)
either the solution remains inside through a section a
fixed distance past $b_\xi$, or the root in \eqref{eq:joinroot}
satisfies $(p-b_\xi)/\alpha^2\to\infty$ by the bounded terminal
derivative. This proves the exclusion.
\end{proof}

\subsection{The scale for fixed data}
At $\xi=0$ there is a simple choice of scale using finitely many
Taylor coefficients. Write $E(x,\e,0)=\sum_{m=1}^J\e^m \mathsf E_m(x)$.
A term of order $\e^m(x-c)^l$ in entry $ij$ contributes size
$\e^m\alpha^{-q}$ on bounded $t$ intervals, with $q=b_{ij}-l$.
If some nonzero Taylor coefficient has $q>2m$, take
\begin{equation}\label{eq:highest}
 \rho=\min\{m/q:q>0,\ (\mathsf E_m)_{ij}^{(l)}(c)\ne0\},\qquad
 \alpha=\e^\rho,\qquad \eta=\e/\alpha^2 .
\end{equation}
Indeed, $\rho\in[1/k,1/2)$ and \eqref{eq:unfoldscale} holds
with $\zeta=\rho$. Only orders $m<k/2$ can attain the minimum.
The limiting polynomial is
\begin{equation}\label{eq:Fgeneral}
 F_{\rm lim}=tD_0(c)+U(0,c)+
 \left[\sum_{m,l:\ m=\rho q}
             \frac{(\mathsf E_m)_{ij}^{(l)}(c)}{l!}\, t^l\right]_{ij}.
\end{equation}
The same tail estimate as in Lemma~\ref{lem:tailaction} gives
\[
 \mathcal J_{\e,0}\longrightarrow \mathcal J=
 \int_\R\left(\mathfrak a(F_{\rm lim}(t))
          -\max\{td_1(c),td_{n_c}(c)\}\right)\dd t .
\]
The matrix $F_{\rm lim}$ alone need not determine the limiting
loss in \eqref{eq:loss}. In \eqref{eq:flatswitch} the limit $D$
can even equal $\mathcal J$. Then the $\alpha^2$ term in
\eqref{eq:wexit} vanishes and the next terms decide the shift.

The complementary case, including $k=2$, is
\begin{equation}\label{eq:critweight}
 (\mathsf E_m)_{ij}(x)=O(|x-c|^{(b_{ij}-2m)_+}).
\end{equation}
Here $\alpha=h=\sqrt\e$ gives $\eta=1$. The equation on the
whole scaled line now determines the leading coefficient, and
the two tails can contribute nonintegral powers of $h$.
Theorem~\ref{thm:critical} in Appendix~\ref{sec:criticalchain}
treats Definition~\ref{def:levels} at $\xi=0$ under
\eqref{eq:critweight}, without a gap assumption on the bounded
part of the scaled interval. For a single chain closed only by
a corner of order $\e^m$, Proposition~\ref{prop:critzeros}
treats $k\ge3$ and $2m\ge k$.
We now calculate the action and the transfer for $2m<k$.
\section{When a Jordan chain produces a rotating leading pair}\label{sec:signed}

For a Jordan chain closed by a dominant bottom left entry,
its sign determines whether a real line leads throughout or a
conjugate pair takes the lead between two turning points. One
complex integral gives the growth correction and leading phase.

\subsection{The two actions}
Use the single group \eqref{eq:Jgroup} with $k\ge3$, $\xi=0$.
For $\lambda_c\Id+N+\e \mathsf E_1(c)$ the leading shifts of the eigenvalues
are the $k$th roots of $(\mathsf E_1(c))_{k1}$ times $\e^{1/k}$ if this
entry is nonzero \cite[Theorem~2.1 and following remark]{MBO}.
For propagation across the interval we allow a higher order
closing term. For an integer $m\ge1$ with $2m<k$, set
\begin{equation}\label{eq:negscale}
 r_*=\frac{m}{k},\qquad \alpha=\e^{r_*},\qquad
 \eta=\frac{\e}{\alpha^2},\qquad t=\frac{x-c}{\alpha},\qquad
 D=\diag(\alpha^{i-1})_{i=1}^k .
\end{equation}
On a fixed short interval $u<c<v$ take the reduction of
\eqref{eq:frame}--\eqref{eq:sylvester} through order $J=6(k+m+1)$. Write
\begin{equation}\label{eq:chainweight}
 \begin{gathered}
 A_*=\diag(\mu_i(x))+N+E(x,\e),\qquad E=O(\e),\\
 E_{k1}=\e^m(\omega(x)+O(\e)),\qquad \omega=\omega(c)\ne0,\\
 E_{ij}=O(\e^{p_{ij}}),\quad p_{ij}>r_*(i-j+1)
 \quad(i>j,\ (i,j)\ne(k,1)).
 \end{gathered}
\end{equation}
The $p_{ij}$ can be integers. The last line is automatic for $m=1$.
For $m>1$ we require a frame with these Taylor bounds throughout
the interval.

For this section take $\lambda_\e^*=\mathfrak a(A_*)$ without
the extra term in \eqref{eq:wnorm}. After subtraction
of $\lambda_c\Id$ and scaling by $D$, the polynomial $A_*$ gives
\begin{equation}\label{eq:negF}
 \eta Z_t=F_\e(t) Z,\quad
 F_\e=\alpha^{-1}D^{-1}(A_*-\lambda_c\Id)D,\quad
 F_\circ=t\diag(d_i(c))+N+\omega e_ke_1\T .
\end{equation}
By \eqref{eq:chainweight}, $F_\e\to F_\circ$ locally in every
$C^j$. Setting $e=0$ in \eqref{eq:scaled} first would omit the
corner. Put $q(t)=\max_i td_i(c)$, $p_t(z)=\prod_i(z-td_i(c))$
and let $l_+(t)$ be the unique real root of
$p_t(l_+)=|\omega|$ above $q(t)$. Define
\begin{equation}\label{eq:Jaction}
 \begin{gathered}
 J_+=\int_\R(l_+-q)\dd t,\\
 D_i^-=d_{i+1}(c)-d_1(c),\qquad D_i^+=d_k(c)-d_i(c)
 \quad(1\le i<k).
 \end{gathered}
\end{equation}
The root exists by strict increase above $q(t)$. The real
quadrature \eqref{eq:Jquad} gives $0<J_+<\infty$.

\begin{lemma}\label{lem:twoactions}
If $\omega<0$, the rightmost roots of $p_t(z)=\omega$ form
a simple nonreal conjugate pair on an interval $(t_-,t_+)$
containing zero. At each endpoint there is a double root with
a simple zero of the pair discriminant. Elsewhere the rightmost
root is real and simple. Let $l$ be the rightmost root with
nonnegative imaginary part. Then
\begin{align}
 \int_\R(l(t)-q(t))\dd t&=\exp(2\pi i/k)J_+,\label{eq:rotatedaction}\\
 \int_u^v(\lambda_\e^*-\lambda)\dd x
   &=\alpha^2\big(J_+\cos(2\pi/k)+o(1)\big).\label{eq:signedaction}
\end{align}
The integral of the absolute rate difference is $O(\alpha^2)$.
For $\omega>0$ the leading root $l=l_+$ is real and simple everywhere.
The identities \eqref{eq:rotatedaction}--\eqref{eq:signedaction}
hold with angle zero, again with absolute integral $O(\alpha^2)$
for the rate difference.
\end{lemma}
Section~\ref{app:twoactions} proves the identity by continuation
in the corner and gives a real quadrature for $J_+$.

\subsection{The signed map in the original coordinates}
For $\omega<0$ the transfer contains $2\cos(\Theta_\e/\eta)$,
where $\Theta_\e$ tends to the imaginary part of
\eqref{eq:rotatedaction}. Since an $o(1)$ error in $\Theta_\e$ may
change the sign, we use the current matrix $F_\e$ with
$f_\e=\mathfrak a(F_\e)$. By Lemma~\ref{lem:twoactions} and
compactness we can fix $l_0<t_-<t_+<r_0$ just outside the turns
so the pair stays separated in real part from all other roots
throughout $[l_0,r_0]$.

\begin{construction}\label{con:window}
For $\omega<0$ separate the pair in \eqref{eq:negF} on $[l_0,r_0]$ through order
three in $\eta$ by \eqref{eq:frame}--\eqref{eq:sylvester}, treating $F_\e$ as the
order-zero matrix. In the pair frame at order zero take the restriction of $e_1\T$
as first coordinate. On the limiting pair $e_1\T$ and $e_1\T F_\circ$
are independent. Otherwise their common kernel would contain an
eigenvector with first entry zero. Successive rows of $F_\circ$
then give zero in every entry. Independence persists for $F_\e$.

Write $M$ for the reduced $2\times2$ matrix, $p=(1,0)$, and $z$
for the reduced vector. In the coordinates
$(u_1,\eta u_1')=(pz,pMz)$ the second row is determined by
\[
 \eta^2 u_1''=a\eta u_1'+b_0u_1,\qquad
 (b_0,a)=(p M^2+\eta pM')\binom{p}{pM}^{-1}.
\]
The substitution $u_1=\exp(\int a/(2\eta))w$ gives the potential
and the integrals determining phase and amplitude
\begin{equation}\label{eq:window}
 \begin{aligned}
 Q&=b_0+a^2/4-\eta a'/2,\qquad
 \Theta_\e=\int_{l_0}^{r_0}\sqrt{(-Q)_+}\dd t,\\
 \mathcal H_\e&=\eta^{-1}\int_{l_0}^{r_0}
      \big(a/2+\sqrt{Q_+}-f_\e\big)\dd t .
 \end{aligned}
\end{equation}
Here primes denote $t$ derivatives. At $\eta=0$ with $F_\e$
held fixed, $a/2$ is half the trace of the pair and $Q$ one
quarter of its discriminant. We use smooth frames, with bounded
derivatives, obtained by projection from the limiting pair.
\end{construction}

On each exterior interval in $t$, take a unit right vector $r$
and dual $\ell$ for $f_\e$. Choose $r$ positive in its first
entry at the inner ends $l_0,r_0$. Write $t_x=(x-c)/\alpha$ and
\begin{equation}\label{eq:ptran}
 P(y,x)=r(y)\exp\left(-\int_x^y\ell r'\dd t\right)\ell(x)
\end{equation}
for transport within such an interval. Put $q_l=\sqrt{Q(l_0)}$, $q_r=\sqrt{Q(r_0)}$ and set
\begin{equation}\label{eq:windowcoef}
 \mathcal B_\e=\ce^{\mathcal H_\e}\sqrt{q_l/q_r}
 \,\frac{e_k\T P(t_v,r_0)r(r_0)}{e_1\T r(r_0)}
 \,e_1\T P(l_0,t_u)e_1 .
\end{equation}
In \eqref{eq:windowcoef}, $e_1\T P(l_0,t_u)e_1$ gives the
incident first coordinate at $l_0$. The quotient with denominator
$e_1\T r(r_0)$ converts the first coordinate at $r_0$ to the
last at $t_v$ along the outgoing line.
For $\omega>0$ use $P$ on the whole interval and take
$\mathcal B_\e=e_k\T P(t_v,t_u)e_1$. The power $\alpha^{k-1}$
below comes from the two end conversions.

\begin{theorem}\label{thm:negative}
Under \eqref{eq:chainweight} and $2m<k$, the normalized propagator satisfies
\eqref{eq:poly} on $[u,v]$ with $M=r_*(k-1)+(1-2r_*)/3$.
There are constants $0<b_1<b_2$ with $b_1\le \mathcal B_\e\le b_2$.
For the original equation, with $r_+(v),\ell_-(u)$ as in
\eqref{eq:Jmap}, we have
\begin{equation}\label{eq:fullneg}
 \begin{aligned}
 V^*(v,u)&=\alpha^{k-1}
   \big(\mathcal B_\e D_\e R(v)r_+(v)\ell_-(u)L(u)+O(\eta)\big),\\
 D_\e&=\begin{cases}
 1,&\omega>0,\\
 2\cos(\Theta_\e/\eta),&\omega<0 .
 \end{cases}
 \end{aligned}
\end{equation}
For $\omega<0$, $\Theta_\e\to J_+\sin(2\pi/k)>0$.
The error in the parentheses is absolute, uniformly for endpoints
in compact subsets on opposite sides of $c$. For unit inputs $z$
with $|\ell_-(u)L(u)z|\ge c_0>0$, if $|D_\e|\gg\eta$ then,
with $T_*$ as in \eqref{eq:Jmap},
\[
 \frac{\norm{V^*(v,u)z}}
      {\norm{\alpha^{k-1}\mathcal B_\e D_\e T_*z}}
 =1+O(\eta/|D_\e|).
\]
\end{theorem}
Section~\ref{app:negative} matches \eqref{eq:ptran} to the scalar
equation $\eta^2 w''=Qw$. Its normalized propagator across
the turns contains the factor $2\cos(\Theta_\e/\eta)$
by \eqref{eq:air} in Lemma~\ref{lem:air}.
Testing the $(k,1)$ entry before applying Lemma~\ref{lem:ends}
recovers the power $\alpha^{k-1}$ even in the error term.

\subsection{The phase correction and the first hit}
When the scaled equation itself has constant coefficients apart
from the linear diagonal, one can evaluate the order-one phase
shift. Set
\begin{equation}\label{eq:homdata}
 \begin{gathered}
 C_+=|\omega|^{1-1/k}\prod_{i=1}^{k-1}
        (D_i^+/D_i^-)^{i/k-1/2},\\
 \Theta_0=J_+\sin(2\pi/k),\qquad \psi_k=\pi(1-1/k).
 \end{gathered}
\end{equation}

\begin{corollary}\label{cor:constantphase}
Suppose $F_\e=F_\circ$ in \eqref{eq:negF}.
For $\omega<0$ the coefficient $\mathcal B_\e D_\e$ in \eqref{eq:fullneg}
may be replaced by
\begin{equation}\label{eq:cosshift}
 2C_+\cos(\Theta_0/\eta+\psi_k)
\end{equation}
with the same absolute $O(\eta)$ error. For $\omega>0$ the
corresponding replacement is $C_+$.
\end{corollary}

The proof in Section~\ref{app:transport} computes the transport
for a positive corner and follows its argument under continuation.
In particular omitting $\psi_k$ changes the leading coefficient
along some sequences.

The case $k=4$, $d_i(c)=2(i-1)/3$, $\omega=-1$ distinguishes the
two parts of \eqref{eq:rotatedaction}. Here
\[
 l=t+\sqrt{5t^2/9+\sqrt{16t^4/81-1}}
\]
with the principal square roots. For the curves of Figure~\ref{fig:oscillation}(a),
$\int_\R(\Re l-q)=0$ but $\int_\R\Im l=J_+\simeq1.61739$
by \eqref{eq:rotatedaction} and \eqref{eq:Jquad}. For panel (b)
we use \eqref{eq:negF} with $F_\e=F_\circ$, $Z(-4)=e_1$.
For the simple rightmost root at complex corner $G$ take
the transport $P_G$ of \eqref{eq:ptran} from the upper half-plane
(Section~\ref{app:transport}, Step~1). At these cuts the analogue
of $C_+$ is $C_4=|e_4\T P_{-1+i0}(4,-4)e_1|\simeq0.58025$.
We subtract the two real tails from the rotated action and the
logarithm of the transport, preserving the phase. The absolute and
relative quadrature tolerances were $2\cdot10^{-12}$. We compare
$Z_4(4)\exp(-\eta^{-1}\int_{-4}^4\Re l)/(2C_4)$ with the cosine
in \eqref{eq:cosshift} for $1/\eta=8,8.25,\ldots,20$.

We used DOP853 for the direction and log norm. With relative
and absolute tolerance pairs $(2\cdot10^{-12},8\cdot10^{-14})$
and $(6\cdot10^{-10},3\cdot10^{-12})$, the two ratios differed
by less than $2.48\cdot10^{-10}$ at all 49 points.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/oscillation.pdf}
\caption{The two turning points for $k=4$ and the predicted
phase compared with numerical transmission (circles).}
\label{fig:oscillation}
\end{figure}

Suppose \eqref{eq:chainweight} is the only leading crossing in
Theorem~\ref{thm:return}, with finite entrance order as in
Corollary~\ref{cor:weak}. Write
$\lambda_b=\lambda(b)$. For negative $\omega$, on
$|\cos(\Theta_\e/\eta)|\ge c_0>0$, \eqref{eq:signedaction}
and \eqref{eq:fullneg} give
\begin{equation}\label{eq:negmove}
 x_\ext=b-\frac{J_+\cos(2\pi/k)}{\lambda_b}\alpha^2+o(\alpha^2).
\end{equation}
Indeed the logarithm of the nonzero factor costs
$O(\e\mathcal L)=o(\alpha^2)$ in \eqref{eq:joinroot}.
Positive $\omega$ gives the same displacement with the cosine
of $2\pi/k$ replaced by one. For $\omega<0$ we get delay for $k=3$ and advance for $k\ge5$.
For $\omega<0$ and $k=4$, necessarily $m=1$ and the leading
integral cancels.
With constant slopes and only $\e\omega$ in the corner of $E$
(all other entries zero), the tails omitted from
\eqref{eq:rotatedaction} cost $O(\alpha^4)=O(\e)$ in $S^*$.
Thus for entrance order zero and $|\cos(\Theta_\e/\eta)|\ge c_0>0$,
the delay is $3\e\mathcal L/(4\lambda_b)+O(\e)$.
For variable coefficients the full integral in \eqref{eq:joinroot}
determines the shift, including terms that may exceed $\e\mathcal L$.

For a fixed system, cancellation can invalidate \eqref{eq:negmove}
along other sequences. We now prove the existence of zeros of the exact amplitude
$\mathcal A_{\e,v_T}$ of \eqref{eq:amplitude}, with $v_T$ the
observation endpoint.
\begin{corollary}\label{cor:reszeros}
Fix the system and the input of Theorem~\ref{thm:return}, with
terminal interval $[u_T,v_T]$ satisfying \eqref{eq:delay}--\eqref{eq:budget}.
Assume finite entrance order as in Corollary~\ref{cor:weak} and a
single leading crossing \eqref{eq:chainweight} with $\omega<0$,
$2m<k$ on $[u,v]\subset(a,u_T)$. Along one sequence
$\e\downarrow0$ there is no return through $v_T$. For every
$b'\in[b,v_T)$ there is another sequence along which $x_\ext\to b'$.
\end{corollary}
\begin{proof}
Projection from the limiting pair gives smooth frames for
$\e>0$. Thus $Q$ varies continuously and
$\Theta_\e/\eta\to+\infty$ continuously. Select decreasing
parameters at successive increasing multiples of $\pi$.
With orientations fixed, \eqref{eq:fullneg} and \eqref{eq:matchflat}
give alternating signs of $\mathcal A_\e$ and a power lower
bound on its modulus. The amplitude is continuous for $\e>0$ by
continuous dependence and the contraction in
Lemma~\ref{lem:reference}. Its zeros exclude return through $v_T$
by Theorem~\ref{thm:return}\textup{(2)}.
The multiples themselves give the limit $b$. For $b'>b$ use
continuity between a zero and an adjacent multiple to obtain
$|\mathcal A_\e|=\exp(-S^*(b')/\e)$. By \eqref{eq:joinroot}, $p=b'+O(\e)$ in
Theorem~\ref{thm:return}\textup{(2)} with $b'<h_0<v_T$, giving
the stated limit.
\end{proof}

\subsection{Several intervals with a leading conjugate pair}
The same calculation applies to several coupled blocks if each
turn involves an isolated pair. Return to the \emph{interior}
interval $[u,v]=I_j$, $u<c<v$, and $T_*$ in \eqref{eq:Jmap}. Use
Definition~\ref{def:levels} with $k\ge3$, $\xi=0$,
$\alpha=\e^{1/k}$, $\eta=\e/\alpha^2$ and $J=6(k+2)$. Take
$\lambda_\e^*=\mathfrak a(A_*)$ without the extra term in
\eqref{eq:wnorm}. The limit of $F_\e$ in \eqref{eq:scaled} is
\[
 F(t)=tD_0(c)+\mathsf P,\qquad
 \mathsf P_{ij}=U(0,c)_{ij}+
       \mathbf1_{\{a_i=k-1,\ a_j=0\}}(\mathsf E_1(c))_{ij} .
\]
Suppose the rightmost eigenvalue of $F(t)$ is real, simple and
strictly dominant outside finitely many disjoint bounded closed
intervals of positive length. On each interval require a leading
pair separated in real part from the rest. Its discriminant
has simple zeros at the ends and is negative in the interior.
On each slightly extended interval $[l_j,r_j]$ assume a smooth
real row $p_j(t)$ such that $p_j$ and $p_jF$ restrict to independent
rows on the pair. Choose the extensions disjoint.

\begin{corollary}\label{cor:windows}
Under these hypotheses the conclusion \eqref{eq:wgrowth} holds
with $\lambda_\xi=\lambda$ and $\mathcal J_{\e,\xi}$ replaced by
\[
 \mathcal J=\int_\R
 \big(\mathfrak a(F(t))-\max\{td_1(c),td_{n_c}(c)\}\big)\dd t .
\]
The normalized propagator satisfies \eqref{eq:poly} with
$M=(k-1)/k+(1-2/k)/3$, and
\begin{equation}\label{eq:severalcos}
 V^*(v,u)=\alpha^{k-1}
   \left(\mathcal B_\e T_*\prod_j 2\cos(\Theta_{\e,j}/\eta)+O(\eta)\right),
 \qquad 0<b_1\le |\mathcal B_\e|\le b_2 .
\end{equation}
Compute $Q_j,\Theta_{\e,j},\mathcal H_{\e,j}$ by
Construction~\ref{con:window} on $[l_j,r_j]$, including the variation
of the first coordinate $p_j(t)$ in the frame derivative.
To obtain $\mathcal B_\e$, compose \eqref{eq:ptran} on the regular
pieces, inserting at each extended interval the map
\[
 r(l_j)\ \longmapsto\
 \ce^{\mathcal H_{\e,j}}\left(\frac{Q_j(l_j)}{Q_j(r_j)}\right)^{1/4}
 \frac{p_j(l_j)r(l_j)}{p_j(r_j)r(r_j)}\, r(r_j)
\]
between its two leading lines. Take the $(n_c,1)$ entry of the
result. Here $r(t)$ is a unit leading vector in the scaled frame
on each regular piece. The empty product of cosines is one.
\end{corollary}
The proof in Section~\ref{app:windows} shows why the power of
$\eta$ in the subinterval bound is independent of the number of
pairs.

If the cosine product is $O(\eta)$, \eqref{eq:severalcos} need
not determine the sign. To use \eqref{eq:warbitrary} in
Theorem~\ref{thm:weights}, keep $[u,v]$, $A_*$ through $J=6(k+2)$,
the tests in \eqref{eq:Jmap} and all rates outside $[u,v]$ fixed.
Use a subscript $+$ for the rate
\eqref{eq:wnorm} and corresponding quantities, leaving the present
rate $\lambda_\e^*=\mathfrak a(A_*)$ unmarked. For small $\e$,
\begin{equation}\label{eq:renorm}
 \begin{aligned}
 I_\chi&=\int_{t_u}^{t_v}\chi_\eta\dd t
       =2R_0 C_0(\eta\log(1/\eta))^{1/(n_c+1)},\\
 \lambda_{\e,+}^*-\lambda_\e^*&=\alpha\chi_\eta,\quad
 S_+^*(v)-S^*(v)=\alpha^2 I_\chi,\\
 D_{\e,+}^*&=\ce^{-I_\chi/\eta}D_\e^*,\qquad
 \mathfrak d_{\e,+}=\mathfrak d_\e+I_\chi .
 \end{aligned}
\end{equation}
Indeed $\dd x=\alpha\dd t$ in \eqref{eq:phase}. Beyond $v$,
$\ce^{S_+^*/\e}K_{\e,+}=\ce^{S^*/\e}K_\e$. At a zero both losses are
infinite. Although $I_\chi=o(1)$, it exceeds the $O(\eta)$ error
in \eqref{eq:wcap}. Apply \eqref{eq:wcap} to
$\min(\mathfrak d_{\e,+},K)$ with fixed $K$. The finer root
estimate in Corollary~\ref{cor:weightloss} requires
$\limsup\mathfrak d_{\e,+}<K$ and the full $S_+^*$.

\subsection{Relative accuracy when the scaled gap persists}
Without turns in Corollary~\ref{cor:windows}, two corrections
to the scaled transport retain $O(\e^2)$ accuracy in position
under Theorem~\ref{thm:return}(3), without solving the full group equation.

Use $H=F_\e/\langle t\rangle$, $\langle t\rangle=(1+t^2)^{1/2}$
and $\partial=\partial_\tau$ with $\dd\tau=\langle t\rangle\dd t$. Write $\Lambda,r,\ell$ for the
simple leading eigenvalue of $H$, its unit column and its dual.
Set $G=H-\Lambda\Id-r\ell$ and define
\begin{equation}\label{eq:Jtransport}
 \begin{aligned}
 X_0&=r,\qquad
 X_{j+1}=G^{-1}\left(\partial X_j+
       \sum_{i=0}^j((\partial\ell)X_i)X_{j-i}\right),\quad j=0,1,\\
 X&=r+\eta X_1+\eta^2 X_2,\\
 B_\e^{\rm reg}&=e_{n_c}\T r(t_v)
       \exp\left(\int_{\tau(t_u)}^{\tau(t_v)}(\partial\ell)X\dd\tau\right)
       \ell(t_u)e_1 .
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:corrected}
Assume the hypotheses of Corollary~\ref{cor:windows} with
no intervals of complex growth. Let $r_0,\ell_0$ be the unit
leading column and its dual for
$\sin\phi\,D_0(c)+\cos\phi\,\mathsf P$ on $[-\pi/2,\pi/2]$, with
$r_0(-\pi/2)=e_1$, $r_0(\pi/2)=\sigma_0 e_{n_c}$.
Then \eqref{eq:poly} holds with $M=(k-1)/k$, and
\begin{equation}\label{eq:corrected}
 \begin{aligned}
 V^*(v,u)&=\alpha^{k-1}\left(B_\e^{\rm reg}T_*+O(\e)\right),\\
 B_\e^{\rm reg}&=\sigma_0\exp\left(-\int_{-\pi/2}^{\pi/2}
                  \ell_0 r_0'\dd\phi\right)+O(\alpha).
 \end{aligned}
\end{equation}
For the single chain of \eqref{eq:chainweight} with $m=1$,
$\omega>0$, the constant in the second line is $C_+$ of
\eqref{eq:homdata}. More generally if $D_0(c)$ is diagonal and
$\mathsf P$ is nonnegative and irreducible the gap is automatic,
$\sigma_0=1$, and $\mathcal J>0$ in Corollary~\ref{cor:windows}.
\end{proposition}

Section~\ref{app:corrected} proves this refinement. The first line of
\eqref{eq:corrected} uses the current transport, since the error
$O(\alpha)$ in the limiting constant would cost $O(\e\alpha)$
in position. Consider finitely many groups satisfying
Proposition~\ref{prop:corrected} at fixed positive distances
from one another. Let $k_*$ be their greatest chain length.
Suppose Theorem~\ref{thm:return} applies with finite entrance order,
and for all remaining transfers, normalized by $\lambda$, we
have $\e^M\le |D_j|\le \e^{-M}$ with some fixed $M>0$. Then
\[
 x_\ext=b-\frac{\e^{2/k_*}}{\lambda(b)}
          \sum_{c:\ k(c)=k_*}\mathcal J_c+o(\e^{2/k_*}),
\]
where $\mathcal J_c$ denotes the integral of Corollary~\ref{cor:windows}
at $c$. Indeed $\e\log|K_\e|=O(\e\mathcal L)$, so the largest
changes in $S^*$ in \eqref{eq:joinroot} give this formula even
if their sum vanishes. The more accurate root uses the full $S^*$
and the first line of \eqref{eq:corrected}.
\subsection{A loss invisible to the Taylor series}
Small transfer can also arise without oscillation. A coupling
flat in $\e$ permits any prescribed positive limit in \eqref{eq:loss},
with the same Taylor coefficients. The two normalizations of
\eqref{eq:renorm} give the same limit.

\begin{proposition}\label{prop:flatloop}
Let $s=x+1$, $d=(0,2/3,4/3,2)$ and use $\dot x=\e$,
$y(-2)=e_1$. Use $N$ from \eqref{eq:Jgroup} with $k=4$.
For $D>0$ and $\sigma=\pm1$ take the linear matrix
\begin{equation}\label{eq:flatloop}
 A=-\Id+s\diag(d)+N+\e e_3 e_1\T+
          \sigma\e\exp(-D/\e^{1/3})e_4 e_1\T.
\end{equation}
All these matrices have the same Taylor series in $\e$ and no
common proper nonzero invariant subspace as $x$ varies for fixed
$\e>0$. Here $\rho=1/3$, $\mathcal J>0$, $\mathfrak d_\e\to D$, and with
$b=(\sqrt5-1)/2$ and $t_0=(9/16)^{1/3}$,
\begin{equation}\label{eq:flatswitch}
 \begin{aligned}
 x_\ext&=b+\frac{D-\mathcal J}{\sqrt5}\e^{2/3}
      +\frac{\e}{\sqrt5}\left(\tfrac12\mathcal L+\tfrac98
                  -\log(C_*\norm{r_+(b)})\right)+O(\e^{4/3}),\\
 C_*&=\sqrt{2\pi t_0/3}\;3^{-1/3}2^{-1/6}.
 \end{aligned}
\end{equation}
Here $r_+(b)$ is the leading eigenvector of $A(b,0)$ normalized
to have last entry one.
The last component at return has sign $\sigma$.
\end{proposition}
The proof in Section~\ref{app:flatloop} uses a single transfer
from the first three coordinates to the last. In particular the
leading displacement in \eqref{eq:flatswitch} can have either sign.

\section{First contact at a multiple zero of the integrated rate}\label{sec:contact}

Formula~\eqref{eq:shift} divides by $\lambda(b)$. When
$\lambda(b)=0$, the transmitted amplitude may decide existence.
For a linear continuation $Y$ we test for first contact, including
tangency, by studying $\e\log(\norm{Y}/\delta)$ in a local
coordinate. The polynomial estimate \eqref{eq:logit} requires
the exact partition by derivative zeros and exact data at both
ends of the cell containing the first hit.

\subsection{The height transmitted to a regular interval}
Here and in Section~\ref{sec:feedback} take $[u,v]$ regular
and terminal with no additional evolving slow variable.
Let $u<b<v$, $S'=\lambda$ there and $S<0$ on $[u,b)$, allowing
earlier crossings in $S(u)$. We now use $n\ge2$ for the multiplicity
of the zero of $S$ at $b$, independently of the fast dimension.
In place of the terminal conditions in \eqref{eq:delay} assume
\begin{equation}\label{eq:contact}
 S(b)=\cdots=S^{(n-1)}(b)=0,\qquad
 \alpha=S^{(n)}(b)/n!,\qquad (-1)^n \alpha<0 .
\end{equation}
Locally write $x=X(t)$ with
\[
 t=(x-b)\left(\frac{S(x)}{\alpha(x-b)^n}\right)^{1/n},\quad
 X(0)=b,\quad X'(0)=1,\quad S(X(t))=\alpha t^n .
\]
Taylor's formula extends the quotient smoothly by one at $b$.
Thus $X$ is smooth and increasing on a short interval.

Suppose there has been no return through $u$ and continue by
\eqref{eq:linear}, $Y(u)=y(u)$. With $r,\ell$ as in
Definition~\ref{def:regular}, put
\begin{equation}\label{eq:contactin}
 Z=\ce^{-S/\e}Y,\quad D=\ell(v)Z(v),\qquad
 \e\log^+\norm{Z(u)}=o(1),\quad \e\log|D|=o(1).
\end{equation}
This allows subexponential size at $u$ but excludes exponential
loss at $v$.
\begin{center}
\begin{tabular}{@{}lll@{}}
$n$ & Multiplicity of the zero of $S$ at $b$ & \eqref{eq:contact}\\
$D$ & Signed projection $\ell(v)Z(v)$ at the terminal cut & \eqref{eq:contactin}\\
$d_\e$ & Height $\norm{Y(b)}/\delta$ of the linear continuation & \eqref{eq:height}
\end{tabular}
\end{center}
Under the hypotheses of Theorem~\ref{thm:return}
up to $u$ with $S<0$ on $(a,u]$ and finite entrance order as
in Corollary~\ref{cor:weak}, both bounds in \eqref{eq:contactin} follow if
$\e\log|K_\e(u)|=o(1)$. Indeed, the proof of the first line
of \eqref{eq:matchflat} needs only these upstream hypotheses
and gives
\begin{equation}\label{eq:incomingheight}
 Z(u)=\ce^{(S^*(u)-S(u))/\e}K_\e(u)\big(r(u)+O(\e)\big).
\end{equation}
Apply \eqref{eq:gapped} from $u$ to $v$. We retain the actual
height at $b$ since a small relative error can change the number
of contacts.

\begin{lemma}\label{lem:height}
Under \eqref{eq:contact} and \eqref{eq:contactin}, on any fixed
smaller closed interval about $b$ in $(u,v)$ write
\begin{equation}\label{eq:height}
 M(X(t))=\norm{Y(X(t))}=\delta d_\e R_\e(t)\ce^{\alpha t^n/\e},
 \qquad d_\e=\norm{Y(b)}/\delta,\quad R_\e(0)=1 .
\end{equation}
Write $\mathfrak c=\ell A_1r-\ell r'$ for the transport rate
$c$ in \eqref{eq:regular}, reserving $c$ below for a nonlinear
coefficient. Then
\begin{align}
 d_\e&=\frac{|D|}{\delta}\exp\left(-\int_b^v \mathfrak c\right)(1+O(\e)),
 \qquad R_\e(t)=\exp\left(\int_b^{X(t)} \mathfrak c\right)+O(\e),\notag\\
 r_\e(x)&=Y(x)/M(x)=(\sgn D)r(x)+O(\e).\label{eq:unitline}
\end{align}
The errors in $R_\e,r_\e$ hold in every fixed $C^j$ norm.
On the same smaller intervals define the dual row by
\begin{equation}\label{eq:heightrow}
 \ell_\e(x)=\frac{\ell(v)V_\e(v,x)}
                   {\ell(v)V_\e(v,x) r_\e(x)}
            =(\sgn D)\ell(x)+O(\e)
            \quad\text{in } C^j .
\end{equation}
If instead $|D|\le\ce^{-c/\e}$ for some fixed $c>0$, retaining
the upper bound at $u$, there is no return through a sufficiently
short fixed neighborhood of $b$.
\end{lemma}
\begin{proof}
We compare the incoming solution with the propagation of the
leading vector, using the column and row
\begin{equation}\label{eq:heightpair}
 F(x)=V_\e(x,u)r(u),\qquad L(x)=\ell(v)V_\e(v,x).
\end{equation}
By composition in \eqref{eq:phase}, $L(x)F(x)=\ell(v)V_\e(v,u)r(u)$
is constant. It is bounded away from zero by \eqref{eq:gapped}.
On smaller intervals $F$ and $L$ have the leading terms from
\eqref{eq:regular} with $O(\e)$ errors in $C^j$.
Indeed \eqref{eq:frame}--\eqref{eq:sylvester} separate the two
blocks through order $j+2$. The slow scalar propagator has
smooth coefficients after normalization and the complementary
terms from the ends decay exponentially. The remainder in the
propagator is $O(\e^{j+2})$ by \eqref{eq:duhamel}. Differentiating
the equations for the error costs at most one power per derivative,
using the differentiated bounds for the matrix remainder.

The exterior square estimate in Lemma~\ref{lem:ends} gives
$\norm{Z(x)\wedge F(x)}\le C\ce^{-c_0/\e}\norm{Z(u)}$ away from $u$.
Since $L(x)Z(x)=D$, contraction with $L(x)$ gives, for some $c_2>0$,
\begin{equation}\label{eq:heightdecomp}
 Z(x)=D F(x)/(L(x)F(x))+O(\ce^{-c_2/\e}) .
\end{equation}
The difference solves the normalized linear equation, so fixed
derivatives only cost powers of $\e^{-1}$. Division by $|D|$
is harmless under \eqref{eq:contactin}. Taking norms, ratios and
unit vectors proves the assertions. With the exponential upper
bound on $|D|$ the same decomposition gives exponential smallness
of $Y$ near $b$, by shortening the interval. Before that interval
use $S<0$ and bounded normalized propagation.
\end{proof}

In particular, \eqref{eq:incomingheight} and \eqref{eq:gapped} give
\begin{equation}\label{eq:joinedheight}
 d_\e=\frac{|K_\e(u)|}{\delta}
   \exp\left(\frac{S^*(u)-S(u)}{\e}
                    +\int_u^b\mathfrak c(x)\dd x\right)(1+O(\e)).
\end{equation}

\subsection{First contact and its accuracy}
To convert the height to a first hit choose $T_0>0$ small and
fixed. On $[-T_0,T_0]$ put
\begin{equation}\label{eq:heightfunction}
 H=\log d_\e,\qquad g(t)=\log R_\e(t),\qquad
 f(t)=\alpha t^n+\e(H+g(t)).
\end{equation}
Thus $f(t)=\e\log(M(X(t))/\delta)$, $\e H=o(1)$ and $g(0)=0$.
Exponential smallness through $X(-T_0)$ identifies first contact
with the first zero of $f$.
Varying $H$ on the same ray keeps each stationary point $s$
fixed. The logarithmic height for tangency there is
$H_s=-\alpha s^n/\e-g(s)$.

\begin{theorem}\label{thm:contact}
Under the hypotheses of Lemma~\ref{lem:height} with
\eqref{eq:contactin}, the following conclusions hold for small $\e$.

\textup{(1)} An odd $n$ always gives a return near $b$. For even $n$ there
is a return through $X(T_0)$ exactly when
\begin{equation}\label{eq:heightthreshold}
 H\ge H_*=-\max_{|t|\le T_0}\{\alpha t^n/\e+g(t)\}.
\end{equation}
There are at most $n$ zeros of $f$ in $[-T_0,T_0]$, counted with
multiplicities. Partition $[-T_0,T_0]$ at all zeros of
$f^{(j)}$, $1\le j<n$. When contact occurs, $t_\ext$ lies in
the first cell $[l,r]$ with $f(l)f(r)\le0$. If $l<t_\ext<r$,
the exact cell and the values of $f^{(j)}$ at both ends,
$0\le j<n$, determine a polynomial of degree at most $n$ with a
root $\hat t$ satisfying
\begin{equation}\label{eq:logit}
 |\hat t-t_\ext|\le C\e\min(t_\ext-l,r-t_\ext).
\end{equation}
This error holds with no lower bound on the interval length,
endpoint values in modulus, or derivative at the root.

\textup{(2)} Use the coefficients and scale
\[
 c_0=H,\quad c_j=g^{(j)}(0)/j!\ (1\le j<n),\quad
 R=\max_{0\le j<n}(\e |c_j|)^{1/(n-j)}.
\]
If $R=0$ the sole real zero of $f$ is zero.
Otherwise all its real zeros satisfy $|t|\le C R$, and on
every bounded $z$ interval
\begin{equation}\label{eq:jet}
 \frac{f(Rz)}{R^n}=P(z)+O(\e),\qquad
 P(z)=\alpha z^n+\sum_{j=0}^{n-1}\e c_j R^{j-n}z^j
 \quad\text{in }C^n .
\end{equation}
A simple real root of $P$ with derivative bounded away from zero
gives a unique nearby contact to accuracy $O(\e R)$ in $t$.
For each real zero $t$ of $f$, $z=t/R$ lies in a band
$|P(z)|\le C\e$. Each such band has length $O(\e^{1/n})$.

\textup{(3)} Put $\zeta=\e^{1/(n-1)}$. Suppose first that
$|H|/\zeta\to\infty$. For even $n$ and $H<0$ there is no local exit.
For odd $n$, or even $n$ and $H>0$, let $t_0$ be the least real
root of $\alpha t_0^n=-\e H$. Then
\begin{equation}\label{eq:contactroot}
 t_\ext=t_0\left(1+\frac{g(t_0)}{nH}
                      +O((t_0/H)^2)\right).
\end{equation}
In the regime $H=O(\zeta)$ all real zeros of $f$ satisfy
$t=O(\zeta)$. Uniformly for bounded $z$,
\[
 \frac{f(\zeta z)}{\e\zeta}
      = \alpha z^n+\mathfrak c(b)z+H/\zeta+O(\zeta),
\]
where $\mathfrak c(b)$ is the transport rate in Lemma~\ref{lem:height}.
For even $n$, $H_*/\zeta=-\max_{\R}(\alpha z^n+\mathfrak c(b)z)+O(\zeta)$.

The exit location is $X(t_\ext)$ and the direction is
$r_\e(X(t_\ext))$. With $\e T'=k(x,\e)>0$ for the physical clock,
add $\e^{-1}\int_u^{X(t_\ext)}k(x,\e)\dd x$ to the time at $u$.
For smooth bounded positive speed and reciprocal speed, errors
in $t$ give errors of the same order in position and of that
order divided by $\e$ in time.
\end{theorem}
\begin{proof}
\step{(1)}
We have $f(-T_0)<0$, $f(T_0)$ of the sign of $\alpha$ and
$f^{(n)}=n!\alpha+O(\e)$. Rolle's theorem, including repeated zeros,
gives the count and the monotone partition. The partition points
can be found recursively by starting with the strictly monotone
$f^{(n-1)}$. For even $n$ the maximum test gives
\eqref{eq:heightthreshold}, with equality giving a tangency.

On one cell define polynomials $p_n=n!\alpha$ and, successively for
$j=n-1,\ldots,1$,
\[
 p_j(t)=f^{(j)}(a_j)+\int_{a_j}^t p_{j+1}(s)\dd s,
 \qquad a_j\in\{l,r\}\ \text{minimizes } |f^{(j)}(a_j)|.
\]
Each $f^{(j)}$, $1\le j<n$, has constant sign and monotone
modulus on the cell. Thus the exact increment from $a_j$ and
the initial value have the same weak sign. Induction gives
$|p_j-f^{(j)}|\le C\e |f^{(j)}|$ with the same $C$ as for
$p_n$. Hence $w=|p_1|$ is a monotone polynomial, positive
in the interior. Determine
$\hat t$ from
\[
 \frac{\int_l^{\hat t}w}{\int_l^r w}
       =\frac{-f(l)}{f(r)-f(l)} .
\]
For the exact root the same equation holds with $|f'|$.
Consequently the values at these points of
$\Phi(t)=\log(\int_l^t w/\int_t^r w)$ differ by $O(\e)$, by the two
relative integral estimates on either side of $t_\ext$.
If $w$ is increasing, $\int_l^t w\le (t-l)w(t)$, and on the
right half $w(r)\le C_n w(t)$. The latter follows by equivalence
of the supremum norms of polynomials of degree at most $n-1$ on
$[0,1]$ and $[0,1/2]$ after rescaling. The decreasing case follows
by reflection. Thus
\[
 \Phi'(t)=w(t)\left(\frac1{\int_l^t w}+\frac1{\int_t^r w}\right)
       \ge c_n\left(\frac1{t-l}+\frac1{r-t}\right).
\]
Integration bounds the change of each logarithmic distance by
$O(\e)$ and proves \eqref{eq:logit}.

\step{(2)}
Taylor's formula gives a remainder $O(\e |t|^n)$ and derivative
bounds through order $n$. If $R=0$, $f=t^n(\alpha+O(\e))$.
For $|t|\ge C R>0$, the sum of the lower powers divided by $|t|^n$
is bounded by $\sum_{j<n}C^{j-n}$, proving localization for $C$
large. Scaling the Taylor formula gives \eqref{eq:jet}. Its
coefficients are bounded, so a uniform derivative lower bound
at a simple zero persists on a fixed small interval. The mean
value theorem gives the claimed error. On $[z,z+d]$ where
$|P|\le C\e$, the $n$th forward difference satisfies
$|\Delta_{d/n}^n P(z)|=n!|\alpha|(d/n)^n\le 2^n C\e$,
giving the length bound.

\step{(3)}
For large $|H|/\zeta$, scale by $s=(\e|H|/|\alpha|)^{1/n}$.
Then $s/|H|=o(1)$, and on bounded intervals the equation divided
by $\e|H|$ is $\sgn(\alpha)z^n+\sgn H+O(s/|H|)=0$ in $C^1$.
All roots are on this scale by (2), since the other powers in
$R$ are $O(\zeta)$. The limiting real roots, when present, are
simple. Inserting $t=t_0(1+O(s/|H|))$ back in the equation and
using $g'=O(1)$ gives \eqref{eq:contactroot}. For $H=O(\zeta)$
use (2) and $g'(0)=\mathfrak c(b)+O(\e)$. In the even case the maximizing
argument in \eqref{eq:heightthreshold} has modulus $O(\zeta)$
by $g(t)=O(|t|)$, so taking maxima gives the last estimate.
The physical formulas follow from \eqref{eq:height} and integration.
\end{proof}

For example, if $d_\e\sim C\e^\beta$ with $C>0$, $\beta\ne0$,
the displacement, when present, has modulus asymptotic to
$(|\beta|\e\mathcal L/|\alpha|)^{1/n}$. For odd $n$, $\beta>0$
delays the exit and $\beta<0$ advances it. For even $n$ only
$\beta<0$ gives a local hit, on the incoming side. A change
$\Delta S$ of the accumulated rate up to $u$ adds $\Delta S/\e$
to $H$ at fixed normalized amplitude. In particular the real
rate integral in \eqref{eq:signedaction} contributes through
$S^*(u)-S(u)$ in \eqref{eq:joinedheight}.

If a continuous approximation satisfies
$\norm{\tilde f-f}_\infty\le E$, the
first point with $\tilde f\ge-E$ and the first with $\tilde f\ge E$
bracket the true contact, with a missing point read as $+\infty$.
A uniform absolute error alone admits displacements of order
$E^{1/n}$, as for $\alpha t^n$ shifted by a constant of size $E$.
At an even contact opposite shifts give different existence tests.
For an example with the prescribed fixed entrance, take the scalar
equation on $[-1,v]$ with $b=0$ and accumulated rate
$S(x)=\alpha x^n(x+1)$ for even $n$ and $\alpha<0$. In the matrix of
\eqref{eq:linear} use $S'(x)\pm \e\ce^{-1/\e}\chi(x)$, with
$\chi\ge0$ smooth of integral one supported in $(-1,-1/2)$.
Starting at $\delta$, the two equations have identical Taylor
coefficients in $\e$ to all orders. Their logarithmic heights are
$\pm\ce^{-1/\e}$, so only the plus sign gives a return near zero.

\section{How nonlinear terms change the threshold for return}\label{sec:feedback}

At a multiple zero the time near the neutral line can diverge.
We determine how the first nonlinear term changes the threshold
for return and, at even contact, the delay for exponentially
close heights.

\subsection{A scalar amplitude and its variation}
Use $X,\alpha,n$ and a linear solution from
Lemma~\ref{lem:height} under \eqref{eq:contactin}.
Fix the sign of $D$ and write $r_0=(\sgn D)r$,
$\ell_0=(\sgn D)\ell$. On a short fixed interval
$[X(-T_1),X(T_1)]\subset(u,v)$ consider the equation
\begin{equation}\label{eq:ncontact}
 \e y'=A(x,\e)y+N(x,y,\e),\qquad
 N=N_{p+1}(x,y,\e)+O(\norm y^{p+2}),\quad p\ge1 .
\end{equation}
Here $p$ is integral, $N$ is smooth and $N_{p+1}$ is a homogeneous
polynomial of degree $p+1$ in $y$. The terms of degrees $2,\ldots,p$
vanish throughout the interval. Assume
\begin{equation}\label{eq:feedbacksign}
 c=\ell_0(b)N_{p+1}(b,r_0(b),0)\ne0 .
\end{equation}
The terminal equation has no additional evolving slow variable.
At $x_-=X(-T_1)$ vary only the height $d>0$ on the ray
\begin{equation}\label{eq:ray}
 M(X(t))=\delta d R_\e(t)\ce^{\alpha t^n/\e},\qquad
 y(x_-)=M(x_-)r_\e(x_-).
\end{equation}
Keep $R_\e,r_\e,\ell_\e$ fixed and suppose there is no earlier
hit. For $d=d_\e$ the input is $Y(x_-)$. Corollary~\ref{cor:actualinput}
treats shooting from $u$. Given any $\omega_\e\ge0$ tending to
zero, the estimates are uniform under
\begin{equation}\label{eq:heights}
 |\e\log d|\le\omega_\e .
\end{equation}
For threshold comparisons we also use the enlarged range with
right side $\omega_\e+2\e\mathcal L$.

Set $\lambda_*=\e M'/M=\lambda+O(\e)$ and write
\[
 m=\ell_\e y,\quad z=y-mr_\e,\qquad
 j=\ell_\e\partial_{\log d} y,\quad
 z_1=\partial_{\log d}y-j r_\e .
\]
By \eqref{eq:unitline} and \eqref{eq:heightrow},
$\e r_\e'=A r_\e-\lambda_* r_\e$ and
$\e\ell_\e'=-\ell_\e A+\lambda_*\ell_\e$. Hence with
$\Pi_\e=\Id-r_\e\ell_\e$,
\begin{equation}\label{eq:nproject}
 \e m'=\lambda_*m+\ell_\e N,\qquad \e z'=A z+\Pi_\e N .
\end{equation}
To locate a hit and vary its height we need $m$ and $j$ to
relative accuracy. Put $c_\e(x)=\ell_\e N_{p+1}(x,r_\e,\e)$.

\begin{lemma}\label{lem:ncone}
Take $T_1$ sufficiently small and then $\delta>0$ sufficiently
small and fixed. For sufficiently small $\e$, from $x_-$ through
the earlier of the first hit and $X(T_1)$,
\begin{align}
 &m,j>0,\qquad z=O(m^{p+1}),\qquad z_1=O(m^p j),\notag\\
 &\e(\log m)'=\lambda_*+(c_\e+O(m))m^p,\notag\\
 &\e(\log j)'=\lambda_*+((p+1)c_\e+O(m))m^p .
 \label{eq:ncone}
\end{align}
For every sufficiently small fixed $T_0\in(0,T_1/2)$ and all
sufficiently small $\e$ there is no hit through $X(-T_0)$. If $c<0$ there is no hit
through $X(T_0)$ either. If $c>0$, every first hit in
$[-T_0,T_0]$ in the $t$ coordinate satisfies
\begin{equation}\label{eq:nhit}
 \partial_t\norm{y(X(t))}\asymp 1/\e,\qquad
 \partial_{\log d}\norm{y(X(t))}\asymp j(X(t)).
\end{equation}
The constants in these positive comparisons may depend on $\delta$.
\end{lemma}
In Section~\ref{app:ncone} one further term of $z$ determines
the sign of the radial derivative at a hit.

\subsection{The threshold and the local scale}
Suppose $c>0$ and choose $T_1$ small enough that $c_\e\ge 3c/4$.
Set $W=(M/m)^p$. Then $W(x_-)=1$ and by \eqref{eq:nproject}
and $\e M'=\lambda_*M$,
\begin{equation}\label{eq:nidentity}
 W'=-\frac p\e M^p C(x),\qquad
 C(x)=\frac{\ell_\e N(x,y,\e)}{m^{p+1}}
       =c+O(|x-b|+\e+m).
\end{equation}
By Lemma~\ref{lem:ncone} we thus have $W'<0$. We integrate
on scale $w$ and truncate the decaying tails at a large multiple
of $l$, where
\begin{equation}\label{eq:nmass}
 \begin{gathered}
 w=\e^{1/n},\qquad l=(\e(\mathcal L+|\log d|))^{1/n},\qquad
 \theta=(n-1)/p,\\
 G=p c\delta^p d^p w/\e,\qquad
 J(s)=\int_{-\infty}^s\ce^{p\alpha z^n}\dd z,\qquad
 E=l+l^\theta(1+\mathbf 1_{\{p=1\}}|\log l|).
 \end{gathered}
\end{equation}
Set $J_\infty=J(+\infty)$, finite exactly for even $n$, and use
$E_0$ for $E$ with $l=(\e\mathcal L)^{1/n}$.
When $G\asymp1$ we have $d\asymp\e^{(n-1)/(np)}$. For even $n$
near $G=1/J_\infty$ we will need the exact height giving a hit
at the observation endpoint.

\begin{theorem}\label{thm:nmass}
Assume \eqref{eq:ncontact}--\eqref{eq:feedbacksign} with $c>0$.
Use the oriented ray \eqref{eq:ray} with no earlier hit.
As in Lemma~\ref{lem:ncone} choose successively $T_1$, $\delta$
and $T_0$ sufficiently small and fixed. The conclusions hold for
all sufficiently small $\e$ under \eqref{eq:heights}.

\textup{(1)} For odd $n$, and for even $n$ with
$G J_\infty\ge1+\kappa$ for any fixed $\kappa>0$, there is a return
through $X(T_0)$. Let $s$ solve $GJ(s)=1$. Uniformly in these ranges,
\begin{equation}\label{eq:nroot}
 t_\ext=w\left(s+O\left(\frac{E}{1+|s|^{n-1}}\right)\right).
\end{equation}
If $G\to\infty$, $s\to-\infty$. If $n$ is odd and $G\to0$,
$s\to+\infty$. In both limits
\begin{equation}\label{eq:nmills}
 \log G+p\alpha s^n-\log(np|\alpha||s|^{n-1})
       = O(|s|^{-n}).
\end{equation}
For even $n$ with $G J_\infty\le1-\kappa$ there is no return
through $X(T_0)$.

\textup{(2)} For even $n$ and every $0\le t\le T_0$ there is a unique
height $d_t$ in $|\e\log d|\le\omega_\e+2\e\mathcal L$ giving first
return at $X(t)$. It is smooth and strictly decreasing in $t$, and
\begin{equation}\label{eq:ntune}
 d_t^p=\frac{\e^{1-1/n}}{p c\delta^p J(t/w)}(1+O(E_0))
\end{equation}
uniformly in $t$. Throughout the enlarged range there is a return
through $X(T_0)$ exactly for $d\ge d_{T_0}$. If $G J_\infty\to1$
and a return occurs through this section, then
$t_\ext/w\to+\infty$.
\end{theorem}
Integrating \eqref{eq:nidentity} gives \eqref{eq:nacc},
$W(X(t))=1-GJ(t/w)+O(E)$ for $|t|\le Bl$ up to a hit, with
$B$ large and fixed. A negative upper bound would contradict
$W>0$, so a hit must then occur earlier. Positivity of both
derivatives in \eqref{eq:nhit} gives uniqueness of the shooting height.

For $d\sim C\e^\beta$, $C>0$, set $\beta_*=(n-1)/(np)$.
If $\beta<\beta_*$, then $G\to\infty$ and the hit is early.
If $\beta>\beta_*$, then $G\to0$, giving delay for odd $n$ and
no local hit for even $n$. At equality the prefactor enters
through $G\to pc\delta^p C^p$. For even $n$ with $GJ_\infty\to1$
one still needs the exact comparison with $d_{T_0}$.
For linear exit the dividing power in
Theorem~\ref{thm:contact} is zero. Thus when $n$ is odd and
$0<\beta<\beta_*$, positive feedback reverses the linear delay.

\subsection{The unstable equilibrium after an even contact}
At even contact the relative error in \eqref{eq:ntune} can
exceed the separation of heights giving two fixed positive delays.
To distinguish them we compute the derivative of the height and
its leading coefficient. We use $m=\ell_\e y$ as graph
coordinate for the variation and the clock. In $\e(\log(jM^p/m^{p+1}))'$ both the linear
rate and the leading $m^p$ term cancel by \eqref{eq:ncone}.
We need the next term.

Fix the orientation. The reduction in the proof of
Lemma~\ref{lem:height} gives expansions of $F,L$ in
\eqref{eq:heightpair} to arbitrary order in every fixed $C^k$
norm in $x$. By \eqref{eq:contactin} the remainder in
\eqref{eq:heightdecomp} stays exponentially small after division
by $D$. Thus $r_\e,\ell_\e$ in \eqref{eq:unitline}--\eqref{eq:heightrow}
also admit expansions and $\lambda_*=\lambda+\e\mathfrak c+O(\e^2)$.
This requires no
differentiability of the input in $\e$.

\begin{lemma}\label{lem:graph}
After decreasing $T_1$ and the upper bound on $\delta$ if needed,
there is a locally invariant graph $y=Y_\e(x,m)$ in
\eqref{eq:ncontact} with $\ell_\e Y_\e=m$, $Y_\e(x,0)=0$.
Define
\begin{equation}\label{eq:graphfield}
 \begin{gathered}
 C_\e(x,m)=m^{-p-1}\ell_\e N(x,Y_\e(x,m),\e),\\
 f_\e=m(\lambda_*+m^p C_\e),\qquad h_\e=m^{p+1}\partial_m C_\e .
 \end{gathered}
\end{equation}
The quotient is extended by continuity. The graph and the three
functions admit expansions of the form $F_\e=F_0+\e F_1+O(\e^2)$
in $C^2$ on a fixed neighborhood, including $m=0$. For $C_\e$
the expansion holds in $C^3$ as well. Here $Y_0=m r_0(x)+O(m^{p+1})$ and $C_0(b,0)=c$.
On the interval of Lemma~\ref{lem:ncone} through the hit,
if any, for some $\xi>0$,
\begin{align}
 y&=Y_\e(x,m)+O(m\,\ce^{-\xi(x-x_-)/\e}),\notag\\
 \partial_{\log d} y&=j\big(\partial_m Y_\e(x,m)
                          +O(\ce^{-\xi(x-x_-)/\e})\big),\notag\\
 \e m'&=f_\e(x,m)+O(m\ce^{-\xi/\e}),\notag\\
 \e\left(\log\frac{j M^p}{m^{p+1}}\right)'&=
                         h_\e(x,m)+O(\ce^{-\xi/\e}).
 \label{eq:graphtrack}
\end{align}
\end{lemma}
Section~\ref{app:graph} constructs a center manifold in extended
phase space.

Assume now that $n$ is even and $c>0$. For $x>b$ close to $b$
the linear rate is negative again. The frozen field
$\mathcal F_x(y)=A(x,0)y+N(x,y,0)$ has a small equilibrium on
the positive side $\ell_0(x)y>0$. Put
\[
 m_*(x)^p C_0(x,m_*(x))=-\lambda(x),\qquad
 y_*(x)=Y_0(x,m_*(x))\qquad (x>b)
\]
with $m_*>0$, and extend both functions by zero for $x\le b$.
Every small frozen equilibrium lies on the graph since its
constant orbit stays near the origin for all negative time
(Step~1 of the proof of Lemma~\ref{lem:graph}).
The positive one is unique by strict increase of $m^p C_0$
for small $m>0$. Its eigenvalue along the graph is
$\Lambda_*(x)=\partial_m f_0(x,m_*(x))>0$ and all other eigenvalues
have negative real part by the gap. The rate $\lambda_*=\e M'/M$
refers to the linear solution. In fact,
\begin{equation}\label{eq:starbranch}
 m_*\sim (|\lambda|/c)^{1/p},\qquad
 \Lambda_*=-p\lambda+h_0(x,m_*)\sim p|\lambda|
                      \qquad(x\downarrow b).
\end{equation}
In particular $m_*\asymp(x-b)^\theta$ and
$m_*'\asymp(x-b)^{\theta-1}$ on the right by differentiation.
Shorten $T_0$ so that $m_*\le\delta/8$.
Write $x_t=X(t)$ and let $m_\delta(x)$ solve
$\norm{Y_0(x,m_\delta)}=\delta$ on the positive side. This is
a $C^2$ function since $\partial_m\norm{Y_0}=1+O(m^p)$.
Define
\[
 I(t)=\int_b^{x_t}\Lambda_*(x)\dd x,\qquad
 \Delta(t)=\frac{d_t-d_{T_0}}{d_{T_0}}\qquad(0\le t\le T_0).
\]
Then $I$ is strictly increasing, with
$I(t)=p|\alpha|t^n+O(t^{n+\theta})$, and $\Delta$ decreases
strictly to zero.

\subsection{The separation of nearly critical heights}
Two fixed positive delays can arise from heights with exponentially
small relative difference. We compute the width of this range of
heights from the rate $\Lambda_*$ on the nonzero branch.

\begin{theorem}\label{thm:late}
Under Theorem~\ref{thm:nmass}\textup{(2)} with $c>0$ and even
$n$, for sufficiently small fixed $T_0$
there is a continuous $B(t)>0$, independent of $\e$, given in
\eqref{eq:latefactor} below, with $B(0)=1/p$. Uniformly on
$[0,T_0]$ we have
\begin{equation}\label{eq:logder}
 -\frac{\dd\log d_t}{\dd t}
 =\frac{B(t)+o(1)}{w J(t/w)}\ce^{-I(t)/\e}.
\end{equation}
Consequently, uniformly for $0\le t<T_0$,
\begin{align}
 \log(1+\Delta(t))&=(1+o(1))\int_t^{T_0}
        \frac{B(s)}{w J(s/w)}\ce^{-I(s)/\e}\dd s,\label{eq:lateinner}\\
 \Delta(t)&\asymp \ce^{-I(t)/\e}
        \min\{(1+t/w)^{1-n},(T_0-t)/w\}.\label{eq:lateouter}
\end{align}
For $d\in[d_{T_0},d_0]$, where $d_0$ gives first hit at $b$,
let $A_\e(t)$ denote the integral in \eqref{eq:lateinner}
without the factor $1+o(1)$. Define $\hat t$ by
$A_\e(\hat t)=\log(d/d_{T_0})$ if $\log(d/d_{T_0})\le A_\e(0)$
and put $\hat t=0$ otherwise. Then for $d>d_{T_0}$,
\[
 |\hat t-t_\ext|=
 o\left(\min\{w(1+t_\ext/w)^{1-n},T_0-t_\ext\}\right).
\]
At $d=d_{T_0}$ we have $\hat t=t_\ext=T_0$.

In particular if $\Delta=d/d_{T_0}-1\to0$ from above and
$-\e\log\Delta\to h_*\in[0,\infty]$, then
\begin{equation}\label{eq:lateexit}
 t_\ext\to I^{-1}(\min\{h_*,I(T_0)\}).
\end{equation}
If $h_*=0$ there is the sharper equivalent
$t_\ext\sim w(\log(1/\Delta)/(p|\alpha|))^{1/n}$.
At $\Delta=0$ the hit is at $X(T_0)$ and for $\Delta<0$ in
the enlarged range there is no hit through this section.
\end{theorem}

In Section~\ref{app:heightder} we integrate the last line of
\eqref{eq:graphtrack} along the solution of height $d_t$.
Since $h_0=O(m^{p+1})$, the quotient
$(h_0(x,m)-h_0(x,m_*))/f_0(x,m)$ in \eqref{eq:gquot}
gives an integrable correction in \eqref{eq:latefactor}.
Restoring $M$ cancels the linear action, leaving $I(t)$ in
\eqref{eq:logder}.

\subsection{Exit state and elapsed time}
At a late exit the time on the nonzero branch contributes to
the leading physical time. Even after including this branch a
diverging correction can remain. We give this correction for a
smooth clock $\e T'=k(x,y,\e)>0$.

\begin{corollary}\label{cor:nclock}
Suppose there is a return through $X(T_0)$ under
Theorem~\ref{thm:nmass}. With $w,l,\theta$ as in \eqref{eq:nmass},
put $q=l+\max(t_\ext,0)$ and $x_e=X(t_\ext)$. Then
\begin{align}
 y(x_e)&=Y_0(x_e,m_\delta(x_e))+O(\e),\notag\\
 \e(T_\ext-T(x_-))&=\int_{x_-}^{x_e}k(x,0,\e)\dd x
                         +O(q^{1+\theta}).\label{eq:ngtime}
\end{align}
Here $\norm{Y_0(x,m_\delta(x))}=\delta$ with $m_\delta(x)>0$,
also to the left of $b$ and for odd $n$. The time error is zero
for $k$ independent of $y$.

For even $n$ and $t=t_\ext\in[0,T_0]$, set
\begin{equation}\label{eq:latetime}
 \begin{aligned}
 T_*={}&\frac1\e\int_{x_-}^{x_t}k(x,0,\e)\dd x\\
       &+\frac1\e\int_b^{x_t}\big(k(x,y_*(x),0)-k(x,0,0)\big)\dd x,
 \qquad k_r(x)=D_y k(x,0,0)r_0(x).
 \end{aligned}
\end{equation}
For $p=1$ we have uniformly
\begin{equation}\label{eq:clocklatep}
 T_\ext-T(x_-)-T_*=
   \theta\frac{k_r(b)}{c}\log(1/w)+O(1).
\end{equation}
Formula~\eqref{eq:clockconstant} below evaluates the left side
to $o(1)$. For $p>1$, along any sequence with $t/w\to\tau\in[0,\infty]$,
\begin{align}
 \frac{\e}{w^{1+\theta}}(T_\ext-T(x_-)-T_*)
 &\longrightarrow k_r(b)
   \int_{-\infty}^\tau
    \left(V_\tau(s)-(n|\alpha|/c)^{1/p}s_+^\theta\right)\dd s,
 \label{eq:clocklatehigher}\\
 V_\tau(s)&=\frac{\ce^{\alpha s^n}}
       {(p c(J(\tau)-J(s)))^{1/p}},\qquad s<\tau .\notag
\end{align}
Here $s_+=\max(s,0)$ and $J(\infty)=J_\infty$.
\end{corollary}

Section~\ref{app:clock} gives the proof. Compare the leading term
$p|\alpha|t^n$ at zero with $I(t)$ for
$x=t$, $b=0$, $n=2$, $p=1$, $\alpha=-1$ and
\begin{equation}\label{eq:numbranch}
 \e u'=-2xu+u^2+0.8uz,\qquad \e z'=-z+u^2 .
\end{equation}
On the positive equilibrium branch $u_*+0.8u_*^2=2x$,
$z_*=u_*^2$. The Jacobian has rows $(u_*,0.8u_*)$ and
$(2u_*,-1)$, so
\[
 \Lambda_*=\tfrac12\big(u_*-1+\sqrt{(1+u_*)^2+6.4u_*^2}\big).
\]
Figure~\ref{fig:threshold}(a) shows $GJ(s)$ for
$GJ_\infty=1.4,1,0.7$, with a circle at the crossing of one.
Panel (b) and the following values are floating-point comparisons
at $t=0.06$, $\delta=1/4$. Here $m_*(t)=u_*(t)>\delta/8$,
outside the sufficient range used in the proof. The data give
no bound on the admissible radius in Lemma~\ref{lem:ncone}.
The plotted orbits start on the positive $u$ axis at $x_-=-0.15$
with $w=\sqrt\e$ equal to $1/40$ (dashes) and $1/160$ (solid).
We compute $d_t$ by collocation with the radius $\delta$ imposed
at $t$. Forward integration can amplify small errors in the decimal
value of $d_t$, so the terminal norm need not agree with $\delta$
to the same precision.

At this $t$, $t^2=0.0036$ and $I(t)\simeq0.003768$. In a separate
calculation at $w=1/1600$, $-\e\log(-\partial_t\log d_t)\simeq0.003765$.
The scaled variation $-wJ(t/w)\exp(I(t)/\e)\,\partial_t\log d_t$
is $0.541409$, compared with $B(t)\simeq0.540895$ from
\eqref{eq:latefactor}. For $k=1+u$ the excess time
$T_\ext-T(x_-)-T_*$ is $6.27116$. Evaluating \eqref{eq:clockconstant}
without its remainder at the collocation value of $d_t$ gives
$6.26955$ (Section~\ref{app:shoot}).

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/delay.pdf}
\caption{$GJ(s)$ and numerical orbits of \eqref{eq:numbranch}
near the nonzero equilibrium branch (circles) before a prescribed hit.}
\label{fig:threshold}
\end{figure}

\subsection{Matching the nonlinear passage to an earlier section}
After a coupled crossing we know the data at $u$. Their linear
continuation sets the height but may differ from the nonlinear
solution everywhere after $u$.

\begin{corollary}\label{cor:actualinput}
Take the regular interval $[u,v]$ of Lemma~\ref{lem:height}
and an actual value $y(u)$ with no earlier return.
Let $Y$ be its \emph{linear} continuation satisfying
\eqref{eq:contactin}. Use the nonlinear equation
\eqref{eq:ncontact} on $[u,v]$, with $N=O(\norm y^2)$ required
away from $b$ and the degree and sign conditions
\eqref{eq:ncontact}--\eqref{eq:feedbacksign} near $b$.
Vary the data at $u$ to $(d/d_\e)y(u)$, with
$d_\e=\norm{Y(b)}/\delta$, under \eqref{eq:heights} and its
enlargement for thresholds. Consider first hits after $u$.

If $c<0$, Lemma~\ref{lem:ncone} and the radial estimate
\eqref{eq:nradial} exclude a hit through $X(T_0)$.
For $c>0$ the tests and estimates of Theorems~\ref{thm:nmass}
and~\ref{thm:late} and Corollary~\ref{cor:nclock} hold under their
respective hypotheses. Define each exact $d_t$ by shooting from
$u$ on this ray. The clock integrals may also start at $u$.

For the actual input take $d=d_\e$ and
$\omega_\e\ge|\e\log d_\e|$, possible by Lemma~\ref{lem:height}.
Under \eqref{eq:incomingheight} the relative $O(\e)$ error in \eqref{eq:joinedheight} may exceed
$|d_\e/d_t-1|$.
\end{corollary}
\begin{proof}
Use the complementary decay rate $g>0$ from Step~1 of the proof
of Lemma~\ref{lem:ncone}.
Choose $u<x_0<b$ in the region of \eqref{eq:ncontact}, close enough to $b$ that
$(p+1)|\lambda_*|<g/2$ on $[x_0,b]$. Then choose $x_-=X(-T_1)$
between $x_0$ and $b$ so that $g(x_--x_0)>(p+1)|S(x_-)|$.
Fix $\delta,T_0$ as in Lemma~\ref{lem:ncone}.

On $[u,x_-]$, $\max S<0$. By \eqref{eq:gapped} and \eqref{eq:contactin}
the linear solution after normalization is subexponential
uniformly in $d$. The nonlinear term at normalized state $Z$ is
$O(\ce^{S/\e}\norm Z^2)$ before division by $\e$, with derivative
$O(\ce^{S/\e}\norm Z)$. By variation of constants, allowing twice
the linear bound excludes a hit. Applying the same bound to
the variation gives, for some $a_1>0$,
\[
 \ce^{-S/\e}\big(\norm{y-(d/d_\e)Y}+
           \norm{\partial_{\log d}y-(d/d_\e)Y}\big)
                      =O(\ce^{-a_1/\e}).
\]
At $x_-$ both $m/M$ and $j/M$ are $1+O(\ce^{-a_2/\e})$,
$a_2>0$, by Lemma~\ref{lem:height}.

On $[x_0,x_-]$ the comparison gives
$\norm y+\norm{\partial_{\log d}y}\le C M$. Thus the sources for
$z,z_1$ in \eqref{eq:nproject} and its variation are $O(M^{p+1})$.
For $x_0\le s\le x\le x_-$ we have
$M(s)^{p+1}/M(x)^{p+1}\le\exp(g(x-s)/(2\e))$ by the bound on
$\lambda_*$. Integration against $C\e^{-1}\exp(-g(x-s)/\e)$
thus gives $O(M(x_-)^{p+1})$ at $x_-$. The initial contribution
$O(M(x_0)\exp(-g(x_--x_0)/\e))$ satisfies the same bound by
the choice of $x_-$.

Now the proof of Lemma~\ref{lem:ncone} applies with these initial
bounds, including \eqref{eq:nradial} for either sign. When $c>0$,
$W(x_-)=1+O(\ce^{-a_2/\e})$ only adds this error to
\eqref{eq:nacc}. Since $W$ decreases, $m\ge M/2$. For $d=d_t$
and $|x-b|\le w$ up to the hit this gives the required
$m\ge c_2 w^\theta$ in \eqref{eq:lowerstar} by \eqref{eq:ntune}.
The initial logarithm of $j M^p/m^{p+1}$ is $o(1)$, adding only
$o(1)$ to $\log j(x_t)$ in \eqref{eq:jmr}. This proves the relative
derivative estimate for the thresholds on the ray at $u$, even
when their differences are exponentially small.
For the clock the added integral of $k(x,y,\e)-k(x,0,\e)$
divided by $\e$ is exponentially small.
\end{proof}

\subsection{A fixed entrance with indistinguishable Taylor series}
We now fix both the entrance and the linear continuation.
Changing only the quadratic coefficient by an exponentially
small amount can change whether the trajectory returns.
The first hits of a single coordinate at $\delta/2$ and $\delta$
bracket the first hit by the norm in the example below.

\begin{proposition}\label{prop:flatcontact}
Fix $0<\delta<1/10$ and sufficiently small $v>0$. For each
$0<\rho<v^2$ there are two smooth systems with two fast coordinates,
coupling in both directions, the same Taylor series in $\e$, the
same semisimple crossing and $S(x)=-x^2$ near $b=0$. From the
same entrance $y(-2)=\delta e_1$ one has no return through $v$ and
the other has
\begin{equation}\label{eq:flathit}
 x_\ext>0,\qquad x_\ext^2=\rho-\tfrac12\e\mathcal L+O(\e).
\end{equation}
\end{proposition}
Section~\ref{app:flatcontact} gives the systems and reduces each
level test to the first point where the Gaussian integral and
boundary term in $P_R$ of \eqref{eq:PR} sum to one.

\section{Scope of the return law}\label{sec:scope}

The bound \eqref{eq:subexpo} controls growth in any fixed dimension.
For a prescribed input even the full Taylor series in $\e$ can
miss a change of first hit through oscillatory transfer, a flat
coupling or nonlinear contact (Propositions~\ref{prop:flatfreq},
\ref{prop:flatloop} and~\ref{prop:flatcontact}, respectively).
The subtraction in Theorem~\ref{thm:return}\textup{(2)} may
require exponential precision.

A crossing approaching either endpoint can remove a fixed regular
interval needed in \eqref{eq:endfilter}. Several leading directions
at exit require their joint motion through the final layer.
Lemma~\ref{lem:freqtest} treats the norm for two linear oscillators.
The contour calculation in Theorem~\ref{thm:frequency} and
the separated turns in Corollary~\ref{cor:windows} leave open a
general classification of losses and nonreturn for interacting
complex blocks. For moving defective groups Theorem~\ref{thm:weights}
uses $k\ge3$ and $\e/\alpha^2$ tending to zero at least as fast
as a power of $\e$. Theorem~\ref{thm:critical} includes $k=2$
at the square-root scale for fixed data.

Additional straightened slow coordinates in
Theorem~\ref{thm:return} move by $O(\e)$ during the short end
passages. At late even contact the trajectory can follow a
nonzero equilibrium over a slow interval of fixed length.
The integral of $G(x,w,y,\e)$ in \eqref{eq:straight} over
this interval need not tend to zero. The thresholds and clocks
of Section~\ref{sec:feedback} assume a prescribed terminal
equation without such evolving coordinates.
\appendix
\section{Two defective planar passages}\label{app:pair}
We compare \eqref{eq:angleswitch} from \cite[Theorem~1]{KKPS}
with the first hits for \eqref{eq:axis}.

\begin{proof}[Proof of Proposition~\ref{prop:axis}]
We check applicability, solve both linear equations and
bound the cubic perturbation.

\step{Step 1. Assumptions and candidate roots}
We use items 1--6 as stated in Section~\ref{sec:axis}.
The axis is invariant for every $\e>0$ (item~1). Equilibria
satisfy $y_1(\det A+\chi y_1^2)=0$, hence $y=0$ since $\det A>0$
off zero and $\chi(0)>0$. For items~2--4 and~6, $\mu_1=x$ and
$\mu_2=2x$ or $q(x)$. The ordered rates increase strictly,
meeting and vanishing only at $0$ with the single eigenline
$\R e_1$. At $x_0=-1<x_*$ the radial derivative is negative.
The projections of $e_2$ onto the incoming line along the other
eigenline are $(1,-1)\T$ and $(4/5,0)\T$, respectively.

For $A_R$ both individual balances occur at $1>0$, verifying
item~5. With the angular convention
\eqref{eq:angleKK},
\[
 \Phi=-\sin^2\vartheta-2x^2\cos^2\vartheta+
                       3x\cos\vartheta\sin\vartheta.
\]
Thus $(\alpha,\beta,\gamma,\rho)=(-1,3/2,-2,0)$ and
$\lambda_{\rm ang}=3$. The printed plus sign would give
$3/\sqrt{17}$. Either value selects the immediate switch.
With $s=x_*=0$, \eqref{eq:angleswitch} reads $-1/2+x_1^2=0$.

For $A_I$ the branch $S_0$ is $\vartheta=0$, invariant in the
angular equation of the linearization for every $\e>0$.
Here $\beta=1/2$, $\gamma=\rho=0$ and $\lambda_{\rm ang}=1$
for either sign. Write $F_i(x)=\int_{-1}^x\mu_i$, so
$F_1=(x^2-1)/2$ and $F_2=x^2-1-(x^3+1)/12$.
We have $F_2(1)<0$, $F_2(2)>F_1(2)>0$, and $F_2,F_2-F_1$
increase on $(0,2]$. This verifies item~5. Since
$\Phi_\vartheta(x,0,0)=q(x)-x$, the switch requires
$F_2(\tilde x)=F_1(\tilde x)$. Thus \eqref{eq:angleswitch}
with $s=\tilde x$ reduces to $F_2(x_1)=0$.
Its positive root satisfies $1<x_1<\tilde x<2$.

\step{Step 2. Linear returns}
With $\chi=0$, the solution for $A_I$ has
\[
 y_2/\delta=\ce^{F_2/\e},\qquad
 y_1/\delta=\ce^{F_1/\e}
            \frac1\e\int_{-1}^x\ce^{(F_2-F_1)(s)/\e}\dd s .
\]
For $x$ near $1$, $F_2-F_1<0$ on $(-1,x]$ with derivative
$-5/4$ at $-1$. Integrating by parts near $-1$ leaves an
exponentially small contribution off this neighborhood and gives
$y_1/(\delta\ce^{F_1/\e})=4/5+O(\e)$ uniformly. Thus $y_2$ is
exponentially small, the direction tends to $e_1$ and radial
growth is positive. The symmetric part is negative definite
near entry and the formulas give exponential decay on compact
subintervals of $(-1,1)$, proving \eqref{eq:axisreturns} for $A_I$.

For $A_R$ the frozen entrance orbit divided by $\delta$ is $(r-r^2,-r+2r^2)\T$, $r=\ce^{-T}$, in fast time $T$.
The deficit of its squared norm from one is
$(1-r)(5r^3-r^2+r+1)>0$ for $0<r<1$, with strict initial decrease.

Set $P(x)=\exp((x^2-1)/(2\e))$ and
$y=\delta P(U,xU+V)\T$. Then $\e U'=V$,
$\e V'=xV-\e U$ and $(U,V)(-1)=(0,1)$.
Since $(U-xV/\e)'=(x/\e)(U-xV/\e)$, we obtain
\[
 V=1-\e^{-1}\int_{-1}^x P(t)\dd t,\qquad U=(P+xV)/\e .
\]
Uniformly near $x=1$, two integrations by parts near each
endpoint, with an exponentially small integral on a fixed
middle interval, give
\[
 V=-\e+O(\e^2)-\frac{P}{x}(1+\e/x^2+O(\e^2)),\qquad
 U=-x+O(\e)-\frac{P}{x^2}(1+O(\e)).
\]
At $x=1+\e\xi$ with bounded $\xi$, $t=\ce^\xi$, we obtain
\[
 y/\delta=-(t+t^2,t+2t^2)\T+O(\e).
\]
The differentiated error in $\xi$ is $O(\e)$ by the equation
and the limiting norm increases from zero to infinity with
positive derivative. For sufficiently negative $\xi$ near $x=1$,
$\norm y/\delta\le C P<1$. On compact subintervals of $(-1,1)$
the formulas give exponential decay and at entry the frozen
contraction permits Lemma~\ref{lem:entrycut}. This proves
\eqref{eq:axisreturns} for the linear equations.

\step{Step 3. Effect of the cubic term}
For both matrices $S(x)=\int_{-1}^x\lambda$ satisfies
$S\le-7/16$ on the support of $\chi$ and $S(1)\le1/2$.
For $Y=\ce^{-S/\e}y$ the extra term in $\e Y'$ is
$-\chi\ce^{2S/\e}Y_1^3e_2$. By \eqref{eq:subexpo} the normalized
linear solution is at most $\ce^{\eta/\e}$ for any fixed small
$\eta>0$ and sufficiently small $\e$. On twice this bound
Duhamel's formula gives a difference at most
$C\e^{-1}\exp((-7/8+4\eta)/\e)$, closing the estimate by continuity.
Thus for small enough $\eta$ the error in $y$ is exponentially
small through a fixed neighborhood of $1$, also in the fast
derivative.
The solutions agree before the support. Both linear hits are transverse
with positive radial speed bounded below at fixed $\delta$, so the
expansions persist.
\end{proof}
\section{Estimates for ordered integrals}\label{app:ordered}
We prove the bounds on excursions in Section~\ref{sec:merging}
and evaluate the signed correction in the three-mode example.

\subsection{Excursions with a given gap}\label{app:excursions}
Each excursion away from the leader costs its integrated loss,
irrespective of switches among the remaining modes.

\begin{proof}[Proof of Proposition~\ref{prop:width}]
We bound all excursions and count disjoint ones in dimension two.

\step{Step 1. Bounds on one interval}
For $l=t-s$, splitting into lengths just above $w_J$ and a
remainder and passing to the limit gives $A(s,t)/\e\ge l/w_J-1$.
Thus $b_J\le\ce|J|w_J$, while integration over the triangle in
a maximizing interval gives $b_J\ge w_J^2/(2\ce)$. Also
\[
 \int_{s<t,\ s,t\in J}\ce^{-A(s,t)/(2\e)}\dd s\dd t\le4 b_J .
\]
Indeed at least one of $[s,(s+t)/2]$, $[(s+t)/2,t]$ has
integral at most $A(s,t)/2$. Sum the two upper bounds and
change variables on each triangle with Jacobian factor two.

In \eqref{eq:ordered}, consider a maximal stretch of length $l$
away from $j$ on $J$. For $m$ internal changes half the loss
absorbs the volume $l^m/m!$ at cost $C^{m+1}w^m$, since
$(l/(2w))^m/m!\le\exp(l/(2w))$. Changes to or from $j$ give
variable endpoints. The remaining half of the loss costs $Cw$
for one such endpoint, $4B_*$ for two, and at most one for none.
Drop the ordering between stretches in this upper bound.

Splitting paths at partition points, pair single factors by
$w^2\le2\ce B_*$. At most $C^{n+1}$ choices of indices and
assignments to pieces occur. This proves the bound for $M_n$
with norms inside.
Since $a_{n+1}/a_n\le C$ and $a_{n+2}/a_n=B_*$, summing by pairs
for small $w$ gives the remainder estimate with an enlarged constant.

\step{Step 2. Lower bounds for the same gap}
Take scalar blocks with rates $0,-g$, both couplings one and
zero diagonal correction. All terms are nonnegative. Write
$b=B_*$ on this single interval. For fixed $n$, if $b\le C_n w^2$,
restrict all changes to an interval of length $w$ with integrated
gap at most $\e$, taking it as the observation interval. The
simplex gives at least $w^n/(\ce n!)$ in one entry.

Suppose $b>C_n w^2$ with $C_n$ sufficiently large. Give pairs
$(s,t)$ the measure $\exp(-A(s,t)/\e)\dd s\dd t$ for $s<t$.
The mass of intervals containing any fixed point is at most
$\ce^2w^2$ by integrating on both sides of the point.
For $n=2p$, choose $p$ intervals independently with this measure.
The mass of tuples with an overlap is at most
$p(p-1)\ce^2w^2 b^{p-1}$, since a left endpoint must belong to
another interval. Thus the integral for $p$ disjoint excursions
into the second block in increasing order is at least $b^p/(2p!)$.

For $n=2p+1$, pairs meeting the maximizing interval of length
$w$ have mass at most $(2\ce^2+1)w^2$, by testing both endpoints
and its interior. One side therefore has mass at least $b/4$,
enough to apply the same argument for $p$ excursions. If that
side is the right, start in block two at the left end of the short
interval and jump to block one within it, gaining at least $w/\ce$.
For the left side finish with the reversed jump in the interval,
stopping at its right end. Positivity gives the lower bound
for the remainder from its first term.
\end{proof}

\subsection{Finite order and sharpness}\label{app:finiteorder}
Sublevel sets control both excursion lengths and starting times.

\begin{proof}[Proof of Theorem~\ref{thm:ordered}]
A single block has no jumps. Otherwise we bound \eqref{eq:gapwidth}
and exhibit paths attaining the resulting orders.

\step{Step 1. Sublevel estimates}
Each gap $f=\lambda_i-\lambda_j$ has a bounded number of zeros and
\[
 |\{x\in I: |f(x)|\le z\}|\le C z^{1/r}\qquad(z>0),
\]
where bars on a set denote length. Indeed partition $I$ into
intervals short enough that on each one some $|f^{(k)}|\ge c/2$
throughout, by the uniform derivative bounds. For $k>0$ use Rolle's
theorem, and if the sublevel set has length $m>0$ take $k+1$ of its
points separated by at least $m/(2k+2)$. Such a choice is possible
by deleting an interval of radius $m/(2k+2)$ after each selection.
The divided difference has modulus at least $c/(2k!)$ and at most
$C z m^{-k}$. The case $k=0$ is immediate.

We can therefore partition $[a_0,a_1]$ into a bounded number of
intervals on each of which a fixed $j$ attains $\lambda$.
On such an interval with at least two blocks put
$g=\min_{i\ne j}(\lambda-\lambda_i)$. The same sublevel bound holds
for $g$. On every contained $[s,s+l]$ we have
\begin{equation}\label{eq:run}
 \int_s^{s+l}g\ge c_1 l^{r+1},\qquad
 \int\exp\left(-\frac1{2\e}\int_s^{s+l}g\right)\dd s
       \le C\min\{1,(\e/l)^{1/r}\},\quad l>0 .
\end{equation}
In the second integral $s$ ranges over admissible starts. For the
first bound, $g\ge c_2l^r$ on at least half the interval for small
fixed $c_2$. For the second, Jensen's inequality bounds the integrand
by the average of $\exp(-lg/(2\e))$ over $[s,s+l]$. Integrating
first in $s$ and then using the sublevel bound gives \eqref{eq:run}.

It follows that $w=O(H)$ and, using one half of the loss for
the length and one half for the start,
\[
 B_*\le C\int_0^\infty \ce^{-c_3(l/H)^{r+1}}\min\{1,(\e/l)^{1/r}\}\dd l
 \le C H^2 L_r .
\]
Indeed for $r>1$ the power of $l$ is integrable at zero and
$\e^{1/r}H^{1-1/r}=H^2$. For $r=1$ split at $\e$ and $H$.
Proposition~\ref{prop:width} gives the first estimate in
\eqref{eq:orderederror}. For small $\e$, $C H L_r<1/2$,
which gives the stated remainder by summation.

\step{Step 2. Sharpness on a fixed interval}
Take rates $0,-(-x)^r$ on $[-1,0]$, scalar blocks, zero diagonal
corrections and both off-diagonal entries of $B$ equal to one.
Start in the first block. All terms are nonnegative. For $r>1$
restrict all jumps to $[-H,0]$. The deficit divided by $\e$ is at
most one and the volume is $H^n/n!$. For $r=1$ choose
$\lfloor n/2\rfloor$ disjoint closed intervals $[a_j,b_j]$ of
positive length in $(0,1)$ in increasing order. For excursion $j$
into the second block take the first jump at $s<0$ with
$H^{b_j}\le |s|\le H^{a_j}$ and the next in
$[s,s+\e/|s|]$. The intervals of possible excursions are disjoint
for small $\e$ since $\e/|s|^2=o(1)$. Each costs at most one
in the exponent and has volume
$\e(b_j-a_j)\mathcal L/2$. For odd $n$ allow the last jump in
$[-H,0]$. This gives the claimed lower bounds, also for the
remainder by positivity of its first term.
\end{proof}

\subsection{The transfer zero for three modes}\label{app:three}
The first two Gaussian integrals alone do not locate the zero
to the precision of \eqref{eq:triplezero}.

\begin{proof}[Proof of Proposition~\ref{prop:triple}]
We evaluate up to three jumps and bound the derivative of the tail.

\step{Step 1. Up to two jumps}
For $|d|\le1/4$ the loss in \eqref{eq:ordered} at a single jump
at $s$ is $s^2+d_+^2$. At two jumps the only path is $1,2,3$
and the loss is
\[
 \tfrac12(s_1+d)^2+\tfrac12(s_2-d)^2-d_-^2.
\]
These follow by integrating the piecewise affine gaps. Extending
the Gaussian integrals to the real line with $s_1<s_2$ costs
$O(\ce^{-c/\e})$ since at either cutoff the distance to the centers
is at least $3/4$ and $d_-^2\le1/16$. The probability that two
independent normals of variance $\e$ and means $-d,d$ occur in
this order is $\mathcal N(\sqrt2\,d/h)$. Theorem~\ref{thm:ordered}
with $r=1$, $N=2$ gives the remainder. For the rest of the
proof take $d>0$ and bounded $q$. Integration by parts gives
$1-\mathcal N(\sqrt2 z)=\ce^{-z^2}(1+O(z^{-2}))/(2\sqrt\pi z)$,
where $\ce^{-z^2}=h\ce^{-q}$. This accounts for the last term of
$G(q)$.

\step{Step 2. Three jumps}
The path $1,3,1,3$ contributes $O(h^3\mathcal L\ce^{-z^2})$
by Theorem~\ref{thm:ordered} for the two extreme branches, since
the bypass costs $d^2$. For $1,2,1,3$ put
$X=s_1/h+z$, $Y=s_2/h+z$, $Z=s_3/h-z$, $W=2z+Z$.
After removing the three entries of $B$ and the volume factor
$h^3$ the integrand and ordering are
\[
 \exp\big(-(X^2+Z^2+W^2-Y^2)/2\big),\qquad X<Y<W .
\]
The part with $Y<0$ is $O(\mathcal L\ce^{-z^2})$. Indeed
$\int_{-\infty}^Y\ce^{-X^2/2}\dd X\le C\ce^{-Y^2/2}/(1+|Y|)$,
the $Y$ range has length $O(1/h)$ and
$(Z^2+W^2)/2=(Z+z)^2+z^2$.
For $Y>0$ replace the $X$ integral by $\sqrt{2\pi}$ with the
same error, using the other Gaussian tail and the exponentially
small error at the lower cut. The remaining inner integral for
$W>0$ is
\[
 I(W)=\int_0^W \ce^{(Y^2-W^2)/2}\dd Y
       =W^{-1}+O(W^{-3})\quad(W\to\infty).
\]
It is bounded, and the estimate follows by splitting at $W/2$
and integrating by parts on the upper half. The part $|Z|>z$
is exponentially small in $z^2$ by boundedness. On $|Z|\le z$
the integral of $I(2z+Z)$ against $\exp(-Z^2/2)$ is
$\sqrt{2\pi}/(2z)+O(z^{-3})$ by Taylor expansion and oddness.
Thus the scaled integral is $\pi/z+O(z^{-3})$. Reflecting the
ordered variables and exchanging indices $1,3$ gives the same
estimate for $1,3,2,3$, since both cuts remain a fixed distance
from zero. The remaining terms cost $O(h^4\mathcal L^2)$ by
\eqref{eq:orderederror}. This proves \eqref{eq:triplefine}.

\step{Step 3. The zero}
For a path in block $i(x)$ at $x$, the derivative of its
unscaled loss with respect to $d$ is
$2d-\int_a^v\mathbf 1_{\{i(x)=2\}}\dd x$. Since $d'(q)=\e/(2d)$,
the derivative of the exponent with respect to $q$ has modulus
at most $C/(hz)$. The integrals of absolute values from three
jumps onwards are bounded in Step~2 by
$C(h^3/z+h^4\mathcal L^2)$. The corresponding derivative series
converges uniformly by \eqref{eq:orderederror} at fixed $\e$,
and its sum is bounded by
$C(h^2/z^2+h^3\mathcal L^2/z)=o(h^2)$.
Differentiation of the first two integrals, with
exponentially small errors at the cuts, gives
$\partial_q(D/\e)=-\sqrt\pi B_{31}\ce^{-q}+o(1)$.
Hence the sign change is unique, and Taylor expansion of
\eqref{eq:triplefine} at $q_0$ proves \eqref{eq:triplezero}.
\end{proof}
\section{Algebraic orders at a fixed semisimple crossing}\label{sec:semi}

At a fixed semisimple meeting with simple extreme slopes the
absolute bounds of Theorem~\ref{thm:ordered} may miss the first
nonzero power. We compute it by pairing two solutions at the
meeting. Intermediate slopes may have Jordan blocks.

\subsection{Two one-sided equations}\label{app:halves}
On a short fixed interval $[u,v]$ about $c$ suppose a group of
$k\ge2$ modes is separated in real part from the lower spectrum.
Let $A_0(c)$ restrict to $\lambda(c)\Id$ on this group.
Suppose the compression of $A_0'(c)$ to the group has simple
real eigenvalues $d_p<d_q$ and all other real parts strictly
between them. The compression represents the derivative in any
smooth frame of the group since frame derivatives cancel at a
scalar matrix.

Write $t=x-c$ and divide the restriction of
$A_0(c+t)-\lambda(c)\Id$ by $t$ to obtain a smooth $D(t)$.
Using \eqref{eq:frame} for the two extreme spectral projections
of $D(t)$, choose $R,L$ in this frame before reduction.
The resulting matrix is
\begin{equation}\label{eq:Sform}
 \lambda(c)\Id+tD(t)+\e B(t,\e),\qquad
 D(t)=\diag\big(d_p(t),D_*(t),d_q(t)\big).
\end{equation}
The middle block may be absent. The first and last basis vectors
are denoted by $e_p,e_q$, and $d_i(0)=d_i$ for $i=p,q$. We use the formal coefficients of $B$ fixed by \eqref{eq:sylvester},
truncating only above the orders used in each calculation and
estimating the discarded terms separately.

For a matrix $B$ and an index $i$, a bar denotes deletion of that index.
For $w\in\R^{k-1}$ write $\iota_i w$ for its extension with zero
$i$th component, and set
\begin{equation}\label{eq:riccati}
 f_i(B,w)= B_{\bar i i}+ B_{\bar i\bar i}w
                 - w(B_{ii}+B_{i\bar i}w).
\end{equation}
The last term results from division by the $i$th component.
For $s\geq0$ define
\begin{align}
 G_-(s)&= D_{\bar p\bar p}(-s)-d_p(-s)\Id,
 & F_-(s,\e,w)&= f_p(B(-s,\e),w),\notag\\
 G_+(s)&= d_q(s)\Id-D_{\bar q\bar q}(s)\T,
 & F_+(s,\e,w)&= f_q(B(s,\e)\T,w).\label{eq:halves}
\end{align}
Both $G_\pm(0)$ have spectrum in the open right half-plane.

For the matrix $A_{\rm group}$ in \eqref{eq:Sform} propagate
$e_p$ from $u$ to $c$ and solve $\e Y'=-A_{\rm group}\T Y$
from $e_q$ at $v$ backwards to $c$. Divide by components $p,q$,
respectively. With $z=|t|/h$ both remaining vectors satisfy
\begin{equation}\label{eq:rZ}
 w_z=zG(hz)w-h F(hz,h^2,w),\qquad w(d/h)=0 ,
\end{equation}
using \eqref{eq:halves} with $d=c-u$ for $w_-$ and $d=v-c$
for $w_+$. Their expansions at zero are independent of $d$.

\begin{construction}\label{con:pair}
For either side put $W_{<j}(z)=\sum_{i=1}^{j-1}h^i W_i(z)$. In increasing
order $j\geq1$ let
\begin{align}
 H_j(z)&=[h^j]\left(h F(hz,h^2,W_{<j})
       -z\big(G(hz)-G(0)\big)W_{<j}\right),\notag\\
 W_j(z)&=\int_z^\infty
    \exp\!\left(-\tfrac12(s^2-z^2)G(0)\right)H_j(s)\dd s.
 \label{eq:recS}
\end{align}
Here $[h^j]$ takes a Taylor coefficient, including the factorial
denominator. The two sequences give the scalar series
\begin{equation}\label{eq:pair}
 \sum_{j\ge1}C_j h^j =
 \left(e_q+\iota_q\sum_{j\ge1}h^j W_{+,j}(0)\right)\T
 \left(e_p+\iota_p\sum_{j\ge1}h^j W_{-,j}(0)\right).
\end{equation}
\end{construction}

The first coefficient has the simple form
\begin{equation}\label{eq:C1}
 C_1=B_{qp}(0,0)\sqrt{\frac{2\pi}{d_q-d_p}} .
\end{equation}
Indeed the $q$th component on the left and the $p$th on the right
each contribute the integral of the same half Gaussian. In particular
$B_{qp}(0,0)$ includes $-(LR')_{qp}$ by \eqref{eq:frame}.

\subsection{Uniformity of the pairing}
Cancellations in \eqref{eq:pair} require estimates at $z=0$
to arbitrary finite order.

\begin{lemma}\label{lem:half}
For every sufficiently short fixed half-interval and all small $\e$,
\eqref{eq:rZ} has a solution on $[0,d/h]$ with
$\norm{w(z)}\leq Ch/(1+z)$. For each fixed $J\geq1$,
\[
 w(0)=\sum_{j=1}^J h^j W_j(0)+O(h^{J+1}).
\]
\end{lemma}
\begin{proof}
For $Q=Q_{-G(0)}$ in \eqref{eq:metric} we have
$G(hz)\T Q+QG(hz)\ge\Id/2$ for small $d$.
Hence the backward propagator of $w_z=zG(hz)w$ for $z\le s$
has norm at most $C\ce^{-\omega(s^2-z^2)}$, $\omega>0$.
Its integral in $s$ is at most $C/(1+z)$. Since $F$ is bounded
on the unit ball, variation of constants gives the stated bound
and continuation to zero. The omitted component satisfies a
scalar homogeneous equation with nonzero initial value, justifying
division.

By \eqref{eq:recS} all $W_j$ grow at most polynomially. Thus
$W_{<J+1}=o(1)$ uniformly up to $Z=\log(1/h)$. Differentiating
\eqref{eq:recS} and using Taylor's formula bounds its residual
in \eqref{eq:rZ} by $C_J h^{J+1}(1+z)^{N_J}$ for some $N_J$.
The error equation has matrix $zG(hz)+O(h)$, adding a factor
$\exp(Ch(s-z))$ to the propagator bound. At zero the data
at $Z$ contribute $O(\exp(-\omega Z^2+ChZ))$ and the integrated
residual $O(h^{J+1})$.
\end{proof}

We can now recover the amplitude in the original coordinates.
For a first nonzero $C_m$ define
\begin{align}
 T_c(v,u)&=C_m \exp\left(\int_u^c B_{pp}(x-c,0)\dd x
           +\int_c^v B_{qq}(x-c,0)\dd x\right)\notag\\
          &\hspace{18mm}{}\cdot R(v)e_q e_p\T L(u).
 \label{eq:Smap}
\end{align}
For the logarithmic correction abbreviate $b_{ij}=B_{ij}(0,0)$,
also using block indices, and set
\begin{equation}\label{eq:Slog}
 \gamma_c=\tfrac12\left(
 b_{p\bar p}G_-(0)^{-1} b_{\bar p p}
 +b_{q\bar q}G_+(0)^{-\mathsf T} b_{\bar q q}\right).
\end{equation}

\begin{proposition}\label{prop:S}
Under the hypotheses of Section~\ref{app:halves}, the bound
\eqref{eq:poly} holds with $M=0$ and $\lambda_\e^*=\lambda$.
If $C_m$ is the first nonzero coefficient in \eqref{eq:pair},
then with $\kappa_c=C_{m+1}/C_m$,
\begin{equation}\label{eq:product}
 V_\e(v,u)=h^m
 \left((1+h\kappa_c+\e\mathcal L\gamma_c)T_c(v,u)+O(\e)\right).
\end{equation}
If all $C_j$ vanish, $V_\e(v,u)=O(\e^N)$ for every $N$.
The estimates are uniform for the two sections in compact regular
subintervals on the indicated sides.
\end{proposition}
\begin{proof}
We first factor the maps on the two half-intervals, then evaluate
the logarithmic contributions and the pairing.

\step{Step 1. The two factors}
In the group \eqref{eq:Sform} we remove the exponential in
\eqref{eq:phase}. On the left write the normalized solution as
$(a,wa+\xi)$, displaying component $p$ first. Here $w$ is the solution
of \eqref{eq:rZ} in the original variable. Direct subtraction gives
\begin{align*}
 a'&=(B_{pp}+B_{p\bar p}w)a+B_{p\bar p}\xi,\\
 \xi'&=\big(-|t|G_-(-t)/\e+B_{\bar p\bar p}
                        -wB_{p\bar p}\big)\xi.
\end{align*}
The propagator for $\xi$ between $t_0\le t\le0$ is bounded by
$C\exp(-\omega(t_0^2-t^2)/\e)$, by the metric used in
Lemma~\ref{lem:half}. Its integral from a fixed $t_0<0$ to zero is
$O(\e)$, since $t_0^2-t^2\ge |t_0|(t-t_0)$.
Thus the normalized map to $c$ equals, for some $\omega_0>0$,
\[
 (e_p+\iota_p w_-(0))
 \exp\left(\int_u^c (B_{pp}+B_{p\bar p}w)\dd x\right)
 \big(e_p\T+O(\e)\big)+O(\ce^{-\omega_0/\e}).
\]
For the adjoint in decreasing $t$ the same calculation applies with
$B\T,q$ in place of $B,p$. Transposing gives the map from $c$ to $v$,
\[
 \big(e_q+O(\e)\big)
 \exp\left(\int_c^v(B_{qq}+w_+\T B_{\bar q q})\dd x\right)
 (e_q+\iota_q w_+(0))\T+O(\ce^{-\omega_0/\e}),
\]
where $w_+$ in the integral is evaluated at $(x-c)/h$.
The two triangular systems also give uniform bounds on all
subintervals of each half.

\step{Step 2. The logarithmic terms and the pairing}
Consider the contribution of $w$ to the left exponent. For
$0\le z\le1$ it is $O(h^2)$ by Lemma~\ref{lem:half}. For
$1\le z\le d/h$ set $D_1(z)=B_{p\bar p}(-hz,h^2)G_-(hz)^{-1}$.
By \eqref{eq:rZ} the remaining contribution is
\[
 h\int_1^{d/h}\frac{D_1(z)}{z}\big(w_z+h F_-(hz,h^2,w)\big)\dd z
 =\tfrac12\e\mathcal L\,b_{p\bar p}G_-(0)^{-1}b_{\bar p p}+O(\e).
\]
Indeed integration by parts in the $w_z$ term gives $O(h^2)$,
since $D_1'=O(h)$ and $w=O(h/z)$. In the second term we may
replace $D_1 F_-$ by $b_{p\bar p}G_-(0)^{-1}b_{\bar p p}$ with
pointwise error $O(hz)$. Applying the same argument to the adjoint
on the right gives
\[
 \int_c^v w_+\T B_{\bar q q}\dd x
  =\tfrac12\e\mathcal L\, b_{q\bar q}G_+(0)^{-\mathsf T}
 b_{\bar q q}+O(\e).
\]

The two factors at $c$ pair exactly as in \eqref{eq:pair}, up to
any chosen Taylor remainder by Lemma~\ref{lem:half}. In particular
the errors in the endpoint row and column multiply the pairing.
Taking $J=m+1$ and expanding the two scalar exponentials proves
\eqref{eq:product} with $\kappa_c=C_{m+1}/C_m$ and $\gamma_c$
as in \eqref{eq:Slog}.
If all $C_j$ vanish we may take $J$ arbitrarily large.
The lower block decays exponentially over fixed distances
by \eqref{eq:metric}, applied after subtracting $\lambda$.
Thus both normalized blocks have $M=0$ in \eqref{eq:poly}.
By \eqref{eq:duhamel}, reduction through order $m+2$ suffices
for \eqref{eq:product}, and arbitrary orders are available for
flat pairings. Restoring $R(v)+O(\e)$ and $L(u)+O(\e)$ from
\eqref{eq:frame}--\eqref{eq:sylvester} gives \eqref{eq:product}
with $T_c$ as in \eqref{eq:Smap}.
\end{proof}

\subsection{Transfer through an intermediate direction}\label{sec:relay}
The second coefficient measures transfer through intermediate
directions, whether or not the first coefficient vanishes. We denote
the middle indices in \eqref{eq:Sform} by $*$. For a real matrix $H$
with spectrum in the open right half-plane we use
\[
 H^{-1/2}=(2\pi)^{-1/2}\int_{\R}\exp(-s^2H/2)\dd s .
\]
This is the inverse of the principal square root, as can be seen by
differentiating the scalar Gaussian integral on each Jordan block.

\begin{corollary}\label{cor:two}
For $H=D_*(0)-d_p\Id$ and $J=d_q\Id-D_*(0)$,
\begin{equation}\label{eq:Cmiddle}
 C_2=\pi b_{q*} H^{-1/2}J^{-1/2} b_{*p},
\end{equation}
interpreted as zero for an empty middle block.
For diagonal $D(0)$ with real entries $d_j=D(0)_{jj}$ this reads
\begin{equation}\label{eq:C2}
 C_2=\pi\sum_{j\ne p,q}
 \frac{b_{qj}b_{jp}}{\sqrt{(d_j-d_p)(d_q-d_j)}} .
\end{equation}
\end{corollary}
\begin{proof}
The first-order $q$ component on the left and $p$ component on the
right coincide, say with value $W(z)$. Writing
$\Delta(t)=d_q(t)-d_p(t)$, their second-order forcings in
\eqref{eq:recS} contain, respectively, the expression
\[
 -z\partial_t B_{qp}(0,0)
       +\big(b_{qq}-b_{pp}+z^2\Delta'(0)\big)W(z)
\]
and its negative. The kernels for these two components agree.
After cancellation only the intermediate directions remain.
The two second-order terms and the product of the first-order terms in
\eqref{eq:pair} give the integral of
$b_{q*}\exp(-(s^2H+t^2J)/2)b_{*p}$ over $s<t$.
Indeed on $s<t<0$ the two kernels are $\exp(-t^2(H+J)/2)$
and $\exp(-(s^2-t^2)H/2)$. On $0<s<t$ they are
$\exp(-s^2(H+J)/2)$ and $\exp(-(t^2-s^2)J/2)$ after transposing
the adjoint factors. On $s<0<t$ the integrals separate.
Since $H$ and $J$ commute and central reflection bisects the full
integral, we obtain \eqref{eq:Cmiddle}.
\end{proof}

\subsection{The first possible order from coupling paths}\label{sec:paths}
If all slopes are distinct and real, take the frame in
\eqref{eq:Sform} diagonal in $D(t)$, and number the slopes
$d_1<\cdots<d_k$, so $p=1$ and $q=k$.
For $i\ne j$ draw an edge $j\to i$ if
$hB_{ij}(h z,h^2)$ has a nonzero Taylor series in $h$ with polynomial
coefficients in $z$. Its first term defines the weight $w_{ij}$
and polynomial $P_{ij}$ by
\[
 h B_{ij}(h z,h^2)=h^{w_{ij}}P_{ij}(z)+O(h^{w_{ij}+1}),
 \qquad P_{ij}\not\equiv0 .
\]
In particular a term $t^r\e^l$ in $B$ has weight $1+r+2l$.
This graph uses the matrix after elimination of the separated spectrum.

\begin{proposition}\label{prop:paths}
Let $m$ be the minimum total weight of a path from $1$ to $k$,
with $m=\infty$ if there is no path. Then $C_j=0$ for $j<m$.
For finite $m$, $C_m$ is the sum over paths $1=i_0,\ldots,i_r=k$
of weight $m$ of the integrals
\begin{equation}\label{eq:paths}
 \int_{s_1<\cdots<s_r}
 \prod_{l=1}^r \left(
 P_{i_l i_{l-1}}(s_l)
 \exp\big(-\tfrac12(d_{i_l}-d_{i_{l-1}})s_l^2\big)\right)
                   \dd s_1\cdots\dd s_r .
\end{equation}
These integrals converge absolutely, including for paths that
decrease in slope at some steps.
\end{proposition}
\begin{proof}
Let $p_i$ and $q_i$ be the minimum weights from $1$ to $i$ and
from $i$ to $k$, so $p_1=q_k=0$. Include the constant component
one in each vector in \eqref{eq:pair}. For the left vector the
coefficients in component $i$ vanish below order $p_i$. Indeed in
\eqref{eq:recS} an off-diagonal entry multiplying component $j$
adds at least $w_{ij}$, and $p_j+w_{ij}\ge p_i$. The varying gap,
diagonal terms and the scalar normalization in \eqref{eq:riccati}
each multiply component $i$ by a series with zero constant term.
This proves the assertion by induction, including when $p_i=\infty$.
At order $p_i<\infty$ only the leading edge terms with
$p_j+w_{ij}=p_i$ occur for $i\ne1$. For the right vector the transpose
gives the same statements with reversed edges and $q_i$.
As $p_i+q_i\ge m$, this proves the vanishing assertion.

Suppose now $m<\infty$. At order $m$ the pairing joins minimum
paths at a vertex $i$ with $p_i+q_i=m$. Iterating \eqref{eq:recS}
gives ordered negative times
$s_l=-z_l$ up to $i$ and ordered positive times $s_l=z_l$ after it.
For $i=i_a$ the exponent from the negative times is
\[
 -\tfrac12\sum_{l=1}^a
 (d_{i_l}-d_1)(s_l^2-s_{l+1}^2),\qquad s_{a+1}=0
 \quad\text{in this sum}.
\]
On the positive side it is
$-\tfrac12\sum_{l=a+1}^r(d_k-d_{i_{l-1}})(s_l^2-s_{l-1}^2)$,
with $s_a=0$ in that sum. Each sum telescopes to the corresponding
part of the exponent in \eqref{eq:paths}. All edge weights are
positive, so a minimum path has no repeated vertex. The gaps in
both sums are therefore positive, and the product of exponentials
is bounded by $\exp(-\eta\max_l s_l^2)$ for some $\eta>0$.
Every split of each minimum path occurs once,
partitioning $s_1<\cdots<s_r$ up to null sets.
\end{proof}

For example, take tridiagonal $B$ with $B_{i+1,i}(0,0)\ne0$
and equally spaced slopes $d_{i+1}-d_i=D>0$. The unique minimum
path uses $k-1$ edges, and symmetry of the integrand gives
\begin{equation}\label{eq:pathchain}
 C_{k-1}=\frac{(2\pi/D)^{(k-1)/2}}{(k-1)!}
             \prod_{i=1}^{k-1}B_{i+1,i}(0,0),\qquad
 m=k-1 .
\end{equation}
The reverse entries are unrestricted. When the sum in
\eqref{eq:paths} vanishes, Construction~\ref{con:pair} is needed to
decide subsequent orders.

For a single such tridiagonal crossing and $E_a\ne0$ the
power in \eqref{eq:shift} is $(k-1)/2$ in the linear setting
of that formula. For finitely many fixed separated meetings
with finite orders $m_c$, \eqref{eq:product} and \eqref{eq:gapped}
give a leading operator $h^{\sum_c m_c}\cT_0$, where $\cT_0$ is
the product of the $T_c$ and regular factors. The product is
nonzero since each $T_c$ maps onto the outgoing leading line
and has kernel equal to that of the incident dual row.
The relative scalar corrections and the $O(\e)$ operator
remainder combine as in \eqref{eq:combined}. If some pairing
vanishes to all orders, Corollary~\ref{cor:weak} applies.
\section{Oscillator transfer and its zeros}\label{sec:contour}
We estimate the amplitude in \eqref{eq:complexamp} on a common
complex domain, locate its cancellations and then examine smooth
perturbations.

\subsection{Controlling the two terms on complex arcs}\label{app:arcs}
For $z=s-i\nu$, $s=x+1$, $z_0=-2-i\nu$, $f=z^2/2$ we estimate
$\ce^{-f/\e}(U,V)$ at $3\le s\le5$ on the absolute scale
$N_0=|P_1|+|P_2|$ of \eqref{eq:twofreq}. The paths stay in a
common compact set for $0\le\nu\le5/2$. Arcs of constant
$\Re f$ connect decreasing and increasing real phase without
exponential loss.

\begin{proof}[Proof of \eqref{eq:complexamp} in Theorem~\ref{thm:frequency}]
Successive integrals on disks give analytic continuation of
\eqref{eq:shiftedpair} on the indicated simply connected domain.
We combine solutions starting on the real axis and at $z_0$.

\step{Step 1. An estimate on curves of constant real phase}
On each such arc the variables $(U,\exp(-(f-f_{\rm in})/\e)V)$,
with initial phase $f_{\rm in}$, solve an off-diagonal system
with bounded coefficients. The arcs have bounded length,
uniformly $O(r)$ in $|z|\le r$. Thus the variables and their
arclength derivatives stay bounded for bounded input.
We claim the off-diagonal propagator entries are $O(h)$
and the diagonal ones $1+O(\e\mathcal L)$.
Inside $|z|\le h$ use length. Outside integrate by parts with
$\dd\exp(\pm f/\e)=\pm(z/\e)\exp(\pm f/\e)\dd z$.
The boundary terms are $O(\e/h)$, and the integral costs at most
\[
 C\e\int_{|z|\ge h}(|z|^{-2}+|z|^{-1})\,|\dd z|
       =O(h).
\]
This uses dyadic summation over a bounded number of curve
pieces. For a coordinate input the other component is thus
$O(h)$ on every subarc. Repeating for the initial component
costs $O(h^2)$ inside and $O(\e\mathcal L)$ outside, since the
$|z|^{-2}$ term gains a factor $h$. Away from zero all changes
are $O(\e)$.

\step{Step 2. The solution from the real axis}
Take $(U_1,V_1)=(1,0)$ at $z=-4$. To reach $z_0$ let $z^2$
follow the segment from $16$ to $z_0^2$, starting on the negative
square root. The segments stay uniformly away from zero and $\Re z^2$
decreases at a rate bounded below in linear parametrization.
The kernel for $V_1$ then has modulus at most
$\exp(-c(t-r)/\e)$, $r\le t$, giving $V_1=O(\e)$ and
$U_1=1+O(\e)$. Integration by parts using $f'=z$ leaves a
bounded differentiated coefficient, hence
\[
 V_1(z_0)=-\e C(-2) U_1(z_0)/z_0+O(\e^2).
\]

To evaluate this same solution at the output, follow the real
axis to $z_1=\sqrt{s^2-\nu^2}>1$ and then take the arc
$\Re z^2=z_1^2$ to $s-i\nu$. On the negative real interval
variation of constants gives
\[
 |V_1(t)|\le \frac{C_0\e}{|t|+h}\sup_{[-4,t]}|U_1|,
 \qquad U_1=1+O(\e\mathcal L).
\]
The estimate follows by integrating
$\exp(-(r^2-t^2)/(2\e))$ for $r\le t\le0$ and absorbing
$O(\e\mathcal L)\sup|U_1|$. On the positive real interval put
$(\widetilde U,\widetilde V)=\exp(-f/\e)(U,V)$. For either solution,
\begin{align}
 \widetilde U(t)&=\ce^{-f(t)/\e}U(0)
 +\int_0^t\ce^{(f(r)-f(t))/\e}B(r+i\nu)\widetilde V(r)\dd r,\notag\\
 \widetilde V(t)&=V(0)+\int_0^t C(r+i\nu)\widetilde U(r)\dd r .
 \label{eq:rightgauss}
\end{align}
The integral for $\widetilde U$ is bounded by
$C_0\e(t+h)^{-1}\sup|\widetilde V|$, by $t^2-r^2\ge t(t-r)$
and the length bound. Thus $\sup|\widetilde V_1|=O(h)$ and
\[
 \widetilde V_1(z_1)=
 \int_{-4}^{z_1}\ce^{-r^2/(2\e)} C(r+i\nu)\dd r
          +O(h\e\mathcal L)=P_1+O(h\e\mathcal L).
\]
The linear Taylor term integrates to an exponentially small
quantity, and the quadratic remainder costs $O(h^3)$.
We have $\widetilde U_1(z_1)=O(h\e)$. The arc to the output
stays away from zero, so Step~1 preserves both estimates.

\step{Step 3. The solution from the second direction}
Start $(U_2,V_2)=(0,1)$ at $z_0$. If $\nu\ge2$, take
$z=t-i\sqrt{t^2+\nu^2-4}$ for $-2\le t\le2$, followed by the
horizontal segment to $s-i\nu$. The first arc has constant
$\Re f$, speed at most $\sqrt2$ on both pieces, and satisfies the
length bound of Step~1. On the horizontal segment $\Re f$ increases
at rate at least two. With the normalization
$\exp(-(f-f(z_0))/\e)$ on both components the first therefore
decays from $O(h)$ to $O(\e)$, and the second changes by $O(\e)$,
by the same integral equations as \eqref{eq:rightgauss} with
kernel modulus at most $\exp(-2(t-r)/\e)$. We get
\[
 (\widetilde U_2,\widetilde V_2)(z)=
 \ce^{-f(z_0)/\e}\big(O(\e),1+O(\e\mathcal L)\big).
\]

If $\nu<2$, put $d_0=\sqrt{4-\nu^2}$ and start with
$z=-\sqrt{d_0^2+t^2}-it$, $\nu\ge t\ge0$. This arc has the
same length bound. At $-d_0$ the first component is $O(h)$,
and the second is $\exp((f(-d_0)-f(z_0))/\e)(1+O(\e\mathcal L))$.
The homogeneous contribution to $V_2$ on $[-d_0,0]$ has integral
in modulus $O(h)$, since
$\int_{-d_0}^0\exp((t^2-d_0^2)/(2\e))\dd t\le C h$.
The negative-axis estimate of Step~2 for the forced part gives
$U_2=O(h)$ there and
$V_2(0)=\exp(-f(z_0)/\e)+O(\e\mathcal L)$.
Now \eqref{eq:rightgauss} gives $\sup|\widetilde V_2|=O(1)$,
$\widetilde U_2(z_1)=O(\e)$ and
$\widetilde V_2(z_1)=\exp(-f(z_0)/\e)+O(\e\mathcal L)$.
Step~1 preserves these absolute errors on the last arc.

\step{Step 4. Initial condition}
At $z_0$ the coefficients of the two solutions for input $(1,0)$
are $1/U_1(z_0)=1+O(\e)$ and
$-V_1(z_0)/U_1(z_0)=\e C(-2)/z_0+O(\e^2)$.
Combining the bounds proves \eqref{eq:complexamp}.
\end{proof}

\subsection{Zeros and level curves in the parameter plane}\label{app:disks}
The norm criterion of Lemma~\ref{lem:freqtest} reduces the
nonreturn problem to the size of the vector in \eqref{eq:freqrescale}.

\begin{proof}[Proof of Corollary~\ref{cor:complexzeros}]
We obtain derivative bounds by complex continuation in $r,\phi$.
We then locate the zeros and the curves of unit norm separately.

\step{Step 1. Derivative bounds}
With $A=\pi j+\phi/2$, the equations for the parameters are
\[
 \nu=A/p,\qquad 4p^2+(\log p+2r)p-A^2=0 .
\]
On each fixed bounded set of complex $r,\phi$ and for large $j$
they give a holomorphic solution
\[
 p=A/2-(\log(A/2)+2r)/8+O(j^{-1}\log^2 j).
\]
Indeed iterate $p=A/2-p(\log p+2r)/(4p+2A)$ on a disk of radius
$C\log j$ about $A/2$. With the principal logarithm and large
fixed $C$ this is a contraction into the disk with derivative
$O(j^{-1}\log j)$. For real bounded parameters the derivative
of $4p^2+(\log p+2r)p-A^2$ in $p$ is $8p+\log p+2r+1>0$ for
large $p$. Hence the large positive root is unique and
$p\sim\pi j/2$.

On bounded real rectangles we claim in each fixed $C^m$ norm
that the quantities in \eqref{eq:freqrescale} satisfy
\begin{equation}\label{eq:freqC1}
 H_j=O(j^{-1}),\qquad
 F_j=a_*+b_*\ce^{r-i\phi}+O(j^{-1}\log j).
\end{equation}
By Cauchy's estimates it suffices to bound values on larger
bounded complex sets. Relative to $p^0,\nu^0$ at $\xi_*$ we have
$p-p^0=O(1)$, $\nu-\nu^0=O(1/j)$. In the complex variable
$Z=s-i\nu^0$ put
\[
 q(Z)=p f(Z-i(\nu-\nu^0))-p^0 f(Z).
\]
The polynomial $q$ has bounded coefficients and $q(0)=O(1/j)$.
Writing $V=\ce^q V^0$ leaves the initial data unchanged and gives
\eqref{eq:shiftedpair} for $(U,V^0)$ with the real reference
parameters and coefficients
\[
 B^0(s)=B(s)\ce^{q(s-i\nu^0)},\qquad
 C^0(s)=C(s)\ce^{-q(s-i\nu^0)} .
\]
For real $\nu^0$ the arcs of Section~\ref{app:arcs}, Steps~1--3,
lie in a common compact subset of the domain of $B,C$ in $s$.
The coefficient bounds for $q$ give uniform $C^2$ bounds on
$B^0,C^0$ in a fixed neighborhood and, by the hypotheses on $C$,
uniform positive lower bounds on $|C^0(i\nu^0)|$ and $|C^0(-2)|$.
Thus Steps~2 and~4 there apply uniformly. Moreover $\widetilde V=\exp(-p^0 f(Z))V^0$,
and the corresponding first component has just the extra factor
$\exp(-q)$. After multiplication by $\sqrt p$ the first term
of \eqref{eq:twofreq} is $a_*+O(j^{-1}\log j)$.
In the second term the two exponentials combine to
\[
 \exp(-p f(-2-i\nu))=\sqrt p\,\ce^{r-i\phi}.
\]
Thus the term is $b_*\exp(r-i\phi)+O(j^{-1}\log j)$ and the
rescaled sum of moduli is bounded. Holomorphic dependence of the
solution follows by iterated integration on the fixed $s$ interval.
This proves \eqref{eq:freqC1}.

\step{Step 2. The zeros and their neighborhoods}
If $v(4)=0$ or there is no return through $4$, then $|v(4)|\le1$
by Lemma~\ref{lem:freqtest}. Thus $\widetilde V(5-i\nu)$ is
exponentially small since $11-\nu^2$ is uniformly positive.
By \eqref{eq:complexamp}, $|P|/N_0=O(\e\mathcal L)$ since
$N_0\ge |P_1|\ge c h$.
The ratio $|P_2/P_1|$ in \eqref{eq:twofreq} is a bounded
positive multiple of $\exp r$, with multiplier bounded away from
zero. Thus $r$ stays bounded, $\nu\to2$ and $j\to\infty$. By \eqref{eq:freqC1} all such points are
near $\xi_*$. The derivative of the limiting map there is
$(s,t)\mapsto-a_*(s-it)$, invertible over $\R$. In local
coordinates given by this map of values
$a_*+b_*\exp(r-i\phi)$, the equation $F_j=0$ is the identity
plus a $C^1$ error of order $j^{-1}\log j$. A contraction on a
small fixed disk proves existence, uniqueness and the stated
estimate for the simple zero.

On the real parameter plane the exact norm at $4$ is
\begin{equation}\label{eq:freqlevel}
 \norm{(u,v)(4)}=\frac{\ce^{7p/2-r}}p\norm{(H_j,F_j)}.
\end{equation}
At $\xi_j$, the mixed solution in Lemma~\ref{lem:freqtest}
gives $H_j(\xi_j)=O(R_j\ce^{-cp_j})$.
Along a unit ray $\xi=\xi_j+\Delta(s,t)$ we have
\[
 \partial_\Delta(H_j,F_j)
   =(0,-a_*(s-it))+O(\Delta+j^{-1}\log j)
\]
near the zero. The logarithmic derivative of the prefactor in
\eqref{eq:freqlevel} is bounded by the parameter estimates.
Thus for $R_j/2\le\Delta\le2R_j$ the norm is
$(\Delta/R_j)(1+O(j^{-1}\log j))$ and its derivative is
$R_j^{-1}(1+O(j^{-1}\log j))$, by differentiation of the
Euclidean norm. For smaller $\Delta$ it is below one by the
same vector bounds. For $2R_j\le\Delta$ in a sufficiently small
fixed neighborhood, integration of the derivative of $F_j$
alone gives norm greater than one, since the relative errors
are $O(\Delta+j^{-1}\log j)$. Outside this neighborhood,
$\norm{(u,v)(4)}\le1$ would again imply $|P|/N_0=O(\e\mathcal L)$
and hence $\xi\to\xi_*$ by the argument at the start of Step~2.
The boundary assertion follows by the implicit function theorem.

For bounded $r$, \eqref{eq:freqC1} and \eqref{eq:actualfreq}
give $\liminf x_\ext\ge3$ whenever a return occurs.
Each fixed $(r,\phi)\ne\xi_*$ in the chosen strip gives limit $3$.
For $0<D<7/2$ take $\Delta=\exp(-D p_j)$ on any such ray.
Then $|F_j|\sim |a_*|\Delta$ and $\Delta/R_j\to\infty$, so
\eqref{eq:actualfreq} gives limit $\sqrt{9+2D}$. The boundary
itself gives $4$.
\end{proof}

\subsection{Prescribing a transfer by a smooth perturbation}\label{app:prescribe}
At fixed frequency difference the oscillatory coefficient
below cancels the phase of one jump. Its size can be smaller
than every power of $\e$.

\begin{proof}[Proof of Proposition~\ref{prop:flatfreq}]
We prescribe the transfer by inverting a map of one complex
variable and then use the actual norm at the terminal section.

\step{Step 1. Prescribing the transfer}
Take $\Psi(-3)=0$, $\Psi'=-1+2i$ on the left of $-1$ and
$\Psi'=x+i$ on the right, with $\Psi$ continuous. Then
$\Re\Psi=S$ in \eqref{eq:pairphase}. Put
\[
 C(s,\e)=1+q\ce^{-is/\e},\qquad
 F_\e(q)=\frac{\ce^{-\Psi(4)/\e}v(4)}{\sqrt{2\pi\e}} .
\]
For fixed $\e$ the function of $q$ is entire. Uniformly on $|q|\le2$,
\begin{equation}\label{eq:freqinvert}
 F_\e(q)=q+O(\e\mathcal L).
\end{equation}
Indeed $M_2$ has zero $(2,1)$ block, so
\eqref{eq:orderederror} with $N=2$ bounds the error after $M_1$
by $O(h^3\mathcal L)$ before division, using only bounded coupling. In that term the integrand
before division by $\sqrt{2\pi\e}$ is
$\exp(-s^2/(2\e))(\exp(is/\e)+q)$ on $[-2,5]$.
The Gaussian Fourier transform and the exponentially small tails
prove \eqref{eq:freqinvert}. At $q=0$ we have $\nu=1$ and
$B=C=1$, so \eqref{eq:complexamp} gives
$|F_\e(0)|=O(\ce^{-1/(2\e)})$.

Let $T_\e$ be smooth and flat at $\e=0$. Since
$\partial_q F_\e=1+O(\e\mathcal L)$ on the unit disk by Cauchy's
estimate, contraction gives a unique small solution of
$F_\e(q)=T_\e$, smooth for $\e>0$ with
$|q|\le2(|T_\e|+|F_\e(0)|)$. After removal of $\exp(\Psi/\e)$
the Hermitian part of the generator is bounded above by
$C_0\Id$ by \eqref{eq:pairphase} and bounded coupling. Hence
the normalized propagator is uniformly bounded on every
subinterval. Variation of constants bounds all fixed $\e,q$
derivatives of $F_\e$ by powers of $\e^{-1}$, since differentiating
the coefficients costs only such powers.
Differentiate the identity $F_\e(q(\e))=T_\e$ to obtain
\[
 q'(\e)=\frac{T_\e'-\partial_\e F_\e(q(\e))}
                 {\partial_q F_\e(q(\e))}.
\]
The denominator is bounded away from zero by the Cauchy
estimate. Further differentiation gives the polynomial bounds
inductively. To see flatness, for every $M>1$ use
\[
 |q'(\e)|\le \e^{-M}|q(\e+\e^M)-q(\e)|
      +\tfrac12\e^M\sup_{[\e,\e+\e^M]}|q''|.
\]
For a prescribed power first choose $M$ large using the polynomial
bound on $q''$, then use flatness of $q$. Repeating this argument
gives flatness of each derivative. Thus $1+q(\e)\ce^{-is/\e}$
extends smoothly with the stated Taylor series.

\step{Step 2. The return}
For $S$ in \eqref{eq:pairphase} we have
$\norm{(u,v)(x)}\le C_0\exp(S(x)/\e)$. Together with strict
decrease near $-3$ this excludes a return through $2$.
Since both couplings are bounded, the proof of
Lemma~\ref{lem:freqtest} applies on $[2,4]$. At $T_\e=0$ it
excludes return through $4$. For a flat target $T_\e=\exp(-D_\e/\e)$,
$0<D_\e<11/2$, with $(11/2-D_\e)/(\e\mathcal L)\to\infty$,
the norm near the hit is
\[
 \sqrt{2\pi\e}\exp\left(\frac{x^2-5-2D_\e}{2\e}\right)
 (1+O(\e))+O(\ce^{-c/\e}).
\]
The same expression with additive error bounds the norm before
the hit on $[2,4]$. Thus $x_\ext^2=5+2D_\e-\e\log(2\pi\e)+O(\e^2)$.
Take constant $D_\e$ in the open range, $\sqrt\e$ and
$11/2-\sqrt\e$ for the endpoints. For any allowed $C$ the estimate
$\norm{(u,v)(x)}\le C_0\exp(S(x)/\e)$ excludes a first hit in
any compact subinterval of $(-3,\sqrt5)$, while the norm
decreases near $-3$. This excludes all smaller limiting exits.

Finally any nonzero common real invariant space contains a vector
$(0,v_0)$ with $v_0\ne0$. Indeed differences of the matrices have
only a second row, and if $q\ne0$ no nonzero vector is annihilated
by all these differences since $C$ is not affine in $s$. For
$q=0$ differences at distinct points are nonzero multiples
of the projection onto the second plane. Since $C=1$, no nonzero
invariant space is contained in the first plane.
Apply the matrix at one point to $(0,v_0)$ and then a difference
at two fixed distinct points. The new second coordinate divided
by $v_0$ has imaginary part equal to the difference of the two
$x$ values up to $O(\e^2)$. This gives the whole second plane,
and the upper coupling gives the first.
\end{proof}
\section{Estimates for a group with several Jordan levels}\label{app:graded}
On the scale \eqref{eq:unfoldscale} we estimate growth by the
spectral abscissa, retaining the full equation for projections
as even a flat coupling can matter.

\subsection{Integrability of the change of growth}\label{app:tailaction}
We compare the two rates first on bounded $t$ intervals and then
after the change \eqref{eq:tailframe}.

\begin{proof}[Proof of Lemma~\ref{lem:tailaction}]
On compact $t$ intervals $F_0,F_\e$ differ from $P_0,P_1$,
respectively, by $o(1)$ with any fixed number of $t$ derivatives.
The Taylor remainder for $b_{ij}>0$ is $(x-c)^{b_{ij}}$ times
a smooth function of order $O(\norm\xi+\e)$, including fixed
$x$ derivatives of that function. Terms of $E$ with $b_{ij}\le0$
are small after scaling. The changes for $q=1,2$ are $O(\eta)$.
The polynomial coefficients are uniformly bounded.

On the tails we have
\begin{equation}\label{eq:Hexpanded}
 H_e=\varsigma D_0(x)+U(a,x)+
    \left[\sum_l\varsigma^l r^{-q}\alpha^{-q}c_{ijl}(e)\right]_{ij}
       +O(\norm\xi+\e).
\end{equation}
The last bound holds with any fixed number of $a$ derivatives,
and the remainder changes by $O(\e)$ between $0,\e$.
The first two terms are triangular by levels with uniformly
gapped leading eigenvalue $\varsigma d_{j_*}(x)$, leading
column $e_1$ on the left and row $e_{n_c}\T$ on the right.
The sum is $O(r^{-1})$, proving the gap assertion.
For the polynomials the triangular part is
$\varsigma D_0(c)+U(0,c)$.

Simple eigenvalue perturbation in \eqref{eq:Hexpanded} gives
\[
 |f_\e-f_0|\le C\left(r^{-2}+\e r+
           \frac{\e}{\alpha}+\frac{\e}{\alpha^2r}\right).
\]
Indeed the terms $q\ge3$ cost $O(r^{-2})$ after multiplication by
$r$. The last three terms integrate to
$O(\eta(1+|\log\alpha|))=o(1)$ on the physical tails.
For the polynomials only the first bound $Cr^{-2}$ is needed.
Since $\lambda_\xi=\lambda_c+\alpha f_0$ on this short interval,
spectral continuity on bounded sets and $\chi_\eta=o(1)$ now give
\eqref{eq:wgrowth} by first cutting at a large fixed radius.
Also $\lambda_\e^*-\lambda_\xi\to0$ uniformly by spectral
continuity in physical coordinates. The difference is $O(\e)$
at the fixed regular ends.
\end{proof}

\subsection{Control of the signed projection}\label{app:weights}
To obtain an absolute error with an arbitrary exponent, we use
the decay of the second singular value on each side of the center.

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
We triangularize on central subintervals, estimate the exterior
square on the tails, then compute the projection.
Write $\gamma,\gamma_1>0$ for decay rates.

\step{Step 1. A bound without an interior gap}
On $[-R_0,R_0]$ first use only $F_\e$ in the group. Write
$d=(\eta\log(1/\eta))^{1/(n_c+1)}$. Partition into intervals of
length $d^{n_c}$ and a possibly shorter last one. At the left end
of each interval take a unitary triangularization and then
scale by $\diag(d^{i-1})$. In these coordinates the strictly
upper triangular entries at that end are $O(d)$.
The uniform $C^1$ bound gives variation $O(d^{n_c} d^{1-n_c})=O(d)$.
Also $f_\e$ varies by $O(d)$, since the characteristic polynomials
vary by $O(d^{n_c})$ on bounded sets. At each root of one, some
linear factor of the other has modulus at most $Cd$, in either
direction. Thus the Hermitian part of the scaled matrix is
at most $(f_\e+Cd)\Id$.

Each change costs at most $d^{1-n_c}$. Thus on a subinterval of
length $L$, \eqref{eq:wnorm} gives the bound
\[
 d^{(1-n_c)(2+L/d^{n_c})}\ce^{(C-C_0)d L/\eta}
 \le d^{2(1-n_c)}\le\eta^{-2}
\]
for large $C_0$, since $d^{n_c+1}/\eta=\log(1/\eta)$.
The separated block decays uniformly by \eqref{eq:metric}
using $A_{\rm low}-\lambda_c\Id$ for the reduced lower block
$A_{\rm low}$ and $\lambda_\e^*-\lambda_c=o(1)$ here.
The scaled remainder is $O(\e^{J+1}\alpha^{-k})$.
Even after multiplication by $\eta^{-5}$ (two propagators and
division by $\eta$) it is $o(1)$ by the choice of $J$.
Variation of constants thus preserves the bound up to a constant.

\step{Step 2. Regular tails}
The $\tau$ derivatives $p',l'$ are bounded in $L^1\cap L^\infty$
by smoothness in $a,1/r$ in \eqref{eq:Hexpanded}, with the scaled
coefficients fixed. On each tail $a$ and $1/r$ are monotone
with bounded derivatives and total variation. Also $r^{-2}$ is
bounded in $L^2(\dd\tau)$ but its integral grows logarithmically.
Since $G e_1=0$ on the left and $e_{n_c}\T G=0$ on the right,
the triangular part gives
$|l Gp|\le C r^{-2}(r^{-1}+\norm\xi+\e)$,
uniformly integrable since $\norm\xi=O(\alpha)$ and $r\le C/\alpha$.
The first test in \eqref{eq:wB} tends uniformly to one.
Indeed $r_-=e_1+o(1)$, $D(u)^{-1}e_1=e_1$ and $p(t_u)=e_1+o(1)$.
For the second, $\ell_+=e_{n_c}\T+o(1)$ and
$\alpha^{1-k}e_{n_c}\T D(v)=e_{n_c}\T$. The last component of
$p(t_v)$ stays bounded away from zero since the limiting left row
is a positive multiple of $e_{n_c}\T$ and pairs to one with the
unit column. All these estimates are uniform on compact sets
of regular ends. This proves the bounds on $B_\e$.

In these tail coordinates the full generator after division by
$\eta$ has the block for $H_\e-f_\e\Id/r$ divided by $\eta$, the
term $G$, the separated block, and a remainder of norm
$O(\e^{J+1}\alpha^{-k}/\eta)=O(\eta^2 r^{-2})$.
For the last comparison use $r\le C/\alpha$.
The lower generator $(A_{\rm low}-\lambda_\e^*\Id)/(a\eta)$
gives decay at rate at least $\gamma/\eta$ in $\tau$.
Use the metric of Step~1, with bounded derivative. The scalar
shift from $\lambda_c$ is uniformly small on shortening $[u,v]$.

Split the solution as $p b+z$, adjoining zeros to $p,l$ for the
lower group, with $lz=0$. Use a smooth bounded frame of the
complement obtained from the gapped projections. It can be taken
with derivative bounded by $C(\norm{p'}+\norm{l'})$, using
$R'=[P',P]R$ in \eqref{eq:frame} for $P=\Id-p l$. With
$F=\norm{p'}+\norm{l'}+r^{-2}$ and $b_0=l(Gp-p')$ the equations
on any tail interval starting at $\tau_0$ give
\begin{align}
 |b'-b_0 b|&\le C F\norm z+C\eta^2 r^{-2}|b|,\notag\\
 \norm{z(\tau)}&\le C\ce^{-\gamma(\tau-\tau_0)/\eta}\norm{z(\tau_0)}
 +C\int_{\tau_0}^\tau\ce^{-\gamma(\tau-s)/\eta}F(s)|b(s)|\dd s .
 \label{eq:wtailbound}
\end{align}
Here the complementary block in the group has a uniform spectral
gap and bounded derivative. Its Lyapunov metric and the one for
the separated block give the second estimate even with bounded
additional coefficients, by decreasing $\gamma$. The first estimate
follows by differentiating $b=lU$ for the full tail state $U$.

Since $F$ has bounded $L^\infty$ and $L^2$ norms, the integral
of $F\norm z$ is at most $C\eta(\norm{z(\tau_0)}+\sup |b|)$.
For the double integral use $2F(s)F(\tau)\le F(s)^2+F(\tau)^2$.
Also $\eta^2\int r^{-2}\dd\tau=O(\eta)$. As $\int|b_0|$ is bounded,
absorption in \eqref{eq:wtailbound} proves bounded propagation
on every tail subinterval. Over lengths in $\tau$ bounded below
the leading map from $\tau_0$ to $\tau_1$ is
\begin{equation}\label{eq:wout}
 p(\tau_1)\exp\left(\int_{\tau_0}^{\tau_1} b_0\dd\tau\right)
              l(\tau_0)+O(\eta).
\end{equation}
The exterior square has norm $\le C\exp(-\gamma_1(\tau_1-\tau_0)/\eta)$.
Indeed for $E=\R p$ and $E_c=\ker l$ we have
$\bigwedge^2(E\oplus E_c)=(E\wedge E_c)\oplus\bigwedge^2 E_c$.
In the product metrics induced by the scalar and the two stable
metrics, the unperturbed block diagonal equation contracts on
both summands at rate at least $\gamma/\eta$.
All couplings between the factors and derivatives of the metrics
are bounded, which proves the estimate with smaller $\gamma_1$.

The changes at $\pm R_0$ are bounded with bounded inverses.
By \eqref{eq:tailframe} both $D(x)$ and the central $D_\alpha$
are bounded with inverses $O(\alpha^{1-k})$. The two physical
end changes thus cost $O(\alpha^{1-k})$ in total on any
subinterval, proving \eqref{eq:poly}.

\step{Step 3. The signed projection}
Choose $R_*$ so large that $\gamma_1(R_*^2-R_0^2)/2>K+2$.
From $-R_*$ to $-R_0$ and from $R_0$ to $R_*$ the two normalized
propagators in tail coordinates have leading singular values
bounded away from zero by \eqref{eq:wout}. Thus the next singular
values are $O(\exp(-(K+2)/\eta))$ by the exterior square estimate.
As in Lemma~\ref{lem:ends}, multiplying through the middle and
testing at $-R_*$ with $p$ and at $R_*$ with $l$ gives the scalar
for a rank-one map with outer factors $p(R_*)+O(\eta)$ and
$l(-R_*)+O(\eta)$. In fact if $W$ denotes propagation between the outer cuts in
tail coordinates and $\kappa=l(R_*)Wp(-R_*)$, this gives
\[
 W=\kappa\big(p(R_*)l(-R_*)+O(\eta)\big)+
       O(\exp(-(K+1)/\eta)).
\]
The loss of one unit in the exponent absorbs the polynomial
bound in the middle, since $\eta\mathcal L=o(1)$. In particular changing
the incident direction within $O(\eta)$ of the tested direction
has only relative cost $O(\eta)$ plus this absolute error.
The two exterior transports in \eqref{eq:wout} therefore supply
precisely the factors of \eqref{eq:wB} to this accuracy.

In \eqref{eq:wseries}, $\norm{B(t)}\le C_{R_*}$ by compact
convergence in Section~\ref{app:tailaction}, the Step~1 remainder
and the $O((\alpha+\norm\xi+\e)/\alpha)$ variation from the
constant lower block. Since $L_s$ is stable, $\norm{P(t,s)}\le C$
for $t\ge s$, so $\norm{U_j}\le C(C'_{R_*}/\eta)^j/j!$.
Using $j!\ge(j/\ce)^j$, the omitted sum is $O(\exp(-(K+1)/\eta))$
for large fixed $C_K$. The tail tests in the central frame are
those of \eqref{eq:wtest}. Thus $C_\e$ inherits the polynomial
bound of Steps~1 and~2.

At the physical sections $D(u)$ and $\alpha^{1-k}D(v)$ are
bounded with bounded inverses. Use the full reduction frame
to insert $r_-$ at $u$ and test with $\ell_+$ at $v$, with
zero lower coordinates in both tests. Then the conversions
are exactly $D(u)^{-1}r_-$ and $\ell_+D(v)$, yielding the two
factors of \eqref{eq:wB} and $\alpha^{k-1}$. The full frame
differs from its order-zero value by $O(\e)$. By
\eqref{eq:endfilter} in physical coordinates these changes of
test affect $D_\e^*$ only by a relative $O(\e)$ and an
exponentially small absolute error on the $1/\e$ scale.
This order of testing avoids dividing an error in a lower
coordinate by $\alpha^{k-1}$. Applying \eqref{eq:endfilter}
with the normalization of \eqref{eq:Jmap} restores the full map.
Since $\eta/\e\to\infty$ and $\alpha$ is bounded below by a power,
the remaining errors fit in \eqref{eq:warbitrary}.
\end{proof}
\section{From the roots of a Jordan chain to a physical transfer}\label{app:chains}
For \eqref{eq:chainweight} we first follow the leading root as the
corner changes sign. The only interval where a single leading
line may fail is bounded in $t$. There we use the scalar estimate
of Lemma~\ref{lem:air}, proved in Appendix~\ref{sec:airy}.

\subsection{Continuation of the action}\label{app:twoactions}
The negative corner is approached from the upper half-plane,
which selects the root with positive imaginary part between the turns.

\begin{proof}[Proof of Lemma~\ref{lem:twoactions}]
The geometry of the roots allows us to continue the integral
from positive to negative coupling. We then estimate the effect
of the other entries in \eqref{eq:chainweight}.

\step{Step 1. Leading roots}
For fixed real part the modulus of $p_t$ increases strictly with
the absolute imaginary part. Thus distinct roots with the same real
part must be conjugate. For $t\ne0$ the critical points of $p_t$ are
real and simple by interlacing. The minimum in the gap between the
two largest diagonal entries equals $-a_\pm|t|^k$, $a_\pm>0$,
according to the sign of $t$. Starting at either infinity, the two
largest real roots meet at $|t|=(|\omega|/a_\pm)^{1/k}$. The minimum
has nonzero derivative there and $\partial_z^2p_t>0$. The local
quadratic factor therefore has a simple discriminant zero.
We identify the leading roots between these turns by continuation.
For $G\in\mathbb C\setminus(-\infty,0]$ the rightmost root $l_G(t)$
of $p_t(z)=G$ is simple and unique. For nonreal $G$ this follows
from the modulus observation and the reality of the critical points,
and for positive $G$ from the real root above $q$. Hence it is
holomorphic in $G$. For $\Im G>0$ its imaginary part is positive
by continuation from the positive axis. In the upper half-plane
the sum of the arguments of $l_G-td_i(c)$, each in $(0,\pi)$,
equals $\arg G$ by continuity. At the upper boundary value on the
negative ray this sum tends to $\pi$. A real limiting root must
therefore lie in the top gap. In that gap the larger real root
continues from $G>0$, up to the minimum. Below the minimum the
leading pair is nonreal. At $t=0$ the result follows directly from
$z^k=G$.

\step{Step 2. The integral}
For large $|t|$, $l_G=q+O(|t|^{1-k})$ uniformly for bounded $G$,
by simple-root perturbation after division by $|t|$. Thus
$\int_\R(l_G-q)$ is holomorphic on the slit plane. For $G>0$
scaling $t,z$ by $G^{1/k}$ gives $G^{2/k}$ times its value at $1$.
The identity theorem and dominated convergence give
\eqref{eq:rotatedaction}. A real quadrature is
\begin{equation}\label{eq:Jquad}
 J_+=\frac{|\omega|^{2/k}}2\sum_{\pm}\int_0^\infty
  \left(y\prod_{i=1}^{k-1}(y+D_i^\pm)\right)^{-2/k}\dd y .
\end{equation}
Indeed $r=|t|$, $y=(l_+-q)/r$ satisfy
$r^k y\prod_i(y+D_i^\pm)=|\omega|$ on the two half-lines.
Thus $y$ decreases from infinity to zero with increasing $r$.
Integration by parts gives $\int_0^\infty ry\dd r
=\tfrac12\int_0^\infty r^2\dd y$ since $r^2y$ vanishes at both ends.

\step{Step 3. The physical interval}
On compact $t$ intervals \eqref{eq:negF} gives convergence of
$(\lambda_\e^*-\lambda)/\alpha$ to $\Re l-q$. For $|t|$ large
use $D$ with $a_0=|x-c|$ in place of $\alpha$ as in \eqref{eq:wtail}.
After division by $a_0$ the triangular part has a uniformly
simple leading eigenvalue. Perturbation by the scaled $E$ gives
\[
 \frac{|\lambda_\e^*-\lambda|}{\alpha}\le C\left(
 \frac{\e}{\alpha}+|t|^{1-k}+
 \sum_{\substack{i>j\\(i,j)\ne(k,1)}}
 \e^{p_{ij}}\alpha^{-(i-j+1)}|t|^{j-i}\right).
\]
The first term integrates in $t$ to $O(\eta)$ and the sum to $o(1)$
by the strict powers in \eqref{eq:chainweight}, even with one logarithm.
This proves both estimates.
\end{proof}

\subsection{Matching the real transports to the leading pair}\label{app:negative}
A bounded angle coordinate allows uniform estimates on the two
exterior intervals up to the physical cuts.

\begin{proof}[Proof of Theorem~\ref{thm:negative}]
We estimate the two exterior transports and the pair separately,
and then recover the small factor in the original coordinates.

\step{Step 1. Exterior transports}
With $\dd\tau=\langle t\rangle\dd t$,
$\langle t\rangle=\sqrt{1+t^2}$, the matrix for $\eta\partial_\tau$
before normalization is $F_\e/\langle t\rangle$. This is smooth
on a compact set in $\phi=\arctan t,x,\e^{1/k}$. Indeed
$E_{ij}$ contributes $\cos\phi\,\alpha^{j-i-1}E_{ij}$,
with nonnegative powers by \eqref{eq:chainweight}. At $x=c,\e=0$
we obtain $F_\circ(t)/\langle t\rangle$, including the limits at infinity.
Its leading eigenvalue has a uniform gap on the exterior angle
intervals, and for $\omega>0$ on the whole interval. The gap
persists for $[u,v]$ short and $\e$ small. Since $x,\phi$ are
monotone with bounded variation and derivatives, $\partial_\tau r$
and $\partial_\tau\ell$ are bounded in $L^1\cap L^\infty$.
After normalization write $Z=ra+w$, $\ell w=0$. By \eqref{eq:metric},
$\norm w\le C\exp(-\xi(\tau-\tau_0)/\eta)\norm{w(\tau_0)}
+C\eta\sup|a|$. Substitution into
$\partial_\tau a=(\partial_\tau\ell)(ra+w)$ bounds the normalized
propagator on every subinterval and gives $P+O(\eta)$ across
each exterior interval, since the lengths in $\tau$ are bounded
below. This also proves the positive case in scaled coordinates.
The endpoint vectors tend to $e_1,e_k$ at the respective angle
ends with the chosen orientation. Indeed the eigenvector of $F_\circ$
with first entry one has $i$th entry
$\prod_{j<i}(l-td_j(c))$ where the leading root is simple and real.
On the right this product is positive. Smoothness in the angle gives
the bounds on the exterior factors in \eqref{eq:windowcoef}.

\step{Step 2. The pair}
On $[l_0,r_0]$, $Q$ differs in $C^6$ by $O(\eta)$ from a quarter
of the pair discriminant of $F_\e$. The zeros remain simple.
The functions $\sqrt{(\pm Q)_+}$ in \eqref{eq:window} change
in $L^1$ by $O(\eta)$. Indeed the pointwise change is $O(\sqrt\eta)$
within $O(\eta)$ of the zeros and otherwise bounded by $C\eta$
divided by the square root of the distance to the nearest zero.
Hence $\mathcal H_\e$ and its restrictions to subintervals are
bounded. For the limiting quarter-discriminant $Q_{\rm lim}$,
$\Theta_\e\to\int\sqrt{(-Q_{\rm lim})_+}=\int_\R\Im l$.
Use \eqref{eq:rotatedaction} for this last integral.

For $\eta^2w''=Qw$ let $W(t,s)$ propagate $(w,\eta w')\T$
after normalization by $\exp(-\eta^{-1}\int_s^t\sqrt{Q_+})$.
By Lemma~\ref{lem:air} and \eqref{eq:air},
\[
 \begin{aligned}
 \norm{W(t,s)}&\le
 C(|Q(t)|+\eta^{2/3})^{-1/4}(|Q(s)|+\eta^{2/3})^{-1/4},\\
 W(r_0,l_0)&=2\sqrt{q_l/q_r}\cos(\Theta_\e/\eta)
              (1,q_r)\T(1,1/q_l)/2+O(\eta).
 \end{aligned}
\]
Apart from the scalar exponential the coordinate changes and
their inverses are bounded. For the other modes apply \eqref{eq:metric}
with a smooth minorant of the limiting spectral abscissa within
a quarter of their uniform gap. Removing the remaining positive
scalar growth gives decay relative to $f_\e$ even at the turns.
The reduced propagator is thus $O(\eta^{-1/3})$ on all subintervals.
An $O(\eta^4)$ matrix residual costs $O(\eta^{3-2/3})$
by \eqref{eq:duhamel}. The near-identity transformations at
$l_0,r_0$ cost $O(\eta)$ in the endpoint estimate
\eqref{eq:air}. In particular, on the incident leading vector
the first component at $l_0$ is $e_1\T r(l_0)$ and the corresponding
slope after scalar removal is $q_l$ times this value, up to
$O(\eta)$. The right column in \eqref{eq:air} gives
$r(r_0)/(e_1\T r(r_0))$ to the same accuracy. After multiplication
with the exterior maps the $(k,1)$ entry in scaled coordinates is
$\mathcal B_\e D_\e+O(\eta)$.

\step{Step 3. Original coordinates}
Conjugation by $D$ costs at most $\alpha^{1-k}$ on subintervals.
For the $(k,1)$ entry it multiplies the result by $\alpha^{k-1}$.
Apply Lemma~\ref{lem:ends} to the group $A_*$ itself. At its ends
the leading column on the left and row on the right are $e_1$
and $e_k\T$ at order zero. Thus the entry just computed is exactly
the scalar required in \eqref{eq:endfilter}. The full group map
follows with error $O(\eta\alpha^{k-1})$.
The separated group decays since $\lambda_\e^*$ converges uniformly
to $\lambda$ by spectral continuity. A smooth minorant as in Step~2
suffices here too. Finally $J-2M>r_*(k-1)+1$, so
\eqref{eq:duhamel} absorbs the matrix residual. The remaining
changes of frame are $\Id+O(\e)$ in the block coordinates.
This proves \eqref{eq:fullneg}.
\end{proof}

\subsection{Composition through several pairs}\label{app:windows}
On each pair the rows $p_j,p_jF$ must be independent.
The intervening pieces all use \eqref{eq:ptran}.

\begin{proof}[Proof of Corollary~\ref{cor:windows}]
In \eqref{eq:unfoldpoly}, $P_0$ is upper triangular in levels with
diagonal blocks from $tD_0(c)$. Only $q=k$ contributes to the
limit of $P_1-P_0$. Apply dominated convergence using the
integrable tail bound in Lemma~\ref{lem:tailaction}. Removing
$\chi_\eta$ costs $o(1)$ in scaled units.

As in Step~1 of the proof of Theorem~\ref{thm:negative},
$\cos\phi\,F_\e$ extends smoothly in $\phi=\arctan t,x,\alpha$,
since the perturbation entries have factors
$\cos\phi\,\alpha^{k-b_{ij}}$. At $x=c,\alpha=0$ it is
$\sin\phi\,D_0(c)+\cos\phi\,\mathsf P$. Its limiting eigenlines at the
two angle endpoints are $\R e_1,\R e_{n_c}$. On each regular
piece the gap persists after shortening $[u,v]$, and the length
in $\tau$ is bounded below. Step~1 of the proof of
Theorem~\ref{thm:negative} gives the transports with error $O(\eta)$.

On each extended interval the row independence persists for $F_\e$.
In particular $p_j$ is nonzero on the leading line at each cut,
since otherwise $p_j F_\e$ would vanish on it too. Applying
Step~2 of the proof of Theorem~\ref{thm:negative} with this first
coordinate gives the stated map times $2\cos(\Theta_{\e,j}/\eta)$,
with each conversion factor bounded above and away from zero in
modulus. The singular weights in Lemma~\ref{lem:air} can occur only
at the two ends of a subinterval since all internal cuts are regular. This costs
at most $C\eta^{-1/3}$, regardless of the number of complete
pairs. In original group coordinates $Ue_1=0$ and $e_{n_c}\T U=0$,
so $r_-=e_1$ and $\ell_+=e_{n_c}\T$ in \eqref{eq:Jmap}.
Conjugation by $D_\alpha$ contributes $\alpha^{k-1}$ to the tested
entry. Step~3 of the proof of Theorem~\ref{thm:negative} applies
since $J-2M>(k-1)/k+1$. This proves \eqref{eq:severalcos}.
\end{proof}

\subsection{Transmission due to a flat corner}\label{app:flatloop}
In \eqref{eq:flatloop} an insertion of the flat entry is necessary
to reach the last coordinate. A single insertion suffices for a
relative estimate.

\begin{proof}[Proof of Proposition~\ref{prop:flatloop}]
We first locate the change of leading block. We then calculate
the amplitude generated by the flat coupling and use it at exit.

\step{Step 1. Leading blocks}
The differences of the matrices have distinct diagonal entries
and the full cycle excludes any proper nonempty invariant set
of coordinates. The last perturbation is smooth and flat.
Write $\alpha=\eta=\e^{1/3}$.
In \eqref{eq:Fgeneral} the first three coordinates form the
diagonal block with corner $+1$. The other diagonal block is $2t$. Let $l(t)$ be the
largest root of $\prod_{i=1}^3(l-td_i)=1$. Then
$l>\max_{i\le3}td_i$ and $l'$ is a weighted average of the
first three slopes with positive weights $(l-td_i)^{-1}$.
Thus $l$ meets $2t$ transversely at the unique positive solution
of $(2t)(4t/3)(2t/3)=1$, namely $t_0$, and
$f_{\rm lim}:=\mathfrak a(F_{\rm lim})=\max(l,2t)$. In particular $\mathcal J>0$.

\step{Step 2. The flat coupling}
Use the normalization $-1+\alpha f_{\rm lim}(t)$ on the interval from
$-2$ to a fixed $v>b$ close to $b$. With the flat term omitted
the normalized propagator is polynomially bounded on all
subintervals. Indeed this holds in the first three coordinates
by Step~1 of the proof of Theorem~\ref{thm:negative} (constant
slopes, positive corner) and in the last by scalar comparison.
The upper off-diagonal block requires one integral with factor $1/\e$.
Restoring the flat term by variation of constants costs
$O(\e^{-M}\exp(-2D/\eta))$ for all terms with at least two
insertions combined, for some $M$. Write $\widehat V$ for the
full propagator with the normalization of this step.
In $e_4\T\widehat V(v,-2)e_1$ the term without insertions
vanishes and the term with one insertion is
\begin{equation}\label{eq:oneflat}
 \sigma\alpha\ce^{-D/\eta}
 \int_{-1/\alpha}^{(v+1)/\alpha}
       a_\eta(t)\exp\left(-\frac1\eta
                \int_{t_0}^t(2z-l(z))\dd z\right)\dd t ,
\end{equation}
where $a_\eta$ is the first component propagated from $e_1$
by the scaled three-dimensional equation with $l$ subtracted.
Step~1 of the proof of Theorem~\ref{thm:negative} gives
$a_\eta=O(1)$ uniformly. The inner integral is comparable to
$(t-t_0)^2$ since $0<l'<4/3$. Put
\[
 g_i=l-td_i,\qquad \Sigma=\sum_{i=1}^3 g_i^{-1},\qquad
 \mathcal E=\Sigma^{-1/2}(g_3/g_1)^{1/3}.
\]
By \eqref{eq:positivefactor} in Section~\ref{app:transport},
$\mathcal E(-\infty)=2^{1/6}$. For any fixed initial cut $u<-1$,
the first component of the transport to $t$ near $t_0$ is
$\mathcal E(t)/\mathcal E(-\infty)+O(\alpha^3)$ by the
$O(|t_u|^{-3})$ tail bound there. Thus
$a_\eta(t)=\mathcal E(t)/\mathcal E(-\infty)+O(\eta)$ near $t_0$,
where $g_i(t_0)=(2-d_i)t_0$.
In \eqref{eq:oneflat} the signed square root of twice the
inner integral gives a Gaussian variable. The linear Taylor term
is odd and the quadratic remainder contributes a relative $O(\eta)$.
Since $2-l'(t_0)=3/(t_0\Sigma(t_0))$, including the higher insertions gives
\begin{equation}\label{eq:flattest}
 e_4\T\widehat V(v,-2)e_1
 =\sigma C_*\sqrt\e\exp(-D/\eta)(1+O(\eta)).
\end{equation}
The estimate holds for any fixed cuts straddling $c=-1$ by
the left transport bound and Gaussian decay on the right.
In \eqref{eq:wnorm}, $A_*$ omits only the
flat term. Thus the additional factor in the test is $\exp(-I_\chi/\eta)$
as in \eqref{eq:renorm}. Since $I_\chi=o(1)$ and
$\eta\mathcal L=o(1)$, \eqref{eq:loss} gives $\mathfrak d_\e\to D$.

\step{Step 3. The first return}
For $x$ near $b$ the integral of $-1+\alpha f_{\rm lim}(t)$ is
$x^2+x-1+\alpha^2\mathcal J-9\e/8+O(\e^2)$.
Indeed, on the left $l(l-2t/3)(l-4t/3)=1$ with
$l=O(|t|^{-2})$. The excess vanishes on the far right and is
$9/(8t^2)+O(|t|^{-5})$ on the far left. In \eqref{eq:oneflat}
and \eqref{eq:flattest} take upper cut $x$ in place of $v$.
Lemma~\ref{lem:ends} restores the norm by multiplication by
$\norm{r_+(x)}(1+O(\e))$ up to an exponentially small error.
At entry the symmetric part is strictly negative definite
on a short fixed interval by diagonal dominance, for all small
$\e$. From there to any fixed point before $b$ the polynomial
bound and strict negativity of $S$ exclude a return. At a fixed
section just past $b$ the positive $S$ dominates the loss
$D/\eta$ in the exponent, so the first return tends to $b$.
Taking logarithms at that return gives $x_\ext-b=O(\e^{2/3})$,
then \eqref{eq:flatswitch} by Taylor expansion of $S$ at $b$.
The last component has sign $\sigma$ by \eqref{eq:flattest}.
\end{proof}
\section{Airy propagation and the phase of a homogeneous chain}\label{sec:airy}
We give uniform error bounds through the two turns of
Section~\ref{sec:signed}, evaluate the phase shift for
$F_\e=F_\circ$, and refine the transport when the gap persists.

\subsection{Transmission across two turning points}
To compute the cosine in \eqref{eq:fullneg}, we need the angle
to additive accuracy $o(1)$. We keep the full potential $Q$
when estimating the propagation.

\begin{lemma}\label{lem:air}
On a fixed interval $[l_0,r_0]$ let $Q$ be real with exactly two
simple zeros in the interior, negative between them and positive
outside. Allow $Q$ to vary in a compact family in $C^6$ with these
properties. Let $W$ propagate $(w,\eta w')\T$ for $\eta^2w''=Qw$,
normalized by $\exp(-\eta^{-1}\int\sqrt{Q_+})$ on each interval,
where $Q_+=\max(Q,0)$. Put
\[
 B(t)=(|Q(t)|+\eta^{2/3})^{-1/4},\qquad
 \Theta=\int_{l_0}^{r_0}\sqrt{(-Q)_+}\dd t .
\]
Uniformly for $l_0\le s\le t\le r_0$ we have
$\norm{W(t,s)}\le C B(t)B(s)$. Writing $q_l=\sqrt{Q(l_0)}$,
$q_r=\sqrt{Q(r_0)}$, we have
\begin{equation}\label{eq:air}
 W(r_0,l_0)=
 2\sqrt{q_l/q_r}\cos(\Theta/\eta)
 \binom{1}{q_r}\frac{(1,1/q_l)}{2}+O(\eta).
\end{equation}
\end{lemma}
\begin{proof}
We approximate through each zero and then multiply. The Airy
functions $\operatorname{Ai},\operatorname{Bi}$ solve $Y''(z)=zY(z)$
with Wronskian $1/\pi$ \cite[(9.2.7)]{Airy}.

\step{Step 1. One zero}
Split at the midpoint between the zeros. On each half, with zero $t_0$,
take $\zeta$ of the sign of $Q$ satisfying
\[
 \tfrac23|\zeta(t)|^{3/2}=\left|\int_{t_0}^t\sqrt{|Q(s)|}\dd s\right|.
\]
Then $\zeta(\zeta')^2=Q$. Factoring out $|t-t_0|^{3/2}$
in the integral gives uniform $C^4$ bounds and $|\zeta'|\ge c>0$.
Use the two functions
\[
 (w_A,w_B)=\sqrt{\pi}\,\eta^{-1/6}|\zeta'|^{-1/2}
   \big(\operatorname{Ai},\operatorname{Bi}\big)(\zeta/\eta^{2/3}),
\]
whose columns $(w,\eta w')\T$ have determinant $\sgn\zeta'$ and
solve the equation
with $Q$ replaced by $Q+\eta^2 R$, where
$R=(|\zeta'|^{-1/2})''/|\zeta'|^{-1/2}$ is uniformly bounded.

For $Q>0$ set $I=2\zeta^{3/2}/3$. Away from the zero the two columns,
up to $O(\eta)$ after removal of their exponentials, are
\[
 \tfrac12\ce^{-I/\eta}\binom{Q^{-1/4}}{-\sgn(\zeta')Q^{1/4}},
 \qquad \ce^{I/\eta}\binom{Q^{-1/4}}{\sgn(\zeta')Q^{1/4}} .
\]
For $Q<0$ set $\psi=2|\zeta|^{3/2}/(3\eta)+\pi/4$ and
$s_0=\sgn\zeta'$. Away from the zero the column matrix is
$M_{s_0}(\psi)+O(\eta)$, where
\begin{equation}\label{eq:airymatrix}
 M_{s_0}(\psi)=
 \begin{pmatrix}
 |Q|^{-1/4}\sin\psi& |Q|^{-1/4}\cos\psi\\
 -s_0|Q|^{1/4}\cos\psi& s_0|Q|^{1/4}\sin\psi
 \end{pmatrix}.
\end{equation}
These formulas follow by the chain rule from
\cite[(9.7.5)--(9.7.12)]{Airy}. The same asymptotics and boundedness
on compact argument sets give column bounds $C B(t)\ce^{\mp I(t)/\eta}$,
with $I=0$ on the oscillatory side. In the determinant formula
for propagation, $|I(t)-I(s)|\le\int_s^t\sqrt{Q_+}$ on each half.
Hence the normalized propagator $W_0$ of the two columns has the
claimed kernel bound.

\step{Step 2. Error and multiplication}
The first-order generator error is $O(\eta)$. In the integral
equation divided by $B(t)B(s)$ the Gronwall exponent is at most
$C\eta\int B^2=O(\eta)$ by simplicity of the zeros. Hence
$\norm{W-W_0}\le C\eta B(t)B(s)$ on each half. The estimates
compose at the midpoint where $B$ is bounded.

At $l_0$ the $w_A$ column ($\zeta'<0$) grows forward with
normalized initial coefficient $q_l^{1/2}(1,1/q_l)+O(\eta)$.
At $r_0$ only $w_B$ contributes to leading order.
Use \eqref{eq:airymatrix} at the midpoint with $s_0=-1$ on the
left, $+1$ on the right. The coefficient of the right $w_B$ in
the left $w_A$ is, up to $O(\eta)$,
\[
 e_2\T M_{+1}(\psi_r)^{-1}M_{-1}(\psi_l)e_1
       =\sin(\psi_l+\psi_r)=\cos(\Theta/\eta).
\]
Multiplying by the right column $q_r^{-1/2}(1,q_r)\T$ gives
\eqref{eq:air}, since the other endpoint exponentials are
uniformly small.
\end{proof}

\subsection{Evaluation of the complex transport}\label{app:transport}
The factor $2$ in \eqref{eq:cosshift} comes from the two
Airy connections. To determine the remaining constant we need
the phase of the transport up to each turning point.

\begin{proof}[Proof of Corollary~\ref{cor:constantphase}]
We continue the transport integral off the negative axis and then
identify its boundary value with the first variation of the two
real integrals in \eqref{eq:window}.

\step{Step 1. Transport on the slit plane}
For the root $l_G$ in Step~1 of the proof of
Lemma~\ref{lem:twoactions}, set
\[
 g_i=l_G-td_i(c),\quad \Sigma=\sum_i g_i^{-1},\quad
 f_i=\prod_{j<i}g_j,\quad \widehat f_i=(\Sigma g_i f_i)^{-1}.
\]
Since $\Sigma=p_t'(l_G)/G\ne0$, the cyclic equations give a
right column $f$ and dual $\widehat f$. Their transport $P_G$
in \eqref{eq:ptran} is invariant under $f\mapsto a f$,
$\widehat f\mapsto a^{-1}\widehat f$ for smooth nonzero $a$,
by integration of $a'/a$.
The limit $C(G)=\lim_{X,Y\to\infty}e_k\T P_G(Y,-X)e_1$
is holomorphic on the slit plane. Indeed, on the left the
product relation gives $f_i=O(|t|^{i-1-k})$ for $i>1$,
$\widehat f_i=O(|t|^{1-i})$ and $\widehat f_1=1+O(|t|^{-k})$.
The simple-root expansion after scaling by $|t|$ gives one more
inverse power on differentiation. Hence $\widehat f f'=O(|t|^{-k-1})$.
On the right the same product argument with column $f/f_k$ and
dual $f_k\widehat f$ gives this bound on the integrand. The tail
estimates are locally uniform even near the chosen negative $G$,
with truncation error $O(X^{-k}+Y^{-k})$.

For real $G>0$ let $h_i=\widehat f_i f_i$ and
$\xi_i=(i-(k+1)/2)/k$. With primes denoting $t$ derivatives,
\begin{equation}\label{eq:positivefactor}
 \mathcal E=\Sigma^{-1/2}\prod_i g_i^{\xi_i}
 \quad\text{satisfies}\quad \mathcal E'/\mathcal E=-\widehat f f'.
\end{equation} In fact $\prod_i g_i=G$ gives
$0=\sum_i g_i'/g_i$ and $t g_i'=g_i+t l_G'-l_G$.
Consequently $t g_i'/g_i=1-kh_i$, whence
\[
 t \widehat f f'=\sum_i(i-1)h_i-\frac k2\left(1-\sum_i h_i^2\right),
 \qquad t\Sigma'/\Sigma=-1+k\sum_i h_i^2 .
\]
These identities give the logarithmic derivative, including at
zero by continuity.

For $r=f/\norm f$ we therefore have
$-\ell r'=(\log(\norm f\mathcal E))'$. As $t\to-\infty$,
$g_{i+1}\sim |t|D_i^-$ and $g_1=G/\prod_{j>1}g_j$.
As $t\to+\infty$, $g_i\sim tD_i^+$ for $i<k$ and
$g_k=G/\prod_{j<k}g_j$. Thus $\norm f\sim1$ on the left and
$\norm f\sim f_k=G/g_k$ on the right. Substitution gives
\begin{align*}
 \lim_{t\to-\infty}\norm f\mathcal E&=
 G^{1/(2k)}\prod_{i=1}^{k-1}(D_i^-)^{i/k-1/2},\\
 \lim_{t\to+\infty}\norm f\mathcal E&=
 G^{1-1/(2k)}\prod_{i=1}^{k-1}(D_i^+)^{i/k-1/2}.
\end{align*}
Taking the ratio gives $C(G)=(G/|\omega|)^{1-1/k}C_+$.
For positive $\omega$ the finite-end error is
$O(\alpha^k)=O(\eta)$, proving the assertion in that case.
For negative $\omega$ the upper boundary value of $C(G)$ at
$\omega$ equals $C_+\exp(i\psi_k)$ by analytic continuation.

\step{Step 2. Passage to the real integrals}
On $[l_0,r_0]$ choose the smooth pair frame analytically in $G$
near $\omega$ by projection, with the same first coordinate as in
Construction~\ref{con:window}. Write
$a=a_0+\eta a_1+O(\eta^2)$, $b_0=b_{00}+\eta b_{01}+O(\eta^2)$,
$Q=Q_0+\eta Q_1+O(\eta^2)$ there. For the complex simple root
$l_G=a_0/2+\sqrt{Q_0}$, the following identity holds away from
the zeros of $Q_0$.
\begin{equation}\label{eq:complextransport}
 -\widehat f f'=\frac{a_1}2+\frac{Q_1}{2\sqrt{Q_0}}
                          -\frac{Q_0'}{4Q_0}.
\end{equation}
Indeed, insert $\exp(\eta^{-1}\int l_G)\varphi(f+\eta v)$
formally. At first order, left multiplication by $\widehat f$
gives $\varphi'/\varphi=-\widehat f f'$. The first reduced
coordinate after removal of the exponential is $\varphi+O(\eta)$
since the frame correction starts at order $\eta$. In the scalar
equation the coefficient of the unknown correction vanishes by
$l_G^2=a_0l_G+b_{00}$. Thus
$(2l_G-a_0)\varphi'/\varphi=-l_G'+a_1l_G+b_{01}$.
Substituting $Q_1=b_{01}+a_0a_1/2-a_0'/2$ gives
\eqref{eq:complextransport}, an identity of coefficients valid
without a uniform simple-root approximation.

As $G$ approaches $\omega$ vertically from above, $\sqrt{Q_0}$
tends to the positive root outside the turns and to $i\sqrt{-Q_0}$
between them. Indeed $\partial_G Q_0=2/p_t''(l)>0$ at each turn
by the double-root expansion. Thus $|Q_0|^{-1/2}$ is bounded by
a constant times the inverse square root of the distance to the
nearest turn. Both passages near zero are on the upper side, so
the net change of argument of $Q_0$ tends to zero. The integral of
$-Q_0'/(4Q_0)$ in \eqref{eq:complextransport} therefore gives
the factor $(Q_0(l_0)/Q_0(r_0))^{1/4}$ at the boundary. The real
and imaginary parts of the remaining integral are
\[
 \int\frac{a_1}2+\int_{Q_0>0}\frac{Q_1}{2\sqrt{Q_0}},
 \qquad -\int_{Q_0<0}\frac{Q_1}{2\sqrt{-Q_0}},
\]
with integration over $[l_0,r_0]$ at $G=\omega$.
These are the constant term of $\mathcal H_\e$ and the coefficient of
$\eta$ in $\Theta_\e$. The integrals of $\sqrt{(\pm Q)_+}$
are smooth in $\eta$ here. Near a simple zero use $Q$ as coordinate,
and differentiate the smooth Jacobian with the zero endpoint
fixed. Thus the remainders in $\mathcal H_\e,\Theta_\e$ are respectively
$O(\eta),O(\eta^2)$. The exterior factors are exactly the endpoint
conversions in \eqref{eq:windowcoef} with the first component
normalized to one. Their finite-section error is
$O(\alpha^k)=O(\eta)$ by Step~1. Consequently
\[
 \mathcal B_\e\exp(i(\Theta_\e-\Theta_0)/\eta)
              =C_+\exp(i\psi_k)+O(\eta).
\]
Taking the real part after multiplication by $2\exp(i\Theta_0/\eta)$
proves \eqref{eq:cosshift}.
\end{proof}

\subsection{Two corrections on a uniformly gapped interval}\label{app:corrected}
In the real gapped case the interval in $\tau$ still grows as
$\alpha^{-2}$. We bound the integrated effect of the error using
the variation of the eigenvector.

\begin{proof}[Proof of Proposition~\ref{prop:corrected}]
We first estimate the error of \eqref{eq:Jtransport} and then
evaluate its limit.

\step{Step 1. Accuracy in the scaled frame}
Use the smooth unit column of $H$ obtained by projecting
$r_0(\phi)$ and normalizing, with the corresponding dual.
By the angular extension in the proof of
Corollary~\ref{cor:windows} (Section~\ref{app:windows}), $H$ is
smooth in $\phi,x,\alpha$ on a compact set after shortening the
interval. Along the solution
\[
 \partial=\cos^3\phi\,\partial_\phi+\alpha\cos\phi\,\partial_x .
\]
Both coefficients have bounded integrals in $\tau$ by monotonicity.
They and their fixed-order derivatives are bounded and are
$O(\alpha^2)$ on fixed strips about the physical cuts where
$\cos\phi=O(\alpha)$. Hence $X_1,X_2$ and their derivatives are
bounded and $O(\alpha^2)$ there. Apply $\ell G^{-1}=-\ell$ in
\eqref{eq:Jtransport}. Differentiating $\ell r=1$ gives
$\ell X_1=0$, and differentiating this pairing gives $\ell X_2=0$.

For $\eta\partial Z=(H-\Lambda\Id)Z$ write $a=\ell Z$, $w=Z-Xa$.
Then $\ell w=0$ and
\begin{align*}
 \partial a&=((\partial\ell)X)a+(\partial\ell)w,\\
 \partial w&=(G/\eta-X(\partial\ell))w+
   \big((H-\Lambda\Id)X/\eta-\partial X-X((\partial\ell)X)\big)a .
\end{align*}
In $\partial w$ the coefficient of $a$ is $O(\eta^2)$ by
\eqref{eq:Jtransport}. Uniform stability of $G$ and
\eqref{eq:metric} give, for any initial $\tau_0$,
\[
 \norm{w(\tau)}\le C\ce^{-\xi(\tau-\tau_0)/\eta}\norm{w(\tau_0)}
               +C\eta^3\sup_{[\tau_0,\tau]}|a|.
\]
Since $\int\norm{\partial\ell}\dd\tau\le C$, integration gives
$\sup|a|\le C(|a(\tau_0)|+\sup\norm w)$, hence a uniform bound
on each subinterval. On the full interval the initial transient
contributes $O(\e)\norm{Z(t_u)}$ to $a$. Indeed $\partial\ell$
is $O(\alpha^2)$ on the first unit of $\tau$, $\eta\alpha^2=\e$,
and thereafter the transient is exponentially small. The remaining
error is $O(\eta^3)\norm{Z(t_u)}=O(\e)\norm{Z(t_u)}$ since $k\ge3$.
Also $X(t_v)=r(t_v)+O(\e)$. Thus the $(n_c,1)$ entry is
$B_\e^{\rm reg}+O(\e)$. Conjugation by $D_\alpha$ gives the
stated subinterval bound and multiplies this entry by
$\alpha^{k-1}$. Lemma~\ref{lem:ends} and \eqref{eq:duhamel}
restore the full matrix as in Step~3 of the proof of
Theorem~\ref{thm:negative}, now with relative error $O(\e)$.

\step{Step 2. The limiting transport}
Replacing $X$ by $r$ costs $O(\eta)=O(\alpha)$ in the exponent.
At the two angle endpoints the leading columns and rows are
signed coordinates for all $x,\alpha$ by \eqref{eq:graded}.
Thus the product of endpoint factors is $\sigma_0+O(\alpha)$.
Write
\[
 \int(\partial\ell)r\dd\tau
       =-\int\ell r_\phi\dd\phi-\int\ell r_x\dd x .
\]
We may replace $\ell$ by $\ell-r\T$ in both integrands since
$r$ has unit norm. At $\phi=\pm\pi/2$, $\ell-r\T=0$ and $r_x=0$.
Thus $\ell r_x=O(\cos^2\phi)$ and its integral is $O(\alpha)$
by $\dd x=\alpha\sec^2\phi\dd\phi$. The $x,\alpha$ derivatives of
$\ell r_\phi$ are $O(\cos\phi)$. Since $x-c=\alpha\tan\phi$,
freezing $x,\alpha$ at $c,0$ in the angle integral costs $O(\alpha)$.
Extending to the full angle interval gives \eqref{eq:corrected}.
For one positive corner the limiting transport was evaluated
in Step~1 of the proof of Corollary~\ref{cor:constantphase}.

For diagonal $D_0(c)$ and irreducible $\mathsf P\ge0$, shift the
matrix at each interior angle by a scalar to get $M\ge0$ with
positive diagonal. Then $M^{n_c}>0$ by connectivity. Maximize
$s$ with $Mv\ge sv$, $v\ge0$, $\sum v_i=1$, possible by
compactness and the column sum bound on $s$. Equality holds
in every component, since otherwise $M^{n_c}v$ after normalization
would allow larger $s$. Hence $v>0$. Scaling by $v$ gives row sums
$s$, so all eigenvalues have modulus at most $s$. For a real
eigenvector at $s$ a maximal component is a weighted average of
its neighbors with positive weights. Every such neighbor also
attains the maximum, hence all components agree by connectivity.
The powers of $M/s$ are bounded, excluding a Jordan chain.
Thus the leading line is simple and positive, with
$\sigma_0=1$ by continuity. Each row of $tD_0(c)+\mathsf P$
on its positive eigenvector gives a leading eigenvalue strictly
above the corresponding diagonal entry, so $\mathcal J>0$.
\end{proof}
\section{The connection on the square-root scale}\label{sec:criticalchain}

Under \eqref{eq:critweight} we remove the nonintegrable terms
at both ends of the scaled interval. One scalar on the whole
line then gives the first coefficient. At a cancellation we
continue the expansion to any prescribed finite order.

\subsection{The limiting equation and the two end exponents}
Assume Definition~\ref{def:levels}, $\xi=0$ and
\eqref{eq:critweight}. We allow $k=2$. Use the same initial frame
and the same reduction prescription as the order $J$ increases.
Set $h=\sqrt\e$, $t=(x-c)/h$, $b_{ij}=1+a_i-a_j$ and
$D_h=\diag(h^{a_i})$ as in \eqref{eq:grades}. After removing $\lambda_c$, the reduced equation is
\begin{equation}\label{eq:criteq}
 Z_t=F_h(t)Z,\qquad
 F_h=tD_0(x)+U(h,x)+
    \left[\sum_{m=1}^J h^{2m-b_{ij}}(\mathsf E_m)_{ij}(c+ht)\right]_{ij}.
\end{equation}
Here $F_0$ means the smooth extension to the spatial scale
$h=0$ on bounded intervals. The surviving terms in
the brackets are Taylor monomials of degree $b_{ij}-2m\ge0$.
Use $q_h(t)=\max\{td_1(x),td_{n_c}(x)\}$.

On each tail set $\varsigma=\sgn t$, $r=|t|$, $a=hr$,
$x=c+\varsigma a$. Use $j_*=1$ on the left, $j_*=n_c$ on the
right and $D_r^{\rm out}=\diag(r^{a_i-a_{j_*}})$ as in
\eqref{eq:tailframe}. After subtracting $q_h$ and changing frame
by $D_r^{\rm out}$, the generator for $\partial_t$ is $rH(a,z)$
with $z=r^{-2}$ and
\begin{equation}\label{eq:tailmatrix}
 \begin{aligned}
 H&=H_0+\sum_{m=1}^J z^m H_m,\qquad
 H_0=\varsigma(D_0(x)-d_{j_*}(x)\Id)+U(a,x),\\
 H_m&=\left[a^{2m-b_{ij}}(\mathsf E_m)_{ij}(x)\right]_{ij}
        -\mathbf1_{\{m=1\}}\varsigma\diag(a_i-a_{j_*}).
 \end{aligned}
\end{equation}
The diagonal correction in $H_1$ comes from differentiating
$D_r^{\rm out}$. All coefficients are smooth at $a=0$ by
\eqref{eq:critweight}. The simple eigenvalue zero of $H_0$ has a
uniformly stable complement. On the left let $l$ be dual to the
leading column $e_1$, on the right $p$ dual to $e_{n_c}\T$. Set
\[
 P_0=\Id-e_1(l-e_1\T)\quad\text{on the left},\qquad
 P_0=\Id+(p-e_{n_c})e_{n_c}\T\quad\text{on the right}.
\]
These smooth bounded changes with bounded inverses separate the
zero eigenvalue at index $j_*$, with
$(P_0^{-1}\partial_aP_0)_{j_*j_*}=0$. Put
\begin{equation}\label{eq:critnu}
 g_{1,\varsigma}(a)=(P_0^{-1}H_1P_0)_{j_*j_*},\qquad
 \nu_\varsigma=g_{1,\varsigma}(0).
\end{equation}
In this entry the derivative of $D_r^{\rm out}$ contributes zero.

Let $W_0$ propagate \eqref{eq:criteq} at $h=0$ after subtraction
of $q_0(t)$ everywhere and of $\nu_\varsigma/r$ for $r\ge1$.
For fixed sections $u<c<v$ in the interval of the reduction,
write $a_-=c-u$, $a_+=v-c$, and set
\begin{equation}\label{eq:critdata}
 \mathfrak C=\lim_{X,Y\to\infty} e_{n_c}\T W_0(Y,-X)e_1,\qquad
 G_h=\exp\left(\sum_{\varsigma=\pm1}
       \int_1^{a_\varsigma/h}\frac{g_{1,\varsigma}(hr)}r\dd r\right).
\end{equation}
At $\mathfrak C=0$ the order of the transfer depends on higher
derivatives of a scalar pairing across the bounded interval.

\begin{theorem}\label{thm:critical}
Assume Definition~\ref{def:levels} at $\xi=0$ with
\eqref{eq:critweight}, keeping the initial frame and reduction
prescription fixed as $J$ increases. The limit in \eqref{eq:critdata} exists with error
$O(X^{-2}+Y^{-2})$.
For fixed unperturbed data it is entire in the polynomial
coefficients contributed by the $\mathsf E_m$ to $F_0$. With
$\lambda_\e^*=\lambda$, \eqref{eq:poly} holds, and with $T_*$
from \eqref{eq:Jmap},
\begin{equation}\label{eq:critformula}
 V_\e(v,u)=h^{k-1}G_h(\mathfrak C T_*+O(h)),\qquad
 G_h\asymp h^{-\nu_--\nu_+}.
\end{equation}
Either $V_\e(v,u)=O(\e^M)$ for every $M$, or
\begin{equation}\label{eq:critorder}
 \begin{aligned}
 V_\e(v,u)&=\e^\beta
   \big((1+h\kappa+\e\mathcal L\gamma)C T_*+O(\e)\big),\\
 \beta&=(k-1+j-\nu_--\nu_+)/2,\qquad C\ne0 .
 \end{aligned}
\end{equation}
To determine $j$ we first fix an integer $Q\ge2$, put
$L_0=Q+2$ and choose $J$ as in Step~1. The subscript $L$ in
$b_L,C_L,G_L$ denotes this truncation at order $L_0$.
For $C_L$ in \eqref{eq:CL} we test $C_L^{(i)}(0)/i!$ in order
for $i=0,\ldots,Q-2$. The first nonzero term gives $j=i$ and
\eqref{eq:critlog} gives the corrections as in Step~4.
If none occurs we increase $Q$ and repeat. Vanishing for
arbitrarily large $Q$ implies flatness. In particular $j=0$ exactly when
$\mathfrak C\ne0$.
The estimates are uniform on compact sets of regular sections
straddling the crossing.
\end{theorem}

\begin{proof}
We isolate the terms in the tail exponents whose high derivatives
need not be integrable. We can then differentiate the propagation
between the two infinite ends to any required order.

\step{Step 1. Reduction on the tails}
Fix an integer $Q\ge2$ and put $L_0=Q+2$, $B_\nu=|\nu_-|+|\nu_+|$.
Use $J>4(k+L_0+B_\nu+1)$. Extend $H_0,H_m$ smoothly to $a\ge0$
on each side by composing with a smooth map into the original
domain, equal to the identity through the physical cut and constant
farther out. This preserves the gap. On the tail,
\[
 r^{-1}\partial_t=\varsigma z(a\partial_a-2z\partial_z)
\]
on functions of $a,z$. Construct $P=P_0+\sum_{m=1}^{L_0}z^m P_m$
and block diagonal $B=\sum_{m=0}^{L_0}z^m B_m$ from
\begin{equation}\label{eq:diagcrit}
 H P-\varsigma z(a\partial_a-2z\partial_z)P=P B+O(z^{L_0+1}).
\end{equation}
Here $B_0=P_0^{-1}H_0P_0$. At order $m\ge1$ let $F$ be the
coefficient in $P_0^{-1}$ times the residual in \eqref{eq:diagcrit}
(left side minus $P B$) with unknowns omitted. We solve
$[B_0,P_0^{-1}P_m]+F=B_m$ by taking $B_m$ equal to the block
diagonal of $F$, setting the diagonal blocks of $P_0^{-1}P_m$
to zero and using \eqref{eq:sylvester} off the diagonal.
The coefficients have bounded derivatives.
For $g_{m,\varsigma}=(B_m)_{j_*j_*}$ the case $m=1$ agrees with
\eqref{eq:critnu}, since $(P_0^{-1}\partial_a P_0)_{j_*j_*}=0$.

Choose a large fixed $R_0$ so $P$ is uniformly invertible for
$r\ge R_0$. In addition to $q_h$ subtract on these tails
\begin{equation}\label{eq:critren}
 b_L(t,h)=\sum_{m=1}^{L_0}r^{1-2m}g_{m,\varsigma}(hr).
\end{equation}
Set $b_L=0$ elsewhere. In $P$ coordinates on a tail the
normalized generator is
\begin{equation}\label{eq:crittail}
 \Lambda+\mathcal R,\quad
 \Lambda_{j_*j_*}=0,\quad
 \mathfrak a(\Lambda_{\rm comp})\le-\xi r,\quad
 \norm{\partial_h^m\mathcal R}\le C_m r^{m-2L_0-1}.
\end{equation}
Here $\Lambda=r B-b_L\Id$ is block diagonal with complementary
block $\Lambda_{\rm comp}$ and
$\norm{\partial_h^m\Lambda}\le C_m r^{m+1}$. These bounds follow
from \eqref{eq:diagcrit} and $\partial_h a=r$. At $h=0$ we can
choose $R_0$ uniformly on compact sets of complex coefficients of
the polynomial perturbation of $F_0$.

\step{Step 2. Differentiation at infinity}
On a tail interval of outer radius $R$, the block diagonal
propagator has $h$ derivatives of orders $m\le Q$ bounded by
$C_m R^m$. Indeed in time $\dd U=r\dd t$ the matrix
$\Lambda_{\rm comp}/r$ is uniformly stable with $U$ derivative
$O(r^{-2})$ since $a\partial_a$ of every extended coefficient
is bounded. For $R_0$ large, \eqref{eq:metric} gives decay
$C\exp(-\xi_1\Delta U)$. The $j$th derivative in $h$ of this
matrix is $O(r^j)$. Repeated variation of constants thus bounds
the $m$th derivative of the complementary propagator by
$C_m R^m(1+\Delta U)^m\exp(-\xi_1\Delta U)$. Its scalar
counterpart is the identity before differentiation.

In these coordinates propagate $e_1$ from $-\infty$ and the
test row $e_{n_c}\T$ back from $+\infty$ by iterated integration
in $\mathcal R$ about the block diagonal evolution.
The outermost unperturbed column or row is constant. For $l\ge1$
insertions all other intervals have outer radius at most the
largest integration radius. After $m\le Q$ differentiations the
sum of norms at this order is at most
\[
 \frac{C_Q^{\,l+1}(2l+1)^Q}{l!}
 \left(\int_{R_0}^\infty r^{Q-2L_0-1}\dd r\right)^l .
\]
Here a power of the largest radius is bounded by the product of
those powers. Summability gives $C^Q$ dependence up to $h=0$.
At $R\ge R_0$ the tests are $e_1+O(R^{-2L_0})$ and
$e_{n_c}\T+O(R^{-2L_0})$ by the undifferentiated bound.
Denote the column at $-R_0$ by $v_-$ and the row at $R_0$ by
$m_+$. Put $T_\pm=(D_r^{\rm out}P)(\pm R_0)$. If $W_h^c$ propagates
\eqref{eq:criteq} with $q_h$ removed from $-R_0$ to $R_0$, the scalar
\begin{equation}\label{eq:CL}
 C_L(h)=m_+ T_+^{-1} W_h^c T_- v_-
\end{equation}
is $C^Q$.

At $h=0$, $P^{-1}(D_r^{\rm out})^{-1}e_1=e_1+O(r^{-2})$ on the left and
$e_{n_c}\T D_r^{\rm out}P=e_{n_c}\T+O(r^{-2})$ on the right.
The propagators in the reduced coordinates are bounded by
\eqref{eq:crittail} and the series estimate. Put
$b_1(t,h)=g_{1,\varsigma}(hr)/r$ on $r\ge1$ and zero elsewhere.
Then $b_L-b_1=O(r^{-3})$ at infinity, so its omitted integrals
cost $O(X^{-2}+Y^{-2})$. Consequently
\[
 \mathfrak C=C_L(0)\exp\left(\int_\R(b_L-b_1)(t,0)\dd t\right)
\]
with the claimed convergence rate in \eqref{eq:critdata}.
The approximants in that limit are entire, including the
exponential of the linear functionals $\nu_\pm$. Convergence
is locally uniform in the complex coefficients.

\step{Step 3. The end tests}
On a physical tail the change of coordinates is $D_hD_r^{\rm out}P$.
The diagonal entries of $D_hD_r^{\rm out}$ are $a^{a_i}$ on
the left, $h^{k-1}a^{a_i-k+1}$ on the right. Both tail and central
changes are bounded with inverse $O(h^{1-k})$ and bounded conversions
between scaled frames at $R_0$. Restoring $b_L$ on any subinterval
costs at most $C h^{-B_\nu}$ since
$g_{1,\varsigma}(a)=\nu_\varsigma+O(a)$.
Thus \eqref{eq:poly} holds with $M=(k-1+B_\nu)/2$ for the truncated
group under \eqref{eq:phase}.

At $u$ convert the infinite incident column to the group by
$D_hD_r^{\rm out}P$. At $v$ convert the infinite row by the inverse and
multiply by $h^{k-1}$. By Step~2, $P=P_0+O(h^2)$ at these fixed
sections, and the tests become $e_1+O(h^2)$ and $e_{n_c}\T+O(h^2)$.
Their exact pairing through the normalized group propagator is
\[
 h^{k-1} G_L C_L(h),\qquad
 G_L=\exp\left(\int_{-a_-/h}^{a_+/h} b_L(t,h)\dd t\right).
\]
By Lemma~\ref{lem:ends} these changes of end tests cost a
relative $O(h^2)$ and an exponentially small absolute remainder,
since $e_1$ is the leading column at $u$ and $e_{n_c}\T$ the leading
row at $v$ for the unperturbed group. The reduction residual
costs $O(\e^{J-2M})$ by \eqref{eq:duhamel}. This proves the full
polynomial bound and
\begin{equation}\label{eq:critfull}
 V_\e(v,u)=h^{k-1}G_L\left(C_L(h)(T_*+O(h^2))+O(h^Q)\right),
\end{equation}
since $G_L\asymp h^{-\nu_--\nu_+}$ by the same integral estimate
as for the subinterval bound. The end changes in restoring the
separated group are $\Id+O(\e)$ in frame coordinates. Moreover
$G_L/G_h=\exp(\int_\R(b_L-b_1)(t,0)\dd t)(1+O(h))$.
Indeed $\partial_h(b_L-b_1)(t,h)=O(r^{-2})$ on the outer tails
and omission past the ends costs $O(h^2)$.
This proves \eqref{eq:critformula}.

\step{Step 4. Higher orders}
Expand the scalar integral in \eqref{eq:critren} to obtain
\begin{equation}\label{eq:critlog}
 \log G_L=(\nu_-+\nu_+)\log(1/h)+c_0+c_1 h+
         \tfrac14\sum_\varsigma g_{2,\varsigma}''(0)\e\mathcal L+O(\e).
\end{equation}
Here $c_0,c_1$ denote scalar coefficients of this integral.
For $m=1$ the contribution on each side is
\[
 \nu_\varsigma\log(a_\varsigma/(hR_0))+
 \int_{h R_0}^{a_\varsigma}
            (g_{1,\varsigma}(a)-\nu_\varsigma)\frac{\dd a}{a} .
\]
For $m\ge2$ integrate the constant and linear terms
$r^{1-2m}(g_{m,\varsigma}(0)+hr g_{m,\varsigma}'(0))$
from $R_0$ to infinity. Extending past $a_\varsigma/h$ costs
$O(h^2)$. At $m=2$ the quadratic term gives
$\tfrac12 h^2g_{2,\varsigma}''(0)\log(1/h)+O(h^2)$.
The integrated cubic remainder is $O(h^2)$, as is the integrated
quadratic remainder for $m>2$.

Write $C_i=C_L^{(i)}(0)/i!$ using \eqref{eq:CL}. If the first nonzero term occurs at
$j\le Q-2$, \eqref{eq:critfull} and \eqref{eq:critlog} give
\eqref{eq:critorder} with
\[
 C=\ce^{c_0}C_j,\qquad \kappa=c_1+C_{j+1}/C_j,\qquad
 \gamma=\tfrac14\sum_\varsigma g_{2,\varsigma}''(0).
\]
Otherwise \eqref{eq:critfull} is $O(h^{k-1-\nu_--\nu_++Q-1})$.
Increase $Q$ and repeat. A finite outcome is independent of the
extensions, $R_0$ and truncation orders by uniqueness of the four
coefficients in the operator expansion. If no finite order succeeds,
the bound gives flatness. At finite order the leading map has the
range and kernel of $T_*$, so in Theorem~\ref{thm:return} and
Corollary~\ref{cor:weak} we can use \eqref{eq:combined}.
\end{proof}

\subsection{Zeros at criticality and corners of higher order}
We complete the comparison with Theorem~\ref{thm:negative}
for a chain \eqref{eq:Jgroup}, $k\ge3$, with distinct ordered
real slopes and sole perturbation $\e^m\omega(x)e_ke_1\T$.
When $2m\ge k$ this term has order $h^{2m-k}$ in \eqref{eq:criteq}.
Let $\mathfrak C_k(w)$ be the limit in \eqref{eq:critdata} with
$F_0=t\diag(d_i(c))+N+w e_ke_1\T$ and $\nu_\pm=0$.
For even $k$ this gives the critical coefficient. For odd $k$
the equation is auxiliary, since a constant nonzero corner in
$F_0$ would require a half-integral power of $\e$.

\begin{proposition}\label{prop:critzeros}
We have
\begin{equation}\label{eq:critder}
 \mathfrak C_k(0)=0,\qquad
 \mathfrak C_k'(0)=\sqrt{2\pi/(d_k(c)-d_1(c))}.
\end{equation}
The coefficient is positive on $(0,\infty)$ and has infinitely many
sign-changing zeros on $(-\infty,0)$. If $2m=k$ and the full
equation in cyclic coordinates has constant slopes and just the
corner perturbation with constant $\omega$ at such a zero,
then $\norm{V_\e(v,u)}=O(\ce^{-c_0/\e})$ for some $c_0>0$.
For $2m>k$ and $\omega(c)\ne0$ we have, allowing variable slopes
and $\omega(x)$,
\begin{equation}\label{eq:weakchain}
 V_\e(v,u)=\e^{m-1/2}
 \left(\omega(c)\mathfrak C_k'(0) r_+(v)\ell_-(u)
                         +O(h^2+h^{2m-k})\right)
\end{equation}
in the cyclic coordinates, with $r_+(v),\ell_-(u)$ as in
\eqref{eq:Jmap}. With separated modes the formula, multiplied by
$R(v)$ on the left and $L(u)$ on the right, holds if the reduced group has just this perturbation through an
order $J$ satisfying also $J>2M+m+1$ with $M=(k-1)/2$.
\end{proposition}
\begin{proof}
We first vary the corner at zero, then at large negative values,
and finally compare finite and infinite sections at a zero.

\step{Step 1. The first derivative}
To include odd $k$, take
$F_h=t\diag(d_i(x))+N+z\omega(x)e_ke_1\T$ and subtract just
$q_h$. For $z$ in a compact complex set the normalized propagator
is uniformly bounded on all subintervals for small $h\ge0$.
Indeed for large $r=|t|$, $F_h/r$ has a diagonalizing matrix
$\Id+O(1/r)$ with $t$ derivative $O(r^{-2})$ by simplicity and
$hr=O(1)$. The characteristic polynomial
$\prod_i(\lambda-\varsigma d_i(x))-r^{-k}z\omega(x)$ of $F_h/r$ gives
eigenvalue corrections $O(r^{-k})$. Thus in $t$ the leading
diagonal rate after subtraction is $O(r^{-2})$ since $k\ge3$,
and the rest have real parts $\le-\xi r$. The frame derivative
and leading correction are integrable.
At $h=0$ lengthening the tails beyond $-X,Y$
changes the incident column at $-X$ and the test row at $Y$ from
$e_1,e_k\T$ by $O(1/X),O(1/Y)$ respectively. This follows by
the same integration, using the constant coordinate column and
row in diagonal coordinates. Thus $\mathfrak C_k$ exists locally
uniformly and is entire, taking $\omega=1$.

For the finite sections $-a_-/h,a_+/h$ write $W_h$ for this
normalized propagator. At $z=0$ an input along $e_1$ remains on
that line. After one insertion of $\omega e_ke_1\T$ its last
coordinate evolves by the diagonal rate. Thus
\[
 \left.\partial_z(e_k\T W_h e_1)\right|_{z=0}=
 \int_{-a_-/h}^{a_+/h}\omega(c+ht)
 \exp\left(-\int_0^t s(d_k-d_1)(c+hs)\dd s\right)\dd t .
\]
For $h=0$ and $\omega=1$ the Gaussian integral gives
\eqref{eq:critder} by local uniform convergence. For $h>0$ the
integral differs from $\omega(c)\mathfrak C_k'(0)$ by $O(h^2)$.
Indeed Taylor expansion under the integral has a first-order
odd term and second derivatives bounded by a polynomial times
$\ce^{-c_0t^2}$, with exponentially small tails for the first
two terms. Cauchy's estimate gives a scalar remainder $O(|z|^2)$
for $|z|\le1/2$. Taking $z=h^{2m-k}$ for $2m>k$ gives
\eqref{eq:weakchain} since $h^{k-1}z=\e^{m-1/2}$.
Here we used Lemma~\ref{lem:ends} after conjugation by $D_h$,
and \eqref{eq:duhamel} for the optional residual. For $w>0$
the series \eqref{eq:ordered} in the off-diagonal entries of
$F_0$ on finite intervals at unit scale has nonnegative terms.
The one-insertion term alone gives $w\mathfrak C_k'(0)>0$ in
the limit.

\step{Step 2. Large negative corner}
For $w=-R^k$ put $t=R s$ and write $Z=\diag(R^{i-1})\widetilde Z$.
The new equation has the form \eqref{eq:negF} with
$F_\e=F_\circ$ at $\omega=-1$, independent variable $s$ and
$\eta=R^{-2}$. Let $J_1$ be $J_+$ at $|\omega|=1$.
Changing the normalization from the diagonal maximum to the
actual spectral abscissa, apply Steps~1 and~2 of the proof of
Theorem~\ref{thm:negative} in Section~\ref{app:negative} and the
phase in Corollary~\ref{cor:constantphase}. This gives
\begin{equation}\label{eq:largecritical}
 \mathfrak C_k(-R^k)= R^{k-1}\ce^{R^2 J_1\cos(2\pi/k)}
 \big(2C_+\cos(R^2\Theta_0+\psi_k)+O(R^{-2})\big).
\end{equation}
Here $C_+,\Theta_0,\psi_k$ are as in Corollary~\ref{cor:constantphase}
at $\omega=-1$, using the two infinite exterior intervals.
Indeed the total variations of $r,\ell$ on the exterior intervals
stay bounded up to the angle endpoints $\pm\pi/2$. Hence the
estimate $P+O(\eta)$ from Section~\ref{app:negative}, Step~1,
is uniform as the outer sections recede. The exponent difference
converges by \eqref{eq:rotatedaction}.
Conjugation contributes $R^{k-1}$ to the entry.
Since $C_+,\Theta_0>0$, the signs alternate at successive
integer multiples of $\pi$ in the cosine argument for large $R$.
There is a sign-changing zero for each sufficiently large $j$ with
$R^2\Theta_0+\psi_k=(j+1/2)\pi+O(1/j)$ by comparison on either
side of the cosine zero. All zeros are isolated by
\eqref{eq:critder} and analyticity.

\step{Step 3. Finite sections at criticality}
For constant data and $2m=k$ the normalized scaled equation is
exactly the one defining $\mathfrak C_k(\omega)$. In the continued tail
calculation of Theorem~\ref{thm:critical} all data can be taken
independent of $a$. The pairing of the exact infinite end tests
through the finite interval is zero because $C_L(h)=C_L(0)=0$.
There is no truncation residual. Step~3 of the proof of
Theorem~\ref{thm:critical} converts the two tests to $e_1+O(h^2)$
and $e_k\T+O(h^2)$ at the physical sections. In \eqref{eq:endfilter}
their pairing with $r_+(v)\ell_-(u)$, including the directional
errors, is $1+O(h^2)$. Their zero transmission therefore leaves
only the exponential error of Lemma~\ref{lem:ends}.
\end{proof}

For example, take $k$ even, $k\ge4$, $a=-2$, $c=-1$,
$\lambda_c=-1$, $d_i=2(i-1)/(k-1)$ and input $e_1$.
The frozen entrance contracts along $e_1$, and the limiting
balance for the top rate is $b=(\sqrt5-1)/2$.
For $2m=k$ and constant $\omega$ at a negative zero of
$\mathfrak C_k$, there is no return through $b+d$ for some fixed
$d>0$. By linearity, Lemma~\ref{lem:entrycut} excludes a hit
on $(a,a_0]$ and Lemma~\ref{lem:middle} from $a_0$ to a fixed
regular section $u_T\in(c,b)$. Proposition~\ref{prop:critzeros}
gives $\ce^{-S(u_T)/\e}\norm{y(u_T)}=O(\ce^{-c_0/\e})$
for some $c_0>0$. By \eqref{eq:gapped} the same bound holds
through $b+d$ after normalization. Choose $d$ so $S(b+d)<c_0$.
For every nearby fixed $\omega$ with $\mathfrak C_k(\omega)\ne0$,
the limit is $b$ by \eqref{eq:critformula},
Theorem~\ref{thm:return}\textup{(3)} and linearity. For nonzero $\omega$ the family has
no common nonzero proper invariant subspace, by the distinct slopes
and the directed cycle. For $\omega=0$ and no other perturbation
this input stays on the first line forever.
\section{Estimates for nonlinear first contact}\label{app:contact}
For the nonlinear passage in Section~\ref{sec:feedback} we relate
the sign test at a first hit to the accumulated integral of
\eqref{eq:nidentity}.

\subsection{The radial derivative at a hit}\label{app:ncone}
The complementary space $\ker\ell_\e$ need not be orthogonal
to $r_\e$. Thus the sign of $m'$ alone need not decide the
sign of the radial derivative.

\begin{proof}[Proof of Lemma~\ref{lem:ncone}]
We first bound the complementary variables. To obtain the sign
of the radial derivative we then compute one more term in $z$.

\step{Step 1. Complementary variables}
Differentiation of \eqref{eq:nproject} gives the equations for
$j,z_1$ with $D_yN(jr_\e+z_1)$ in place of $N$. On the invariant
kernel of $\ell_\e$ the linear propagator has norm at most
$C\exp(-g(x-s)/\e)$ for some $g>0$. Indeed $\Pi_\e$ differs
in $C^1$ by $O(\e)$ from the complementary spectral projection,
and the complementary spectrum has negative real part at $b$.
Use \eqref{eq:metric} in a smooth frame of this kernel.

Initially $m=j=M$, $z=z_1=0$. While $m,j>0$ and
$\norm z\le m,\norm{z_1}\le j$ we have $m\le C\delta$ and
\[
 \e |(\log m)'|+\e |(\log j)'|
       \le 2|\lambda_*|+C\delta^p\le g/(2p+4)
\]
after the choices of $T_1,\delta$. In the forward integrals for
$z,z_1$ the sources are $O(m^{p+1})$ and $O(m^p j)$.
Transporting these upper bounds from $s$ to $x$ costs at most
$\exp(g(x-s)/(2\e))$ by the logarithmic inequalities. Thus
$\norm z\le C m^{p+1}$ and $\norm{z_1}\le C m^p j$. This improves
the two bounds by a fixed factor, and the logarithmic inequalities
exclude a zero. Expansion at $m r_\e$ and Euler's identity for
the homogeneous term give \eqref{eq:ncone}. In particular
$\partial_{\log d}\norm y=j(1+O(m^p))$.

\step{Step 2. The radial derivative}
Put $\Pi_0=\Id-r_0(b)\ell_0(b)$ and choose $Z_0$ in its range with
$A(b,0)Z_0=-\Pi_0N_{p+1}(b,r_0(b),0)$.
In the equation for $z$, the approximation $m^{p+1}\Pi_\e Z_0$
has residual bounded in norm by
$C(|x-b|+\e+m)m^{p+1}$ by \eqref{eq:ncone} and the $C^1$ bounds.
The residual lies in $\ker\ell_\e$ by the adjoint equation.
Integrating as in Step~1, using $|s-b|\le|x-b|+|x-s|$ and
one further factor of $m$ in the last term, gives
\[
 z=m^{p+1}\{\Pi_\e Z_0+O(|x-b|+\e+m)\}
\]
on $|t|\le T_1/2$. The initial discrepancy costs an exponentially
small multiple of $m^{p+1}$ there. Substitution in the equation
for $z$ bounds $\e z'$ by $C(|x-b|+\e+m)m^{p+1}$.
Since $r_\e$ is a unit vector, $r_\e\T r_\e'=0$. Differentiating
$\norm{mr_\e+z}$ now gives
\begin{equation}\label{eq:nradial}
 \e(\log\norm y)'=\lambda_*+
       (c+O(|x-b|+\e+m))m^p .
\end{equation}

For any fixed $0<T_0<T_1/2$, $M$ is exponentially small through
$X(-T_0)$. By \eqref{eq:ncone},
$|( (M/m)^p)'|\le C M^p/\e$ and $(M/m)^p=1$ initially.
Hence $m=M(1+O(\ce^{-\nu/\e}))$ there for some $\nu>0$,
and no return is possible. Now choose $T_0$ small enough that
$|\lambda_*|$ on $|t|\le T_0$ is less than
$|c|(\delta/2)^p/4$ for small $\e$. At a first hit $m\ge\delta/2$,
so \eqref{eq:nradial} excludes it if $c<0$ and proves
\eqref{eq:nhit} if $c>0$, with $X'$ bounded away from zero.
\end{proof}

\subsection{Integration to the first contact}\label{app:nmass}
The error in replacing $C(x)$ by $c$ in \eqref{eq:nidentity}
depends on the solution. We bound it using the decrease of $W$.

\begin{proof}[Proof of Theorem~\ref{thm:nmass}]
\step{(1)}
Up to a hit, $C(x)\ge c/2$ in \eqref{eq:nidentity}. On $t<-Bl/2$
we have $\alpha t^n\le-|\alpha|(Bl/2)^n$. Thus for large fixed
$B$ this tail contributes $O(\e^2)$ to $\int|W'|$ by the choice
of $l$, and $M=o(1)$ there. There is no hit through $-Bl/2$.
Increasing $B$ gives any fixed power of $\e$ in the integral.
For even $n$ the same tail bound holds on $t>Bl/2$ up to a hit.

On $|t|\le Bl$ up to a hit, $W>0$ gives
$\e^{-1}\int_{X(-Bl)}^{X(t)} M^p\dd x\le K_1$. Since
$|\lambda_*|\le K_2 l^{n-1}$, for $t\ge-Bl/2$ the values of
$M$ on the preceding $x$ interval of length $\e/l^{n-1}$ are
comparable to $M(X(t))$. This interval fits since $\e/l^n\to0$,
so $M\le K_3 l^\theta$. Using $m\le K_4\delta$, $m=MW^{-1/p}$
and $W'<0$, we bound the $O(m)$ contribution to \eqref{eq:nidentity} by
\[
 \frac{K_5}\e\int m M^p\dd x
 \le K_6\int_0^2\min\{K_4\delta,K_3 l^\theta W^{-1/p}\}\dd W
 \le K_7 E .
\]
Substituting $x=X(t)$ with $X'=1+O(l)$ and $R_\e(t)=1+O(l)$ gives
\begin{equation}\label{eq:nacc}
 W(X(t))=1-GJ(t/w)+O(E)
       \quad (|t|\le Bl,\ \text{up to first return}).
\end{equation}
The substitution has relative error $O(l)$ in a bounded integral.
At a hit in this interval $W=O(l^{n-1})$ by $m\ge\delta/2$.

For odd $n$, $GJ(Bl/w)>2$ for large fixed $B$ and small $\e$
by integration over $[Bl/(2w),Bl/w]$. For even $n$,
$G(J_\infty-J(Bl/w))=O(\e^2)$ by the tail estimate.
If the upper bound in \eqref{eq:nacc} is strictly negative,
a hit must precede that point. If $GJ_\infty\le1-\kappa$, then
$W\ge\kappa/2$ by \eqref{eq:nacc} and the right tail bound, so
$M=o(1)$ precludes a hit.

In the return ranges $GJ(t_\ext/w)=1+O(E)$.
As $s\to-\infty$, or $s\to+\infty$ for odd $n$,
\[
 J(s)=\frac{\ce^{p\alpha s^n}}{np|\alpha||s|^{n-1}}
             (1+O(|s|^{-n})).
\]
Indeed differentiating the leading term gives the integrand times
$1+O(|s|^{-n})$. For the positive limit integrate from $s/2$,
where the preceding integral is exponentially smaller.
This gives \eqref{eq:nmills}. In the same ranges
$J'/J\asymp 1+|s|^{n-1}$, and on compact intervals it is bounded
away from zero. For even $n$ the margin $\kappa$ bounds the two
scaled arguments from above. Integrating the logarithmic
derivative first gives $|t_\ext/w-s|=O(E)$ and then the error in
\eqref{eq:nroot}.

\step{(2)}
For even $n$ vary $d$ in $|\e\log d|\le\omega_\e+2\e\mathcal L$.
Part (1) applies with this enlarged bound, which still tends to
zero. In particular $\e^2$ gives no hit and $\e^{-2}$ gives a hit
before $b$. For fixed $0\le t\le T_0$, the heights giving a hit
through $X(t)$ form a relatively closed set. Indeed one can extend
the field smoothly beyond the tube by a cutoff and take the maximum
norm through $X(t)$. A boundary height must give its first hit
precisely at $X(t)$ by transversality. Conversely at any such hit,
\eqref{eq:nhit} and the implicit function theorem give a smooth
first hitting time with strictly negative height derivative.
The hit remains first locally by compactness away from the hit.
Thus every boundary is crossed from no hit to hit as $d$ increases.
There is a unique threshold $d_t$, smooth with $d_t'<0$.

The thresholds are between fixed positive multiples of
$\e^{(1-1/n)/p}$ by applying (1) to a small and a large fixed $G$.
Hence $E=O(E_0)$ there. If the hit is after $Bl$, the right tail
of \eqref{eq:nidentity} is $O(\e^2)$ in absolute value, and
$W$ at the hit is $O(\e^2)$ by increasing $B$. Thus
$GJ(t/w)=1+O(E_0)$ for the entire stated range, proving
\eqref{eq:ntune}. If $GJ_\infty\to1$, \eqref{eq:nacc} precludes
a hit through every fixed multiple of $w$ since $J(s)<J_\infty$
for finite $s$.
\end{proof}

\subsection{A fixed input on opposite sides of the threshold}\label{app:flatcontact}
Both systems below have the same linear passage. Their terminal
quadratic terms differ by an exponentially small amount.

\begin{proof}[Proof of Proposition~\ref{prop:flatcontact}]
Take $\dot x=\e$. Let $\chi$ be smooth nonnegative nonincreasing
on $[-2,v]$, zero from $-3/2$ on, with integral one. Set
\[
 \lambda_2=-2x-\tfrac92\chi(x),\qquad \lambda_1=\lambda_2-(x+1).
\]
Let $B,C,\psi$ be smooth with values in $[0,1]$, supported respectively
in $|x+1|<1/4$, $-2/3<x<-1/2$, $|x|<1/4$.
Take $B=1$ for $|x+1|\le1/8$, $\psi=1$ for $|x|\le1/8$ and
$C$ positive somewhere. Consider
\begin{align*}
 \e y_1'&=\lambda_1 y_1+\e C y_2,\\
 \e y_2'&=\lambda_2 y_2+\frac{\e B}{\delta\pi\sqrt2}\,y_1
                 +\gamma_\pm\psi y_2^2,\qquad
 \gamma_\pm=1\pm\ce^{-\rho/\e}.
\end{align*}
Both couplings act on the orbit. Any common invariant line for
the linear matrices must be a coordinate line off the supports,
and neither is invariant throughout.
On $[-2,-3/2]$, $\int_{-2}^x\chi\ge2(x+2)$ by monotonicity,
so $S(x)\le-4(x+2)$ and there is no return.
Thereafter $S(x)=-x^2-(x+1)_-^2/2$. Up to the support of $\psi$
the normalized solution is bounded by Construction~\ref{con:ordered}
since the change-of-mode coefficients are bounded and the losses
nonnegative. Thus the crossing at $-1$ precedes any return.

After the support of $B$ the linear second coordinate is
$L_\e\ce^{-x^2/\e}$, where direct integration gives
\[
 L_\e=\frac1{\pi\sqrt2}\int B(s)\ce^{-(s+1)^2/(2\e)}\dd s
     =\sqrt{\e/\pi}(1+O(\ce^{-c_0/\e}))
\]
for some $c_0>0$. Though $C$ couples back into $y_1$,
$S(-1/2)<0$ and the normalized bound give exponential smallness
of $y_1(-1/2)$. Thereafter $y_1$ evolves independently with rate
$-3x-1$. Its integral from $-1/2$ to $0$ is negative, so $y_1$
remains exponentially small near zero. For $x\ge-1/4$,
$y_2$ equals
\[
 \frac{L_\e\ce^{-x^2/\e}}{1-\gamma_\pm L_\e
      \e^{-1}\int_{-1/4}^x\psi(s)\ce^{-s^2/\e}\dd s}
\]
while the denominator is positive. This excludes any return
through $-v$. For $R=\delta/2,\delta$ the first hit of $y_2=R$
occurs when $P_R$ first reaches one, where
\begin{equation}\label{eq:PR}
 P_R(x)=\frac{L_\e}R\ce^{-x^2/\e}
         +\frac{\gamma_\pm L_\e}{\e}
              \int_{-1/4}^x\psi(s)\ce^{-s^2/\e}\dd s .
\end{equation}
On $[-v,v]$ this is strictly increasing, since the derivative has
the sign of $\gamma_\pm-2x/R$ for $v<\delta/8$.
For $x\in[\sqrt\rho/2,v]$ the right Gaussian tail gives
\[
 P_R(x)-1=\pm\ce^{-\rho/\e}
   +L_\e\ce^{-x^2/\e}\left(\frac1R-
                      \frac{\gamma_\pm}{2x}(1+O(\e))\right)
   +O(\ce^{-c_1/\e}),
\]
where $c_1>v^2$ for $v$ small, by the fixed supports and plateaus.
The parentheses are bounded above by a strictly negative constant.
The minus sign precludes even $\delta/2$ through $v$. With the
plus sign both levels are reached in this interval and taking
logarithms gives \eqref{eq:flathit} for both. They bracket the
first hit by the norm, which proves the assertion.
\end{proof}
\section{Comparison with the nonzero equilibrium branch}\label{app:late}

The variation of the hitting height in \eqref{eq:logder} and
the clock in Corollary~\ref{cor:nclock} both involve the orbit
near the nonzero equilibrium branch.

\subsection{The invariant graph and its variation}\label{app:graph}
The graph reduction needs only a finite number of derivatives,
chosen in terms of the first nonlinear degree $p+1$.

\begin{proof}[Proof of Lemma~\ref{lem:graph}]
We construct the graph with the slow variable and parameter as
center coordinates, then estimate the two errors transverse to it.

\step{Step 1. Construction}
In fast time adjoin $\dot x=\e$, $\dot\e=0$. At $(b,0,0)$
the center space comprises $x,\e$ and $\R r_0(b)$. The remaining
eigenvalues have negative real parts. In constant center and
stable coordinates write the linear parts as $B,H$ and the
remainders as $P,Q$. Extend in $\e$ by Taylor polynomials if
necessary, to any prescribed finite order. A smooth cutoff on the
quadratic and higher terms gives arbitrarily small Lipschitz
constants and bounded derivatives. For center value $a$ at zero
solve on $s\le0$
\[
 Z_c(s)=\ce^{Bs}a+\int_0^s\ce^{B(s-r)}P(Z(r))\dd r,\qquad
 Z_s(s)=\int_{-\infty}^s\ce^{H(s-r)}Q(Z(r))\dd r.
\]
For any fixed integer $k\ge p+10$, choose $\nu>0$ so small that
$\norm{\ce^{Hs}}\le C\ce^{-2(k+1)\nu s}$ for $s\ge0$.
The two integral operators on the source terms are bounded in
each norm $\norm Z_j=\sup_{s\le0}\ce^{j\nu s}\norm{Z(s)}$,
$1\le j\le k+1$, since $\ce^{Bs}$ grows at most linearly.
Thus the equations contract in all these norms for a common cutoff.

The solution is Lipschitz in $a$ in the first norm.
The formal variation of order $j$ is bounded in norm $j$, by
induction. Its linear equation has contraction part given by
$D(P,Q)$ in the integrals, and the remaining products have
orders summing to $j$. For pointwise products,
$\norm{UV}_{i+j}\le\norm U_i\norm V_j$ by multiplication of
the weights. Subtracting at two values of $a$ gives Lipschitz
continuity of this variation in norm $j+1$
by the same product rule. The difference quotient of the
variation of order $j-1$ converges to that of order $j$ in norm
$j+1$. Indeed Taylor remainders after subtracting the first
variation have two factors of the increment in norm one, or one
factor and a difference of a lower variation, and the linear
contraction is absorbed. For a difference quotient of a lower
variation use the induction hypothesis, which also costs at
most one extra index. This proves $C^k$ dependence at time zero.
Uniqueness under translation gives local invariance. Every orbit
remaining in the neighborhood for all negative time belongs to
the graph. Indeed it lies in the first weighted space and the
initial term in the stable equation tends to zero as the initial
time tends to $-\infty$. The graph contains $y=0$ since the full
past with $y=0$, $x(s)=x(0)+\e s$ solves the cutoff equations
and belongs to the same space.

Reparametrize by $x,\e,m$ using the implicit function theorem
and the expansion of $\ell_\e$. The limiting graph at fixed $x$
is invariant for the frozen system. Its tangent at $m=0$ is
the simple leading line by continuity. In the complementary
space the coefficients of $m^j$, $2\le j\le p$, vanish successively
by invariance, since $j\lambda$ is separated from the complementary
spectrum. This gives the asserted expansion of $Y_0$.
Division of $Y_\e$ by $m$ costs one derivative. Taylor expansion
of $N$ in $y$ gives degree $p+1$ monomials times smooth functions.
In $C_\e$ we can therefore replace each linear factor by a component
of $Y_\e/m$. The expansion of $\ell_\e$ in fixed $C^j$ norms,
implicit reparametrization and Taylor expansion of the graph in
$\e$ give the asserted expansions. With $k\ge p+10$ we retain
at least three derivatives after division and two parameter
derivatives.

\step{Step 2. Tracking the graph}
Put $D_0=y-Y_\e(x,m)$, $D_1=\partial_{\log d}D_0$.
Both lie in $\ker\ell_\e$. Invariance gives
\[
 \e D_0'=A D_0+(\Id-\partial_m Y_\e\,\ell_\e)
                      \big(N(x,y,\e)-N(x,Y_\e,\e)\big).
\]
The added term is $O(m^p\norm{D_0})$ and its variation is
$O(m^p\norm{D_1}+m^{p-1}j\norm{D_0})$. Initially
$D_0=O(m)$ and $D_1=O(j)$. Dividing by $m,j$, respectively,
leaves a contracting linear equation on the complementary space
by Step~1 of the proof of Lemma~\ref{lem:ncone}. The diagonal shifts
$\e(\log m)'$, $\e(\log j)'$ cost less than half the gap, and
the remaining coefficients are $O(\delta^p)$. Variation of
constants gives the first two estimates in \eqref{eq:graphtrack}.
The projected equations thus give
\[
 \e m'/m=f_\e/m+O(m^p\ce^{-\xi(x-x_-)/\e}),\qquad
 \e j'/j=\partial_m f_\e+O(m^p\ce^{-\xi(x-x_-)/\e}).
\]
Both errors are exponentially small uniformly, since $m$ is
exponentially small on a fixed initial interval. Subtracting
$(p+1)$ times the first identity from the second and adding
$p\lambda_*$ proves the last line of \eqref{eq:graphtrack}.
\end{proof}

\subsection{The derivative of the hitting height}\label{app:heightder}
Fix the hit at $x_t$ and evaluate $m=\ell_\e y$,
$j=\ell_\e\partial_{\log d}y$ at $d=d_t$. Even if $m-m_*$
is large at the hit, the integrated effect of this difference
on the variation can be computed to $o(1)$.

\begin{proof}[Proof of Theorem~\ref{thm:late}]
After removing the leading amplitude dependence in
\eqref{eq:graphtrack} we integrate the difference of the rates
$h_0$ along the solution and the branch. The order $O(m^{p+1})$
of $h_0$ gives an integrable bound through $b$.

\step{Step 1. Comparison with the branch}
By \eqref{eq:graphtrack} and the hit condition,
$m(x_t)=m_\delta(x_t)+O(\e)$. We claim
\begin{equation}\label{eq:lowerstar}
 m(x)\ge c_1 m_*(x)\quad (b\le x\le x_t),\qquad
 m(x)\ge c_2 w^\theta\quad (|x-b|\le w,\ x\le x_t).
\end{equation}
Indeed $M\asymp w^\theta$ on the latter interval by
\eqref{eq:ntune}, and $m\ge M$ by \eqref{eq:nidentity}.
For $x-b\ge w$, $|\lambda|\ge c_3 w^{n-1}\gg\e$.
At $m=c_1m_*$ with $c_1$ small, \eqref{eq:ncone} gives $m'<0$.
A solution below this increasing barrier could never reach
the final value.

The sign of $f_0(x,m)$ agrees with that of $m-m_*$ for $m>0$
away from equality. From \eqref{eq:graphtrack},
\begin{equation}\label{eq:latebranch}
 \int_{x_-}^{x_t}(m^p+m_*^p)|m-m_*|\dd x
       \le C\int_{x_-}^{x_t}|f_0(x,m)|\dd x\le C'\e .
\end{equation}
For the first inequality use $\partial_m(m^p C_0)\asymp m^{p-1}$
and \eqref{eq:lowerstar} on the right, and $\lambda\ge0$ on
the left. For the second integrate
$\e\sgn(m-m_*)m'=|f_0|+O(\e)$, using the absolute continuity
and bounded variation of $m_*$. In particular $m-m_*\to0$
in $L^{p+1}$ on the interval considered.

\step{Step 2. Division by the frozen field}
For $m>0$ set
\begin{equation}\label{eq:gquot}
 a(x,m)=\frac{h_0(x,m)-h_0(x,m_*)}{f_0(x,m)},\qquad
 U(x,m)=\int_{m_*(x)}^m a(x,r)\dd r .
\end{equation}
Use the continuous quotient at $m=m_*>0$ and set $a(x,0)=0$
for $x<b$. On $m>0$, $m\ge c_1m_*$, we show that $a$ is bounded,
$U$ extends continuously across $b$, and $|U_x|$ at fixed upper
endpoint has an integrable bound independent of $m$.

For $x<b$ the quotient is
$m^p\partial_m C_0/(\lambda+m^p C_0)$, so
$|a_x|\le C(1+|\lambda'|/(\lambda+m^p))$.
The integral in $m$ on a fixed bounded positive interval is
$O(1+|x-b|^{\theta-1}(1+|\log|x-b||))$, by splitting at
$m=\lambda^{1/p}$. For $x>b$, put $q=m_*/m\in[0,1/c_1]$.
The quotient becomes
\[
 \frac{\partial_m C_0(x,m)-q^{p+1}\partial_m C_0(x,qm)}
      {C_0(x,m)-q^p C_0(x,qm)} .
\]
After dividing both differences by $1-q$ the denominator is
bounded away from zero, by positivity of $C_0(x,0)$ and smallness
of $m$. The expression has bounded first derivatives as a
function of $x,m,q$. Thus $|a_x|\le C(1+|m_*'|/m)$ at fixed $m$.
Integration from $m_*$ to $m$, with the lower endpoint term
included, gives the same integrable bound on $U_x$ as on the
left. For fixed positive $m$, the two limiting quotients agree
at $b$, and boundedness gives continuity of $U$ also at $(b,0)$.

\step{Step 3. The prefactor}
With $f_1,h_1$ the coefficients of $\e$ in the expansions of
\eqref{eq:graphfield}, define
\begin{align}
 L(t)={}&U(x_t,m_\delta(x_t))\notag\\
 &+\int_b^{x_t}
 \big\{h_1(x,m_*)+a(x,m_*)(m_*'-f_1(x,m_*))\big\}\dd x,
 \notag\\
 B(t)={}&
 \frac{X'(t) f_0(x_t,m_\delta(x_t))}
      {p c\,m_\delta(x_t)^{p+1}}
 \exp\left(p\int_b^{x_t}\mathfrak c(x)\dd x-L(t)\right).
 \label{eq:latefactor}
\end{align}
The functions are continuous and $B>0$. At $t=0$ the integral
defining $U$ is $\log(C_0(b,m_\delta(b))/c)$, giving $B(0)=1/p$.
We claim uniformly in $t$ that
\begin{equation}\label{eq:lateorderone}
 \frac1\e\int_{x_-}^{x_t}\big(h_\e(x,m)-h_0(x,m_*)\big)\dd x
              =L(t)+o(1).
\end{equation}
Indeed by Step~2 and \eqref{eq:graphtrack} the left side equals
\[
 \left[U(x,m(x))\right]_{x_-}^{x_t}
   +\int_{x_-}^{x_t}(-U_x+h_1-a f_1)(x,m(x))\dd x+O(\e).
\]
The chain rule holds on each side of $b$ with matching boundary
terms. The initial $U$ tends to zero. Replacing $m$ by $m_*$
in the integral costs $o(1)$ uniformly. Indeed, on any sequence
pass to a subsequence on which $t$ converges. Extend $m$ by
$m_*$ beyond $x_t$. By \eqref{eq:latebranch} a further subsequence
converges almost everywhere. Apply the bounds of Step~2 with
the indicator of $[x_-,x_t]$ and continuity at $m=m_*$ away
from $b$. The new integrand vanishes for $x<b$. For $x>b$,
$-U_x(x,m_*)=a(x,m_*)m_*'$, giving \eqref{eq:lateorderone}.

Initially $m=j=M$. By \eqref{eq:starbranch} the integral of
$h_0(x,m_*)$ up to $x_t$ is $I(t)+p S(x_t)$. Integration of
\eqref{eq:graphtrack} therefore gives
\begin{equation}\label{eq:jmr}
 j(x_t)=\frac{m_\delta(x_t)^{p+1}}{M(x_t)^p}
 \exp\left(\frac{I(t)+pS(x_t)}\e+L(t)+o(1)\right).
\end{equation}
Implicit differentiation of the hit condition gives
\[
 -\frac{\dd\log d_t}{\dd t}=
 \frac{X'(t)}{\e j(x_t)}
      (f_0(x_t,m_\delta(x_t))+O(\e)).
\]
The velocity and variation of the radius share the factor
$\partial_m\norm{Y_0}$, bounded away from zero, by
$\mathcal F_x(Y_0)=\partial_mY_0 f_0$ and \eqref{eq:graphtrack}.
Substituting \eqref{eq:jmr}, \eqref{eq:ray} with $d_t$ and
\eqref{eq:ntune} cancels $S(x_t)$, proving \eqref{eq:logder}.

\step{Step 4. Inversion}
Integrate \eqref{eq:logder} from $t$ to $T_0$. The error stays
relative by positivity. Since $I'(s)\asymp s^{n-1}$,
$I(s)-I(t)\asymp s^n-t^n$ for $s>t\ge0$.
The integral of $\exp(-(I(s)-I(t))/\e)$ up to $T_0$ is comparable
to $a_t=\min\{w(1+t/w)^{1-n},T_0-t\}$. For the lower bound
restrict to $0\le s-t\le a_t$. For the upper bound use the
length and $s^n-t^n\ge\max\{(s-t)^n,t^{n-1}(s-t)\}$.
Since $J(0)\le J(t/w)\le J_\infty$ and $\Delta(t)$ is bounded
by \eqref{eq:ntune}, this proves \eqref{eq:lateouter}.
For $d_{T_0}<d\le d_0$, \eqref{eq:lateinner} gives
$\log(d/d_{T_0})=(1+o(1))A_\e(t_\ext)$. Thus
$A_\e(\hat t)/A_\e(t_\ext)=1+o(1)$, even if $\hat t=0$ by
clipping, since then $A_\e(t_\ext)\le A_\e(0)<\log(d/d_{T_0})$.
Now $-(\log A_\e)'(t)\asymp 1/a_t$ for $t<T_0$, and
$a_t\asymp a_{t_\ext}$ within distance $a_{t_\ext}/2$
of $t_\ext$. Integration over the segment joining $t_\ext$
and $\hat t$ gives $o(1)$, so $|\hat t-t_\ext|=o(a_{t_\ext})$.

For fixed $0<s<T_0$, \eqref{eq:lateouter} gives
$-\e\log\Delta(s)\to I(s)$. Thus $h_*<I(s)$ implies
$t_\ext<s$ eventually, while $h_*>I(s)$ implies $t_\ext>s$,
by strict decrease of $\Delta(t)$. Letting $s$ vary proves
\eqref{eq:lateexit}, including $h_*=I(T_0)$ and $+\infty$.
When $h_*=0$, $t_\ext\to0$ and $t_\ext/w\to\infty$ by
Theorem~\ref{thm:nmass}(2). The logarithm of the prefactor in
\eqref{eq:lateouter} is then $o(t_\ext^n/\e)$.
\end{proof}

\subsection{The time spent near the branch}\label{app:clock}
The displacement off the nonzero branch can contribute to the
clock even for a prescribed hit. We distinguish the degrees $p+1$
by integrability at the hit on scale $w$.

\begin{proof}[Proof of Corollary~\ref{cor:nclock}]
We first estimate the state and time from the amplitude, then
compute the corrections for $p=1$ and $p>1$.

\step{Step 1. The exit and the coarse bound}
At the hit \eqref{eq:graphtrack} and
$\partial_m\norm{Y_0}=1+O(m^p)$ give the state estimate.
In particular, if $t_\ext\to t_*\ge0$ the limiting state is the
first hit on the positive outgoing frozen orbit. On the graph
at $X(t_*)$ it approaches zero for $t_*=0$, or the positive
equilibrium for $t_*>0$, in backward time. Indeed the scalar
field there is positive between the equilibrium and $m_\delta$,
and every orbit remaining in the small neighborhood throughout
its past lies on the graph by Step~1 of the proof of
Lemma~\ref{lem:graph}. A positive limiting delay occurs only
for even $n$.

Recall $q=l+\max(t_\ext,0)$ with $w,l,\theta$ from \eqref{eq:nmass}.
Before $t=-Bl$ the integral of $m$ is smaller than any prescribed
power upon increasing $B$, by \eqref{eq:nidentity}. From there to
the hit the length is $O(q)$. Integrating the equation for
$\log(m/M)$ gives
$\int m^p\dd x\le C(\e+\e|\log d|+q^n)=O(q^n)$.
H\"older's inequality and \eqref{eq:ncone} imply
$\int\norm y\dd x=O(q^{1+\theta})$, proving \eqref{eq:ngtime}.

\step{Step 2. Quadratic feedback}
For both remaining assertions write
\[
 P_\e(x,m)=k(x,Y_\e(x,m),\e)-k(x,0,\e).
\]
Up to an exponentially small error, $\e(T_\ext-T(x_-)-T_*)$
is the integral of $P_\e(x,m)-P_0(x,m_*)$ from $x_-$ to $x_t$
by \eqref{eq:graphtrack} and initial smallness. Let $p=1$ and put
\[
 Q(x)=k_r(x)/C_0(x,0),\qquad
 g_\e(x,m)=P_\e(x,m)-Q(x)m C_\e(x,m).
\]
Write $g_\e=g_0+\e g_1+O(\e^2)$. Here $g_0$ is $m^2$ times a
$C^2$ function and $g_1(x,0)=0$. Thus the quotient and integration
in Section~\ref{app:heightder}, Steps~2--3 up to
\eqref{eq:lateorderone}, apply to $g_\e$. To obtain $L_g$,
replace $h_0,h_1$ by $g_0,g_1$ in $a,U,L$ of \eqref{eq:gquot}
and \eqref{eq:latefactor}. Keep $f_0$ in the denominator and
$f_1$ in the integral since the trajectory is unchanged.

For the remaining integral set
\[
 A(x)=\log(m/M)+\mathbf 1_{\{x>b\}}S(x)/\e .
\]
It is continuous, initially zero, and
$\e A'=m C_\e(x,m)-m_* C_0(x,m_*)+O(\ce^{-\xi/\e})$
off $b$, by \eqref{eq:graphtrack}. On the left, $A\to0$ in $L^1$.
Indeed the decreasing $W$ at $X(-w)$ is bounded below by a positive
constant by \eqref{eq:nacc} and \eqref{eq:ntune} since $J(-1)<J(0)$.
Before $X(-w)$ use bounded convergence. On the remaining length
$O(w)$, $|\log(m/M)|=O(\mathcal L)$.
On the right $A=\log m-\log(\delta d_t)-\log R_\e$.
The integral of $|\log m-\log m_*|$ tends to zero by
\eqref{eq:lowerstar}, \eqref{eq:latebranch} and domination by
$C(1+|\log(x-b)|)$. Integrating $Q A'$ by parts therefore gives
\begin{equation}\label{eq:clockconstant}
 \begin{aligned}
 T_\ext-T(x_-)-T_*={}&L_g(t)-Q(b)\log(\delta d_t)
       +Q(x_t)\left(\log m_\delta(x_t)-\int_b^{x_t}\mathfrak c\right)\\
    &-\int_b^{x_t}Q'(x)
          \left(\log m_*(x)-\int_b^x\mathfrak c\right)\dd x+o(1).
 \end{aligned}
\end{equation}
All errors are uniform as in Section~\ref{app:heightder}, Step~3.
Using \eqref{eq:ntune} in \eqref{eq:clockconstant} gives
\eqref{eq:clocklatep}, and one may use the leading term of
\eqref{eq:ntune} also for the $o(1)$ formula.

\step{Step 3. Higher degree}
Let $p>1$. Since $\e=o(w^{1+\theta})$ we may replace $P_\e$
by $P_0$. At $x=X(ws)$ for fixed $s<\tau$,
\[
 m/w^\theta\to V_\tau(s),\qquad
 m_*/w^\theta\to(n|\alpha|/c)^{1/p}s_+^\theta
\]
by \eqref{eq:nacc}, \eqref{eq:ntune} and \eqref{eq:starbranch}.
This gives the pointwise limit in \eqref{eq:clocklatehigher}.
For $s\le-1$, $W$ is bounded below as in Step~2, so
$m/w^\theta\le C\ce^{\alpha s^n}$. On bounded intervals
up to a bounded $t/w$, integrating \eqref{eq:nidentity} back
from the hit gives $W(X(ws))\ge c_4(t/w-s)$ since $M\asymp w^\theta$
there. The resulting bound $C(t/w-s)^{-1/p}$ is uniformly integrable
at the moving endpoint. If $t/w\to\infty$, then $W(X(ws))$ stays
bounded away from zero on compact sets by \eqref{eq:nacc},
\eqref{eq:ntune} and $J(s)<J_\infty$.

For $x\ge b+A w$ with $A\ge1$, both $m,m_*$ are bounded below
by $c_5(Aw)^\theta$ by \eqref{eq:lowerstar}. On this portion
through the hit we have
\[
 \int |m-m_*|\dd x\le C\int |f_0(x,m)|m^{-p}\dd x
                    \le C'\e (Aw)^{-\theta(p-1)} .
\]
The first inequality follows from $\partial_m(m^p C_0)\asymp m^{p-1}$.
For the second use $\e m'=f_0+O(\e m)$ and integrate
$\sgn(m-m_*)m^{-p}m'$ using the increasing primitive
$m^{1-p}/(1-p)$. The boundary terms and the variation of this
primitive at $m_*$ are $O((Aw)^{-\theta(p-1)})$.
The last bound on the integral is $C'w^{1+\theta}A^{-\theta(p-1)}$.
These estimates control both tails, including for $\tau=\infty$,
and prove absolute convergence and \eqref{eq:clocklatehigher}.
\end{proof}
\subsection{Evaluation at a prescribed hit}\label{app:shoot}
For the comparison following \eqref{eq:numbranch}, $I(t)/\e$
reaches $9645.67$. We compute the logarithm of the variation
to avoid forming a factor of order $10^{-4189}$. Set $s=x/w$,
$u=w f$, $z=w^2 g$, $\mathsf L=\log f$,
$\mathsf Q=\log(\partial_{\log d} \mathsf L)$ and
$R=\ce^{-\mathsf Q}\partial_{\log d}g$. At fixed $x$ the derivatives
are with respect to the incident height. In the variable $s$,
\[
 \begin{aligned}
 \mathsf L'&=-2s+f+0.8wg,& wg'&=f^2-g,\\
 \mathsf Q'&=f+0.8wR,& wR'&=2f^2-R-wR\mathsf Q'.
 \end{aligned}
\]
We impose $g=\mathsf Q=R=0$ at $s=x_-/w$ and
$u^2+z^2=\delta^2$ at $s=t/w$. Thus
$d=w\exp(\mathsf L(x_-/w)+(x_-/w)^2)/\delta$. At the right endpoint
put $V=\frac12\partial_x(u^2+z^2)$ along the solution.
Implicit differentiation gives
\[
 A=-\e\log(-\partial_t\log d_t)
 =\e\left(\mathsf Q+\log\frac{u^2+zw^2R}{V}\right).
\]
The scaled variation is $wJ(t/w)\exp((I-A)/\e)$. For $k=1+u$
the excess time is $\int_{x_-/w}^{t/w} f\dd s-\e^{-1}\int_0^t u_*\dd x$.
We use three-point Gauss quadrature on each collocation cell
for the first integral. Since the clock coefficient $Q(x)$ of
Section~\ref{app:clock}, Step~2, equals one and $\mathfrak c=0$,
the prediction from \eqref{eq:clockconstant} is
$\log(m_\delta(t)/(\delta d_t))+L_g(t)$. We use $d_t$ from
collocation, without substituting the leading term of \eqref{eq:ntune}.

For $I(t)$ and the unscaled baseline $\int_0^t u_*\dd x$ we
used SciPy 1.18.0 adaptive quadrature (\texttt{quad}) with
absolute tolerance $10^{-14}$ and default relative tolerance
$1.49\cdot10^{-8}$. For the two branch integrals in $L$ and $L_g$
of \eqref{eq:latefactor} and Section~\ref{app:clock}, Step~2,
we set both tolerances to $10^{-13}$.

For the outgoing terms $U_h=U$ in \eqref{eq:gquot} and its clock
analogue $U_g$, write the frozen graph at $t$ as $z=Z(u)$.
Then $h_0=0.8(uZ'-Z)$ and $g_0=-0.8Z$. We integrate the
differences from their equilibrium values in frozen fast time
up to the circle. Put $m=u_*(t)$, $v=Z'(m)$, $q=Z''(m)$.
At $u=m+r_0$ we initialize $(Z(u)-Z(m))/r_0$ by $v+qr_0/2$
and $Z'(u)$ by $v+qr_0$. For $(U_h,U_g)$ we start with the
linear term $0.8r_0(mq,-v)/\Lambda_*(t)$.

At $w=1/1600$ we used binary64 cubic collocation with relative
residual tolerances $2\cdot10^{-8}$ and $10^{-8}$. Uniform meshes
augmented geometrically near the hit gave final grids of $6516$
and $7613$ nodes, respectively. We paired these runs with DOP853
on the outgoing orbit at $(r_0,\mathrm{rtol})=(10^{-9},10^{-12})$
and $(10^{-10},2\cdot10^{-13})$, with absolute tolerance
$10^{-3}\mathrm{rtol}$. At 13 significant digits the two values
of $I$ agree, as do the two values of $A$. At this precision the
absolute changes in the scaled variation, $B$, excess time and
clock prediction were $9.07\cdot10^{-11}$, $10^{-13}$,
$1.4\cdot10^{-11}$ and $1.75\cdot10^{-10}$, respectively.
\section{Finite enclosures for first hits and cancellations}\label{app:checks}

For fixed parameters, integer comparisons enclose linear first
hits and a transfer zero, a nonlinear return with its clock,
a scalar contact and a frequency interval of nonreturn.
All decimal inputs and bounds in this appendix are exact rationals.

\subsection{Linear systems with a change of leading mode}
We enclose seven first hits and a parameter at which the outgoing
coordinate of \eqref{eq:triple} vanishes. At this parameter we
use both end conditions to exclude an earlier hit.

\begin{proposition}\label{prop:signcert}
Let $m=1/\e$. In the first four rows below take
\[
 A=-\Id+(x+1)\diag\left(2(i-1)/(k-1)\right)_{i=1}^k
                   +N-\e e_k e_1\T,\qquad y(-2)=e_1 ,
\]
with the upper shift $N$. In rows five and six use \eqref{eq:complexpair}
with $B=C=1$. In the last row take \eqref{eq:rot} with
$n=18$ and $\delta=1$ in the coordinates $Y=R\T y$.
The strict bounds below enclose first return to the unit sphere.
The sign is that of $y_k$ in the chains and of $Y_{18}$ in the
rotation example. Step counts include the final step across
each bracket.
\[
\begin{array}{crrrcr}
 \text{case}&m&\text{lower bound}&\text{upper bound}&\text{sign}&\text{steps}\\
 k=3&80&0.6519440312&0.6519440313&-&341\\
 k=4&80&0.6358731511&0.6358731512&-&339\\
 k=5&80&0.5988402016&0.5988402017&-&334\\
 k=5&64&0.5988904605&0.5988904606&+&334\\
 \nu=3/2&64&2.6986730540&2.6986730541&&731\\
 \nu=9/4&64&3.0272413391&3.0272413392&&773\\
 n=18&40&-0.4253197182&-0.4253197181&+&206
\end{array}
\]
In \eqref{eq:triple} set $m=128$, $v=0.64$, $\delta=1$ and
$B_{21}=B_{32}=B_{13}=1$, $B_{31}=B_{23}=-1$, $B_{12}=-2$.
There is exactly one $d$ with
\[
 d_l=0.0932737814<d<0.0932737815=d_r,\qquad D=0.
\]
There is no return through $v$ for this $d$.
\end{proposition}
\begin{proof}
We bound the error of a polynomial on each step and give the
integer comparisons at the cuts. For the triple we also
control variation in the merger parameter and estimate the
solution subject to a vanishing terminal projection.

\step{Step 1. A residual bound}
Write $y'=M(x)y$, with constant off-diagonal entries and affine
diagonal. For the complex rows remove the common rotation
$\exp(i(x+3)/\e)$ and split into real and imaginary parts.
For \eqref{eq:triple} divide by $\exp(mS_d)$ before integration.
Each new diagonal entry is $m$ times the difference between
the original rate and the maximum. Split steps at their meetings.

On a step $[x,x+h]$ write $H(t)=h M(x+ht)=H_0+H_1t+H_2t^2$,
$H_2=0$. At scale $D_0=10^a$ approximate $D_0 y(x+ht)$
by the integer polynomial $P(t)=\sum_{j=0}^N C_jt^j$.
Starting with the current center $C_0$ compute componentwise
$C_{j+1}=\lfloor [t^j](HP)/(j+1)\rfloor$. For dimension $n$,
\[
 \norm{P'-HP}\le E=\lceil\sqrt n\rceil
 \left(\frac{N(N+1)}2+
       \left\lceil\sum_{j=N}^{N+2}\norm{[t^j](HP)}_\infty\right\rceil\right)
\]
on $[0,1]$, by bounding rounding and the remaining coefficients
separately. Bound the largest eigenvalue of the symmetric part by
\[
 \mu=\max_i\left(
 (H_0)_{ii}+\sum_{j=1}^2\max(0,(H_j)_{ii})+
                 \tfrac12\sum_{l\ne i}|(H_0)_{il}+(H_0)_{li}|
 \right).
\]
Use $B_0=(1-\mu/32)^{-32}$, $Q=\max(1,B_0)$, checking $\mu<32$.
If $\norm{D_0 y(x)-C_0}\le e$, the error from $P$ on the whole
step is at most $e_*=\lceil Q(e+E)\rceil$, and at the endpoint
it is at most $\lceil B_0 e+Q E\rceil$. Indeed the homogeneous
growth over length $s$ is bounded by $\exp(s\mu)$ in step time.
Apply variation of constants and $\exp(\mu)\le B_0$. Update the
center to $P(1)$, starting from the exact input.

\step{Step 2. Integer tests}
Take $(a,N,h_{\max}^{-1})=(220,175,128)$.
Use maximal steps shortened to reach the indicated cuts.
For the seven first hits use $-1$ and the bracket endpoints as cuts.
Up to $-1$ the symmetric part is strictly negative. For the
complex pair the upper bound is $-m+1$, and for the rotating
system it is $-m$ by skew-symmetry of $B$. For the real chain, $x\le-1$ gives
\begin{equation}\label{eq:chaincontract}
\begin{aligned}
 -2y\T A y
 &\ge 2\sum_{j=1}^k y_j^2-2\sum_{j<k}y_jy_{j+1}+2y_ky_1/m\\
 &=\sum_{j<k}(y_j-y_{j+1})^2
   +(1-1/m)(y_1^2+y_k^2)+(y_1+y_k)^2/m .
\end{aligned}
\end{equation}
Equivalently the two endpoint terms sum to
$(1+1/m)(y_1^2+y_k^2)-(y_1-y_k)^2/m$.
The sum of squares in \eqref{eq:chaincontract} is positive
for $m>1$ and $y\ne0$.
From $-1$ to the lower endpoint we halve a proposed step until
\[
 \sum_i\left(\sum_{j=0}^N |(C_j)_i|+e_*\right)^2<D_0^2 .
\]
Restart each step with the maximal allowed length.
On the last step $e_*<10^{-32}D_0$,
the endpoint center $c=P(1)$ and radius $e'$ satisfy
$\sum_i (|c_i|-e')_+^2>D_0^2$,
and for the reported signs $\sigma$,
$\sigma(C_0)_n>\sum_{j=1}^N|(C_j)_n|+e_*$,
where $n$ is the dimension of the system being tested.
This proves the first seven assertions.

For \eqref{eq:triple} use the cuts $-1-d,-1+d,v$ and the
normalization at the current $d$. At each of $d_l,d_r$ there are
$339$ steps. For $10^{15}D$, the terminal center and radius give
the bounds $[-63690,-63689]$ at $d_l$ and $[55416,55417]$ at $d_r$.

\step{Step 3. Uniqueness and exclusion of an earlier hit}
Divide by $\exp(mS_{d_l})$ throughout the parameter bracket and
write $F(d)$ for the resulting final projection. Then
$F(d)=D\exp(m(S_d(v)-S_{d_l}(v)))$. The multiplier is between
$1/2$ and $2$ because the change of rate is at most $|d-d_l|$.
With this fixed normalization the symmetric part is bounded above by
$1/2+m|d-d_l|$, since the largest eigenvalue of $(B+B\T)/2$
is $1/2$. The derivative of the generator in $d$ has norm $m$
and the second derivative vanishes. Two applications of variation
of constants therefore give
\[
 |F''|\le\exp(1.33)(2.64m)^2<5\cdot10^5 .
\]
A stationary point would imply
$|F(d_r)-F(d_l)|\le5\cdot10^5(d_r-d_l)^2$,
contrary to the endpoint bounds. Thus the sign change is unique.

At the zero use the original unnormalized solution. Up to $-1$
it contracts since all diagonal rates are at most $-1+d$.
For $-1\le x\le u=0.55$ we have $S_d(x)<-0.13$ by integration,
so $\norm y\le\exp(1.33-0.13m)$. On $[u,v]$ divide by
$\exp(0.9m(x-u))$. Denote the supremum norms of the remaining
third component and its complement by $Z$ and $W$. After division,
the third diagonal is at least $m$ and the complementary symmetric
part is bounded above by $-0.15m+1/2$. Both couplings have norm
$\sqrt2$. Integration backwards from zero for the third component
and forwards for the complement gives
\[
 Z\le\sqrt2 W/m,\qquad
 W\le\norm{y(u)}+\sqrt2 Z/(0.15m-1/2).
\]
It follows that $Z+W\le 2\norm{y(u)}$. The norm is still below
one upon restoring the exponential, since $0.9(v-u)=0.081$.
\end{proof}

\subsection{Slow displacement and elapsed time}
In \eqref{eq:nonex} the elapsed time depends on the trajectory
inside the tube. We enclose this integral together with the slow
displacement.

\begin{proposition}\label{prop:clockcert}
In \eqref{eq:nonex} with $\e=1/40$, $a=-2$ and $\delta=1/4$,
the first return satisfies
\begin{equation}\label{eq:clockcert}
 \begin{aligned}
 0.64703097837&<x_\ext<0.64703097838,\\
 108.652428711&<T_\ext<108.652428713,\\
 0.04419578951&<z_\ext/\e<0.04419578958.
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Write $m=40$, $Y=R\T y$, $W=mz$, $J=T-(m+1)(x-a)$,
and $V=(Y,W,J)$. We first bound the defect and its growth
on a step, then enclose the first hit by a cone estimate.
The equation $V'=\mathcal F(x,V)$ reads
\[
 Y'=(m\Lambda+B)Y+(W-m\norm Y^2)Y,\qquad
 W'=m\norm Y^2,\qquad J'=W+m\norm Y^2 ,
\]
with $\Lambda=\diag(-1,x,2x+1)$ and $B$ as in \eqref{eq:rot}
at $n=3$. Initially $V=(1/4,0,0,0,0)\T$.

\step{Step 1. A polynomial on a step}
Take $D=10^{90}$ and degree $N=100$. With $x$ the left endpoint
of a step of length $h$, approximate $V(x+ht)$ by
$P(t)=D^{-1}\sum_{j=0}^N C_j t^j$ on $0\le t\le1$. Begin with
an integer $C_0$ and integer $e\ge0$ satisfying
$\norm{D V(x)-C_0}_\infty\le e$, initially with $e=0$. Compute
\[
 C_{j+1}=\left\lfloor\frac{Dh}{j+1}
     [t^j]\mathcal F(x+ht,P(t))\right\rfloor,\qquad 0\le j<N ,
\]
where only coefficients through $j$ enter the right side.
For $r\ge1$ set
\[
 U_i(r)=D^{-1}\sum_{j=0}^N |(C_j)_i|r^j,\qquad
 U(r)=\max_{1\le i\le3} U_i(r),\qquad Z(r)=U_4(r).
\]
Use $r=5$, $u=U(r)$, $w=Z(r)$ and
$d=\max(1,|x|,|2x+1|)+2hr$. Put
\begin{align*}
 H&=\max\{(md+2+w+3mu^2)u,w+3mu^2\},\\
 E&=N(N+1)/2+\lceil DhH/r^N\rceil .
\end{align*}
Then $\norm{P'-h\mathcal F(x+ht,P)}_\infty\le E/D$.
The rounding error at degree $j<N$ is at most $(j+1)/D$.
The sum of absolute coefficients weighted by $r^j$ is submultiplicative
and bounded by $H$ for each component of $\mathcal F(x+ht,P)$.
Terms of degree at least $N$ therefore contribute at most $hH/r^N$.

\step{Step 2. Propagation of the error}
Let $u_0=U(1)+10^{-8}$, $w_0=Z(1)+10^{-8}$ and put
\[
 L=\left\lceil\max\left\{m\max(-1,2(x+h)+1)+2+w_0+4mu_0^2+u_0,
                                      1+6mu_0\right\}\right\rceil.
\]
Within infinity distance $10^{-8}$ of $P(t)$ the Jacobian
$\mathsf A=\mathcal F_V(x+ht,V)$ satisfies
$\max_i(\mathsf A_{ii}+\sum_{j\ne i}|\mathsf A_{ij}|)\le L$.
Indeed the derivative of the cubic term is
$-m\norm Y^2\Id-2mYY\T$ and in a fast row there are only two
other fast coordinates. For
$f(t)=\norm{V(x+ht)-P(t)}_\infty$, taking a component attaining the
maximum and integrating the derivative along the segment between
the two states gives the upper right derivative bound
$D^+ f\le hLf+E/D$.
Hence the updated center and error are
\[
 \sum_{j=0}^N C_j,\qquad
 e_{\rm new}=\left\lceil(e+E)(1-hL/8)^{-8}\right\rceil .
\]
Indeed for $hL<8$ the last factor bounds $\exp(hL)$. Whenever
$e_{\rm new}<10^{-8}D$, continuation gives
$f(t)\le e_{\rm new}/D$ on the whole step.

\step{Step 3. First hit and time}
Take steps of $1/200$, shortened to reach $-1$, $x_0=0.55$
and the two $x$ bounds in \eqref{eq:clockcert} in order.
The 531 steps satisfy $hL<8$, $e_{\rm new}<10^{-8}D$, with
final $e_{\rm new}<10^{-18}D$. Up to $-1$ and before a first
return we have $W\le m/16$ and $\Lambda\le-\Id$, so the radius
decreases. From $-1$ to $x_0$ the integer comparisons give
$\sum_{i=1}^3(U_i(1)+e_{\rm new}/D)^2<1/16$ on every step.
At $x_0$ they give $Y_3>0$, $\norm{(Y_1,Y_2)}<Y_3$.
Write $(x_l,x_r),(T_l,T_r),(W_l,W_r)$ for the three brackets
in \eqref{eq:clockcert}. Using each updated center divided by
$D$ with componentwise error $e_{\rm new}/D$ gives
\[
 \begin{array}{lll}
 \norm{Y(x_l)}<1/4, & T(x_l)>T_l, & W(x_l)>W_l,\\
 \norm{Y(x_r)}>1/4, & T(x_r)<T_r, & W(x_r)<W_r .
 \end{array}
\]

The ratio $r_*=\norm{(Y_1,Y_2)}/Y_3$ at $r_*=1$ satisfies
$\e r_*'\le-(x+1)+2\e<0$ for $x\ge x_0$, since the common
scalar terms cancel. Thus $r_*<1$ persists and $Y_3$ stays positive
by uniqueness. At every hit after $x_0$,
\[
 \tfrac12\e(\norm Y^2)'\ge (x-\delta^2)\delta^2>0
\]
by $\Lambda$ and $W\ge0$. Hence the bracket contains the first hit.
Both $T$ and $W$ increase, which proves the other two bounds.
\end{proof}

\subsection{A nonlinear contact}
To illustrate the threshold in Theorem~\ref{thm:nmass}, take
$\e y'=-2xy+y^2$, $\e=10^{-4}$,
$y(-0.1)=\delta d\ce^{-100}$ with $\delta=1/5$.
The solution does not reach $\delta$ through $0.04$ at
$d=0.0282094791$. At $d=0.0282094800$ the first hit satisfies
\[
 0.03772392214<x_\ext<0.03772392215 .
\]
Indeed for $s=100x$, solving for $1/y$ gives the test
\[
 d\left(\ce^{-s^2}+20\int_{-10}^s \ce^{-r^2}\dd r\right)=1 .
\]
The left side increases strictly through $s=4$. For $u\ge0$ the
Taylor polynomials for $\ce^{-u}$ of degrees $400$ and $401$
give upper and lower bounds by the sign of the remainder.
The rational upper bound is below one at $s=4$ for the smaller
$d$ and at the lower bracket endpoint for the larger $d$.
At the upper endpoint the lower bound exceeds one.

\subsection{A frequency interval of width below \texorpdfstring{$10^{-36}$}{10 to the power minus 36}}\label{app:frequencyinterval}
We give a rational check inside the cancellation region of
Corollary~\ref{cor:complexzeros}. The parameter interval is so
small that rounding either parameter to machine precision can
remove the phenomenon.

\begin{proposition}\label{prop:tinyinterval}
In \eqref{eq:complexpair} put $B=C=1$ and use the exact decimals
\[
 \begin{aligned}
 \e&=0.0416416249505671324657747277204661272480,\\
 \nu&=2.0778239982616605442733281086936524655384+10^{-36}t .
 \end{aligned}
\]
For $-1\le t\le1$ there is no return through $4$ exactly on an
open interval $(t_-,t_+)$ with
\[
 \begin{aligned}
 -0.3060526353&<t_-<-0.3060526352,\\
  0.3062431213&<t_+<0.3062431214 .
 \end{aligned}
\]
At $t=1$ the first return satisfies $3.9876602074<x_\ext<3.9876602075$.
\end{proposition}
\begin{proof}
Write $m=1/\e\in(24,25)$ and $Y(t)=(u,v)(4)$ after removal of
the common rotation as in Step~1 of the proof of
Proposition~\ref{prop:signcert}.
For any $t$ in the stated range the propagator from $s$ to $x$ has norm at most
$\exp(m(S(x)-S(s))+x-s)$ with $S$ as in \eqref{eq:pairphase}.
This excludes a return through $2$, since $S=-(x+3)$ up to
$-1$ and $S\le-1/2$ from there to $2$. At a first hit
$|u|\le\exp(-5m)+1/m<1/20$ by integration of the first equation.
Subsequently $|u/v|<1/10$, since at this boundary the derivative
of the ratio in modulus is at most $1+1/100-m(1+x)/10<0$.
In the cone the norm increases strictly. Thus return through
$4$ is equivalent to $\norm{Y(t)}\ge1$.

For the six terminal samples we use the integer polynomial and
error propagation of Step~1 of the proof of
Proposition~\ref{prop:signcert}, with the settings
$(a,N,h_{\max}^{-1})=(220,175,128)$ of Step~2. Each sample takes
$896$ steps from $-3$ to $4$. At the four bracket endpoints
for $t_-,t_+$ in increasing order $t_1,\ldots,t_4$ we obtain
\[
 \big(\sgn(\norm{Y(t_i)}-1)\big)_{i=1}^4=(+,-,-,+).
\]
Also $\norm{Y(0)}<10^{-3}$ and $3<\norm{Y(1)}<4$.
For the separate first-hit enclosure at $t=1$ we use the cuts
and whole-step exclusion of Step~2 of the proof of
Proposition~\ref{prop:signcert}. Its $896$ steps include the
last one across the bracket for $x_\ext$.

To pass from the six samples to an interval, the generator has
$t$ derivative of norm $10^{-36}m$ and zero second derivative.
Two applications of variation of constants give
\[
 \sup_{[-1,1]}\norm{Y''}
 \le (7m)^2 10^{-72}\exp(11m/2+7)<10^{-3},
\]
using $\ce^{145}<(11/4)^{145}<10^{64}$.
Hence $Y'(t)$ differs from $Y(1)-Y(0)$ by at most $2\cdot10^{-3}$
throughout. Thus $2<\norm{Y'}<5$ and $\norm Y<6$. It follows
that $(\norm Y^2)''>0$. Strict convexity proves the assertion.
\end{proof}
\section*{Use of AI.}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in
developing and checking mathematical arguments, searching the
literature, preparing and revising the manuscript, and preparing
and running reproducible computational materials. The mathematical
conclusions are based on the arguments presented in the paper.
The author takes responsibility for the manuscript.

\end{document}